\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=20mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,tabularx}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage[hypcap=false]{caption}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{xurl}
\usepackage[hidelinks,pdfencoding=auto,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Exact Policy-and-Witness Privacy in Setup-Free, NIZK-Free Policy-Based Signatures from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Authority-key-only lattice policy-based signatures with exact Fourier privacy, coherent quantum security, and structural boundaries},
  pdfkeywords={policy-based signatures, learning with errors, exact policy privacy, finite Fourier sampling, coherent quantum signing, reduction lower bounds}
}

\title{\vspace*{-1.8em}Exact Policy-and-Witness Privacy in Setup-Free, NIZK-Free Policy-Based Signatures from Plain LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-03}

\newtheorem{theorem}{Theorem}
\newtheorem{thmcor}{Corollary}[theorem]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{ePrint #1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\gap}{\operatorname{gap}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\bfone}{\mathbf{1}}
\newcommand{\SIM}{\mathrm{SIM}}
\newcommand{\EXT}{\mathrm{EXT}}
\newcommand{\RealAuth}{\mathrm{RealAuth}}
\newcommand{\CertRealAuth}{\mathrm{CertRealAuth}}
\newcommand{\Bern}{\mathrm{Bernoulli}}
\newcommand{\pk}{\mathsf{pk}}
\newcommand{\msk}{\mathsf{msk}}
\newcommand{\td}{\mathsf{td}}
\newcommand{\aux}{\mathsf{aux}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\cred}{\mathsf{cred}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\TFNP}{\mathsf{TFNP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\SAT}{\mathsf{SAT}}
\newcommand{\UNSAT}{\mathsf{UNSAT}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\bitlen}{\mathrm{bitlen}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \mid #2 \rangle}

\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
The differences opened at gates sharing a hidden wire have a common random offset.
Even a difference of negligible probability can determine that offset and
defeat exact privacy. A generic approach to policy-based signatures (PBS)
uses a common reference string for noninteractive zero-knowledge (NIZK) proofs
of authorization; representative lattice PBS in the random-oracle model give
statistical simulation.

We construct standard-model PBS from plain decision Learning with Errors (LWE)
at polynomial modulus. The authority key is the only setup; an internal circuit
argument replaces external NIZK. Fix any honest setup tape, master secret,
issued credentials and issuance coins. Any two authorized choices of hidden
policy and private witness for one message induce identical response laws,
including bounded-time failure (\(\TV = 0\)). A shared odd dilation gives integer
sampling weights while preserving Fourier zeros after every allowed opening pattern.

With adaptive classical disclosures and coherent quantum signing on fresh
private tapes, simulation (\(\SIM\)) and extraction (\(\EXT\)) hold for all
Boolean circuits within a fixed polynomial length profile. Real-key authorization
(\(\RealAuth\)) follows when a uniform quantum polynomial-time test decides
membership with the specified auxiliary state. A separate plain-LWE construction
shows that without efficient membership testing, even exact privacy, simulation
and extraction together need not imply real authorization for all NP relations.

Reducing the modulus leaves privacy exact but changes the reduction's final
additive error from zero under finite absorption to negligible. For the
specified odd-dilation group-ring samplers, a sharp Fourier threshold and
interpolation give a matching modulus bound under tail concentration and
worst-case dense-box decoding. A real-cyclotomic norm bounds the coefficient
height. These converses do not apply to arbitrary PBS schemes.
\end{abstract}

\section{Introduction}\label{sec:intro}

A message may satisfy two policies for quite different reasons. Even the
authority that issued both credentials should see the same signature law
in either case. Deciding whether a witness exists, as opposed to checking
one, enters our proof of real authorization but not our proof of privacy.

The projection test covers \(\mathsf{P}\), \(\BPP\), \(\BQP\), non-uniform
\(\BQP/\mathsf{qpoly}\) under non-uniform LWE, \(\TFNP\), bounded-witness NP,
exact-promise \(\BQP\), and trapdoor-decidable NP under the conditions below.
Allowing certificates at output instead gives a separate guarantee
(\(\CertRealAuth\)).

\paragraph{The cost of exact sampling.}
At \(n = 2\) the elementary coefficient budget is \(2Mq^2 \approx 9.63 \times 10^{45}\)
bits. Using Machin's identity and Taylor series in integer arithmetic, we need
\(6{,}916\) bits to retain the \(q 2^{-32M}\) dilation tail, or \(1{,}732\) bits
to retain the total completeness bound by splitting the tail at \(2W\).
At \(q = \Theta(n^6 \log^4 n)\), finite absorption gives a single-execution
multiplier of at most \(8\) with zero final additive error, per orientation for
simulation and subject to projection testing for \(\RealAuth\).
At \(q = \Theta(n^5 \log^5 n)\), an \(O(\log^2 n)\)-bit kernel preserves
\(\TV = 0\) privacy with hybrid multiplier \(4 + 1/(1 - \eta) < 6\) and negligible
additive error. Dense length-\(q\) arithmetic in \(\ZZ[X]/(X^q-1)\) costs
polynomial time in \(q\), so neither choice is practical.

\paragraph{Which restrictions matter?}
For authorization, a separate tuple under plain LWE~\cite{reg09} satisfies exact privacy,
\(\SIM\), \(\EXT\) and \(\BQP\)-\(\RealAuth\) but fails unrestricted
NP-relation \(\RealAuth\). A generic hybrid tester would imply
\(\coNP \subseteq \BQP\) under the hypotheses below. For the sampler, a
real-cyclotomic norm controls height, while Chebyshev and Bernstein bounds
control degree. Interpolation forces \(q > 17 m M^3 t\) under the stated tail
and dense-box hypotheses. Compact support requires \(W + H \ge (q - 1)/2\)
in the bandlimited family, and independent rational coins obey a sharp
\(2^{-s}\) bound for the open central box.

The reduction model matters separately. The classical single-execution
stopping bound has sharp leading loss \(S + C + 1\) under public normalization
and the schedule assumptions below. A port restriction leaves a
\(\Theta(N^{-1/2})\) coherent-abort gap that the specified copy-and-uncompute
simulator misses. It gives no tightness claim for unrestricted reusable
instances. In the decision-table unitary model, the corresponding questions
are the cost of coherent rewinding, \(O(\sqrt{N}/p)\) under the stated success
condition, and the exact decoherence at a fixed stop \(T = 1\).

\paragraph{What an opening reveals.}
Consider modulus \(q=8\), commitment matrix \(K=(1)\) and bit commitment
\(U = r + 4b_0 \bmod 8\). A split opening reveals either \(u\) or
\(r - u \bmod 8\). For independent uniform bits \(r, u \in \{0,1\}\), the
difference \(r - u = 1\) forces \(r = 1\). Thus \((r-u, U) = (1, 1)\) has
positive probability for \(b_0 = 0\) and probability zero for \(b_0 = 1\).
On longer intervals the distinguishing event may be rare. It still matters:
all the gates that open differences for one wire share the same \(r\), and
exact privacy requires equality even on these boundary events.

\begin{table}[t]
\centering\scriptsize
\renewcommand{\arraystretch}{1.0}
\captionsetup{font=footnotesize,skip=4pt}
\caption{Comparison of representative policy-based, attribute-based,
and related lattice signature constructions. ``No ext.\ NIZK'' means no
external general-NP NIZK black box (our scheme and~\cite{pw27abs} build
internal circuit mechanisms from authority matrices). ``Std.'' denotes no
ROM/QROM. Policy-size independence in~\cite{hsy26} is not a property of
our fixed-profile construction. The last column concerns security loss,
not completeness; the simulation bound is per orientation.}
\label{tab:overview}
\setlength{\tabcolsep}{2.5pt}
\begin{tabularx}{\linewidth}{@{}P{2.35cm}P{1.80cm}P{1.85cm}P{2.00cm}P{2.10cm}Y@{}}
\toprule
Work & Primitive / Policy & Assump. & Model / Setup & Privacy & Security / Loss \\
\midrule
Maji--Prabhakaran--Rosulek~\cite{mpr11} & ABS (span programs) & Generic / pairings & Credential bundles and proofs & Perfect (ePrint Def.~6) & Classical; public claim \\
\addlinespace[1.5pt]
Bellare--Fuchsbauer~\cite{bf14} & PBS (NP) & Generic / pairings & CRS; NIZK or SE-NIZK & IND via SIM & Classical SIM + EXT \\
\addlinespace[1.5pt]
Cheng--Nguyen--Wang~\cite{cnw16} & Lattice PBS (poly.\ many) & SIS & ROM / Fiat--Shamir & Statistical simulation & Classical SIM + EXT \\
\addlinespace[1.5pt]
Nguyen--Roy--Susilo--Xu~\cite{nrsx23} & BAPS (hidden policies) & Lattices & ROM (concrete) / auditing & Statistical simulation & Classical SIM + EXT \\
\addlinespace[1.5pt]
Tsabary~\cite{tsa17} & ABS (bounded-depth circ.) & SIS & Std.\ / no ext.\ NIZK & Statistical key hiding & Classical msg.-selective \\
\addlinespace[1.5pt]
Katsumata--Yamada~\cite{ky19} & Lattice group sig. & SIS / LWE & Std.\ / no NIZK & CCA-selfless anonymity & Classical traceability \\
\addlinespace[1.5pt]
Hayashi--Sakai--Yamada~\cite{hsy26} & ABS (public circuits) & DLIN or LWE & RAM delegation, CRS / NIZK & Computational & Policy-size independent \\
\addlinespace[1.5pt]
Pham et al.~\cite{pham26} & Linkable ABS (Boolean) & Lattices & QROM / proof of knowledge & Contextual anonymity & Post-quantum; conditional linking \\
\addlinespace[1.5pt]
Peng--Wu~\cite{pw27abs} & ABS (public circ., profile) & Plain LWE (\(q=n^{1024}\)) & Std.\ / auth.\ key, no ext.\ NIZK & Exact (\(\TV=0\), dyadic proj.) & Coherent BU/sBU, \(K \le 256/63\) \\
\addlinespace[1.5pt]
\textbf{This work} & PBS: hidden circuits, NP witnesses & Plain LWE; \(q=\Theta(n^6\log^4 n)\) or \(\Theta(n^5\log^5 n)\) & Std.\ / authority key, no ext.\ NIZK & Exact (\(\TV=0\)), odd dilation & Coherent SIM/EXT; RealAuth with projection test. \(K\le8\), zero additive after absorption; or \(K<6\), negligible additive. \\
\bottomrule
\end{tabularx}
\end{table}

For policy-based signatures (PBS)~\cite{bf14}, the distribution that matters
is therefore the law of the commitment \emph{given} the exposed differences.
We put integer weights on \(\ZZ_q^\nu\). At each odd dilation, even after
\(s \le 4M\) shared-wire openings, the remaining frequencies lie in a narrow
band up to dilation. The planted Micciancio--Peikert matrix~\cite{mp12}
\(K = (A \mid G - AT)\) gives a lower bound on \(\max_r |(K^T y)_r|_q\)
for every nonzero character \(y \in \ZZ_q^d\), regardless of the rank of
\(A\). Each such character thus encounters a zero in at least one coordinate.
Summing over dilations in \(\ZZ[X]/(X^q-1)\) preserves these zeros and gives
nonnegative integer prefix masses for sampling. This is why changing the
modulus from \(q = \Theta(n^6 \log^4 n)\) to \(q = \Theta(n^5 \log^5 n)\)
with an \(O(\log^2 n)\)-bit kernel changes the error in the security reduction
but not the privacy guarantee.

\subsection{Results and their scope}\label{sec:intro-summary}

\paragraph{One wire in a coherent call.}
Theorems~\ref{thm:main}, \ref{thm:kernel}, and~\ref{thm:tail-spectrum}
use a public polynomial length profile for the binary encodings of a hidden
policy circuit \(P\), a message \(m\), and a private NP witness \(w'\).
Circuit depth is unrestricted within the profile. The authority generates
the verification matrices as part of its public key. The circuit argument is
internal, and the construction runs in the standard model.
\begin{itemize}
\item \emph{Exact pointwise policy-and-witness privacy (\(\TV=0\)):} Conditioned
on the entire honest setup tape, the master secret, and all honestly issued
keys together with their issuance coins, any two authorized policy-and-witness
pairs \((P_0, w'_0)\) and \((P_1, w'_1)\) for a common message \(m\) induce the
same law on the full response alphabet, including the bounded-time failure
symbol. Pairwise independence of the tapes at distinct addresses lifts this equality to
coherent fresh-private-tape signing channels on arbitrary entangled reference
systems whenever the two assignments agree on message and enable bits at every
basis address.
\item \emph{Coherent \(\SIM\), \(\EXT\), and real-key unforgeability with
\(K \le 8\) (or \(K < 6\) at \(q = \Theta(n^5 \log^5 n)\)):} Against adaptive
classical policy registration and disclosure interleaved with fresh-private-tape
coherent quantum signing calls governed by classical polynomial-size Boolean
masks \(D_j(m)\), we prove simulation (\(\SIM\), with the master secret
released) and extraction (\(\EXT\), without the master secret) for all
polynomial-size Boolean circuits. At \(q = \Theta(n^6 \log^4 n)\), under an
explicit finite absorption condition~\eqref{eq:absorb}, a \emph{single}
adversary execution on one plain decision-LWE instance suffices with advantage
loss multiplier \(K \le 8\) and zero final additive error for \(\EXT\) and
\(\RealAuth\), subject to projection testing in the latter case. For \(\SIM\)
the bound holds per orientation: the maximum over two explicit single-execution
tests controls the absolute \(\SIM\) distinguishing gap.
\item \emph{Coefficient size and concentration.}
For the weight \((2+\zeta^j+\zeta^{-j})^{Mq^2}\), the exponent is
\(b = Mq^2 \approx 4.82 \times 10^{45}\), whereas the elementary coefficient
budget is \(2b \approx 9.63 \times 10^{45}\) bits at \(n = 2\).
The rounded odd-Fourier delta kernel \(Q(X)\) of Theorem~\ref{thm:kernel}
can be computed deterministically in \(O(q B_0^3)\) schoolbook bit operations.
It needs \(\kappa + 4\) bits when \(A > q\). The larger budget of \(6{,}916\) bits
at \(\kappa = 32M\) preserves the separate \(q 2^{-32M}\) dilation term.
With \(1{,}732\) bits at \(\kappa = 8M\), splitting the tail at \(2W\) suffices
for the same total bound. Both bit counts refer to \(n = 2\).
The algebraic alternative
\(F(X)^r = (D_{q/2}(X) D_{q/2}(X^{-1}))^r\) uses at most \(26Mw\) bits at
\(r = 13M\). Parameterizing the tail spectrum by
\(m \in [2w+1, M]\) with \(a = 4m\) and \(\kappa = 8m\)
(Theorem~\ref{thm:tail-spectrum}) achieves \(q = \Theta(n^5 \log^5 n)\) with an
\(8k^2 + 4 = O(\log^2 n)\)-bit kernel (for all \(k \ge 18\)), exact \(\TV = 0\)
privacy on every honest setup tape, and hybrid multiplicative loss
\(4 + 1/(1-\eta) < 6\) with \(\negl(n)\) additive error.
\end{itemize}

\paragraph{When must the reduction decide membership?}
Theorems~\ref{thm:aux-realauth}--\ref{thm:conp-barrier} and
Corollaries~\ref{cor:cert-realauth}--\ref{cor:general-sampler} isolate two
steps in the \(\RealAuth\) argument. The test for
\(m \in L_P = \{m : \exists w'\, P(m,w')=1\}\) is needed solely during the outer
key switches, where certified decoding is unavailable.
Under the absorption condition, Theorem~\ref{thm:aux-realauth} gives a
multiplier \(K \le 8\) and zero final additive error for \(\RealAuth\) whenever
the family admits a uniform quantum polynomial-time (QPT) decider
\(\Dec(P, \aux_P, m)\) with auxiliary state. This covers \(\mathsf{P}\),
\(\BPP\), \(\BQP\), non-uniform \(\BQP/\mathsf{poly}\) and consumable
\(\BQP/\mathsf{qpoly}\) under non-uniform LWE, \(\TFNP\), bounded-witness NP,
exact-promise \(\BQP\), and trapdoor-decidable NP. Before absorption, the
telescoping error from the tests is exactly
\(2 I M_{\mathrm{out}} \beta_{\mathrm{amp}}\). Corollary~\ref{cor:cert-realauth}
treats witness-certified authorization (\(\CertRealAuth\)) separately because
refutation certificates \(u_P\) arrive at output rather than registration.

The separation in Theorem~\ref{thm:sep-pi-star} concerns an abstract tuple
\(\Pi^*\) under plain decision-LWE. It has exact \(\TV = 0\) privacy, \(\SIM\),
exact-log \(\EXT\) for all polynomial-size NP circuits, and
\(\BQP\)-\(\RealAuth\). Yet unrestricted NP-relation \(\RealAuth\) fails with
probability at least \(1 - 2^{-D}\). Corollary~\ref{cor:no-impl} thus rules
out even non-black-box QPT implications from those four properties alone.
Theorem~\ref{thm:conp-barrier} gives a conditional uniform
\(\coNP \subseteq \BQP\) barrier for generic hybrid predicate testing on \(\SAT\).

\paragraph{Fourier support and modulus size.}
Theorems~\ref{thm:threshold}--\ref{thm:rational} distinguish the cost of
hiding a bit from that of keeping its openings short. Consider coordinate
samplers with a common odd dilation. Suppose the base law
\(p_0\) has nonnegative Fourier coefficients supported precisely on
\([-H, H]\bmod q\). Exact fixed-pattern bit hiding across up to \(s\) exposed
differences holds at key \(K\) if and only if \((s+1)H < \kappa(K)\), and
holds across all generated keys~\eqref{eq:keygen} if and only if
\((s+1)H < r_* = \lceil q/(2(L_0+1)) \rceil\) (Theorem~\ref{thm:threshold}).
Adding exponential tail concentration and a worst-case dense-box
residual-decoding guarantee forces \(q > 17 M^4 t = \Theta(n^6 \log^4 n)\) at
the zero-additive-error endpoint (Theorem~\ref{thm:modulus-converse}) and
\(q > 17 m M^3 t\) across the unified tail spectrum \(m \in [2w+1, M]\)
(Theorem~\ref{thm:tail-spectrum}). Theorem~\ref{thm:kernel-opt} proves a
real-cyclotomic Galois-norm lower bound
\(\log_2 \|Q\|_\infty \ge (1 - 4/q)\log_2(1/\gamma) - w\) matching
Theorem~\ref{thm:kernel} up to the exact additive gap
\(w + 3 + 4\kappa/q + \log_2(1+q/A)\), together with Chebyshev and Bernstein
degree bounds. Theorem~\ref{thm:uncertainty} proves unconditionally that any
bandlimited odd-dilation sampler supported inside \([-W, W]^\nu\) must satisfy
\(W + H \ge (q - 1)/2\), ruling out compact spatial support inside this family
whenever \(W, H < q/8\). Finally, Theorem~\ref{thm:rational} proves that for
\emph{any} product of mutually independent rational mass functions on \(\ZZ_q\)
(\(q = 2^w \ge 4\)) and arbitrary \(K\), exact raw fixed-pattern privacy across
\(s \ge 1\) exposed differences forces at least one coordinate to be invariant
under all \(2^s\) half-period translations by \(q/2\), bounding the probability
that all \(s\) differences lie strictly inside \((-q/4, q/4)\) by \(2^{-s}\)
(sharp).

\paragraph{What can a reduction reuse?}
Theorems~\ref{thm:classical-lb}--\ref{thm:c3-decoherence} concern access to
an execution rather than the distribution of openings. Consider classical
single-authority real authorization with \(S_q\) signing calls and \(C_q\) key disclosures
(\(N = S_q + C_q + 1\)). Suppose a signature scheme admits a fresh schedule and
an efficient public normalization procedure on every key passing an efficient
key check (capturing public uniqueness and exact public rerandomization). Then
every single-execution black-box reduction with copyable classical state
achieving loss \(K\) against a designated ideal stopping adversary satisfies
\(1 \le K(\gap(B_R) + 1/N) + \delta_R\), yielding
\(K \ge N(1-\delta_R)/(1+N\alpha_*)\) with leading constant \(1\)
(Theorem~\ref{thm:classical-lb}), matched by \(K = N\) on an idealized
injection-table task. For invertible quantum probes at classical boundaries,
Theorem~\ref{thm:quantum-lb} proves the weaker boundary
\(1 \le K(\gap(B_R) + 2\sqrt{2/N}) + \delta_R\).

Theorem~\ref{thm:c1-tight} constructs a
separate port-restricted without-replacement coherent-abort experiment
\((R_0, R_1)\) exhibiting a \(\Theta(N^{-1/2})\) distinguishing gap that the
specified copy-and-uncompute simulator \(B_R\) (and port-restricted probes
\(B'_R\) making \(T = o(2^{\lambda/2})\) oracle queries) cannot preserve.
This does not prove a matching \(\Theta(\sqrt{N})\) loss in
Theorem~\ref{thm:quantum-lb}'s unrestricted reusable-classical-instance
model. With access to the inverse, Theorem~\ref{thm:c2-speedup} gives a
randomized-iterate amplitude-amplification reduction in the decision-table
unitary model using \(T \le 2\lceil\sqrt{N}\rceil + 1\) calls to
\(U_A, U_A^\dagger\) and attaining \(\gap \ge p/40\) under pointwise uniform
initial success probability \(p_b(y^*) = p_b\).
Theorem~\ref{thm:c3-decoherence} derives the exact closed-form trace distance
for the oblivious \(T = 1\) superposition table state.

\paragraph{Scope of the bounds.}
The hypotheses on the sampler, the winning predicate and the reduction
play different roles.
\begin{enumerate}
\item \emph{No universal dichotomy:} Theorems~\ref{thm:threshold}--\ref{thm:c3-decoherence}
bound the costs of independent structural choices (a specific Fourier-sampler/dense-box
family, independent rational coins, and publicly normalizable classical or
unitary-access reductions). They do \emph{not} assert that every private
signature scheme must incur either a \(\Theta(n^5\log^5 n)\)/\(\Theta(n^6\log^4 n)\)
modulus or linear reduction loss.
\item \emph{Unrestricted NP:} Theorem~\ref{thm:aux-realauth} assumes a
uniform QPT projection test with the stated auxiliary data. The certified
game of Corollary~\ref{cor:cert-realauth} can be weaker without completeness
of \(Q_P\). Theorem~\ref{thm:sep-pi-star} leaves unrestricted \(\RealAuth\)
for the unmodified scheme of Section~\ref{sec:pbs} open.
\item \emph{Asymptotic existence regime:} At \(n=2\), the baseline log height is
between \(2b-w\) and \(2b\), whereas Theorem~\ref{thm:kernel} gives log height
below \(6{,}916\) or \(1{,}732\). Even though Theorem~\ref{thm:tail-spectrum}
reaches \(O(\log^2 n)\) bits at \(q = \Theta(n^5\log^5 n)\), dense length-\(q\)
arrays in \(\ZZ[X]/(X^q-1)\) still require \(\poly(q, \nu, B_0) = \poly(n)\)
bit operations (not \(\poly(\log q)\)), so the scheme remains an existence
theorem rather than a practical parameter proposal.
\item \emph{Correctness convention:} The strict worst-case polynomial-time
signer has negligible completeness failure \(\epsilon(\nu_o)\).
Section~\ref{sec:retry} gives a support-wise correct variant using expected
polynomial-time retries and an ideal coherent oracle approximated within
\(Q 2^{-4D}\); Theorem~\ref{thm:uncertainty} rules out compact spatial support
within the bandlimited odd-dilation family when \(W, H < q/8\), while
worst-case polynomial-time support-wise correctness outside that family
remains open.
\item \emph{Authority-key setup and \(\SIM\) orientation:} The local proof
matrices act as authority-generated verification parameters without an external
CRS authority (quantified in~\eqref{eq:pk-uniform}), with no claim for
maliciously crafted authority keys. In the single-execution \(K \le 8\)
reduction, \(\SIM\) holds per fixed sign orientation (or via the better of two
explicit tests for the absolute distinguishing gap).
\end{enumerate}

\subsection{Relation to prior work}\label{sec:intro-related}

Policy-based signatures were introduced by Bellare and
Fuchsbauer~\cite{bf14}. We adapt their two-branch template (Fig.~3),
not their SE-NIZK alternative (Fig.~4); Section~\ref{sec:games} compares
the games. Maji, Prabhakaran, and Rosulek~\cite[ePrint, Def.~6]{mpr11}
already required identical ABS laws for fixed qualifying keys and a common
public claim. Here the policies themselves can differ. Cheng, Nguyen, and
Wang~\cite{cnw16} constructed lattice PBS in the random-oracle model for
polynomially many policies; Xu,
Safavi-Naini, Nguyen, and Wang~\cite{xsnw20} further studied traceable lattice
PBS and highlighted the subtlety of inefficient winning predicates in general
NP unforgeability, and Afia and AlTawy~\cite{aa23} investigated traceable PBS
with delegation. Closely related lattice hidden-policy signatures are the
bicameral and auditably private signatures (BAPS) of Nguyen, Roy, Susilo, and
Xu~\cite{nrsx23}. Their generic framework discusses standard-model
realizations. The concrete lattice scheme uses NIZK in the ROM and gives
statistical privacy for certified hidden policies with bicameral auditing.
Xu, Ouyang, and Tang~\cite{xot26} give a fully dynamic BAPS construction
from symmetric primitives. In a related hidden-circuit setting, Yan
et~al.~\cite{ytcclwz26} recently introduced sovereign modal signatures
(June 2026), instantiating bounded arithmetic-circuit policies via
PLONK-based zero-knowledge proofs rather than NIZK-free plain LWE.
Boyle, Goldwasser, and
Ivan~\cite{bgi14} study functional signatures and functional PRFs;
Backes, Meiser, and Schr\"oder~\cite{bms13} study delegation.

On the lattice and proof-system side, our planted matrix
\(K = (A \mid G - AT)\) is the \(H = I_d\) instance of the gadget-trapdoor
architecture \([\bar{A} \mid H G - \bar{A} R]\) introduced by Micciancio and
Peikert~\cite[Alg.~1]{mp12}; unlike preimage sampling, here \(T\) is discarded
after setup and used solely to guarantee the deterministic worst-case character
radius~\eqref{eq:radius}. Standard-model lattice NIZKs and shifted multi-preimage
sampling were developed by Peikert and Shiehian~\cite{ps19} and Waters, Wee,
and Wu~\cite{www25}, while quantum simulation-soundness was analyzed by
Abdolmaleki et al.~\cite{abdo24}. Standard-model lattice group signatures
without NIZK were constructed by Katsumata and Yamada~\cite{ky19}.
For attribute-based signatures, Tsabary~\cite{tsa17} relates ABS to
context-hiding homomorphic signatures and gives bounded-depth lattice
constructions, while El~Kaafarani and Katsumata~\cite{ek18} achieve lattice
ABS for unbounded-depth circuits in the random-oracle model. In the pairing
regime, Sakai, Katsumata, Attrapadung, and Hanaoka~\cite{skah18} construct
standard-model hidden-policy ABS for unbounded languages from standard
assumptions. For public circuits, optimal-parameter ABS via RAM delegation
was achieved by Hayashi, Sakai, and Yamada~\cite{hsy26}; recent variants
include code-based fully dynamic circuit ABS by Ling et~al.~\cite{ling24}
and QROM conditionally linkable lattice ABS by Pham et~al.~\cite{pham26}.
Related authorization frameworks include key-homomorphic
signatures by Derler and Slamanig~\cite{ds16} and delegatable functional
signatures by Backes, Meiser, and Schr\"oder~\cite{bms13}, while
standard-model LWE signatures with almost-tight multi-user security or
trapdoor-free realizations appear in Han, Liu, Wang, and Gu~\cite{hlwg23} and
Catalano, Frasca, and Giunta~\cite{cfg26}.

For quantum signing, Boneh and Zhandry~\cite[Def.~3]{bz13} count distinct
valid pairs after queries with shared per-query coins. Alagic, Majenz,
Russell, and Song~\cite{amrs20} separate blind unforgeability from plus-one
counting for MACs. Kitagawa,
Morimae, and Yamakawa~\cite{kmy24} developed coherently signable constrained
signatures for secure key leasing. Our coherent signing model uses a distinct
fresh-private-tape XOR signing channel with classical polynomial-size masks
\(D_j(m)\) and classical adaptive policy disclosures rather than superposed
constrained signing keys.

Coron~\cite{cor02} treats bounded rewinding for unique signatures;
Bader, Jager, Li, and Sch\"age~\cite{bjls16} treat simple reductions for
rerandomizable signatures. Morgan and Pass~\cite{mp18} rule out
linear-preserving reductions for unique signatures under their assumptions.
Niehues~\cite{nie21} treats verifiable functions, not general signatures.
Bellare, Riepel, Tessaro, and Zhang~\cite{brtz24} give a corruption-sensitive
multi-user upper bound. The classical time--success lower bound of Attema,
Kastner, Kohl, and van der Laan~\cite[Thm.~3]{akkl26} allows nested rewinding
for unique signatures. Our Theorem~\ref{thm:classical-lb} targets joint
signing-and-disclosure schedules under public normalization in the single-execution
classical model with leading constant \(1\), and our
Theorems~\ref{thm:c1-tight}--\ref{thm:c3-decoherence} analyze the distinct
coherent unitary-access quantum regime using the query-magnitude hybrid
technique of Bennett, Bernstein, Brassard, and Vazirani~\cite[Thm.~3.3]{bbbv97}
and the randomized-iteration amplitude amplification of Boyer, Brassard,
H\o yer, and Tapp~\cite[Lem.~2]{bbht98} and Brassard, H\o yer, Mosca, and
Tapp~\cite{bhmt02}.

Our prior preprints~\cite{pw27qcca,pw27qsig} use signed mixtures and
projection arguments. Only the first supplies the masked tables, shifted
challenges, authentication tree and ephemeral banks. Here the odd-dilation
sampler and its integer delta kernel give exact \(\TV = 0\) privacy for both
policy and witness at \(q = \Theta(n^6 \log^4 n)\) (zero additive error after
absorption) and \(q = \Theta(n^5 \log^5 n)\) (negligible additive error,
\(O(\log^2 n)\)-bit kernel). The companion ABS preprint~\cite{pw27abs}
obtains exact \(\TV = 0\) privacy by dyadic projection and opposite-mass
retention at \(q = n^{1024}\). There the circuit is public. Here a change
of signer may change both the circuit and the private NP witness.
Section~\ref{sec:related} compares the interfaces in more detail.

\section{Syntax, Exact Privacy, and Security Games}\label{sec:games}

The verifier sees a message and a signature. Neither the circuit nor the
witness is public, so their lengths must not determine the signature format.
A \emph{public length profile} fixes polynomial bounds (in the security
dimension \(n \ge 2\)) on the canonical binary encodings of a policy circuit
\(P\), a message \(m\), and a witness \(w'\) (the prime distinguishes the
witness from the modulus bit-width \(w\)). Length-tagged strings are
zero-padded to their profile lengths, decoding is canonical, and malformed
inputs fail. A policy is the \emph{hidden} Boolean circuit \(P\) itself, with
language
\[
  L_P = \{m : \exists w'\ P(m, w') = 1\}.
\]
A universal evaluator checks encoding syntax, fetches earlier wires by scanning
their indices, evaluates fan-in-two gates, and tests the accepting output wire.
This evaluation is polynomial-size in the profile bounds even without a circuit
depth bound, and all policies within a given profile share a single signature
format.

\subsection{Policy-based signature interface}\label{sec:syntax}

A single authority publishes a public key \(\pk\) and retains an issuing master
secret.
\begin{itemize}
\item \emph{Setup} generates \(\pk\) and the issuing master secret.
\item \emph{Registration and issuance} operate adaptively and classically.
Issuing on a policy \(P\) returns a retained classical credential together with
\(P\). The authority may register arbitrarily many handles for adversarially
chosen policies, using fresh independent issuance coins even when the same
policy \(P\) is registered repeatedly; registration returns only the handle
index.
\item \emph{Disclosure (reveal)} on a registered handle returns the exact
retained credential for that handle (and returns the same retained key if
called repeatedly on the same handle).
\item \emph{Local signing} takes a credential for \(P\), a message \(m\), a
witness \(w'\), and private coins, returning either a signature \(\sigma\) or a
distinguished all-zero failure string \(\bot\).
\item \emph{Verification} is deterministic and takes only \((\pk, m, \sigma)\).
\end{itemize}
The master secret and discarded signing coins are outside the unforgeability
interface.

\subsection{Exact pointwise and coherent privacy}\label{sec:privacy-def}

\paragraph{Classical exact privacy.}
Fix an entire honest setup tape and any collection of honestly issued keys
together with all of their issuance tapes. For any common message \(m\) and any
two authorized policy-and-witness choices \((P_0, w'_0)\) and \((P_1, w'_1)\)
(meaning \(P_0(m, w'_0) = P_1(m, w'_1) = 1\) and both credentials were honestly
issued under the fixed setup), the two signing distributions over the
\emph{entire} response alphabet---including the explicit failure symbol
\(\bot\)---have exact total variation distance zero:
\[
  \TV(\Sigma_{P_0, w'_0}, \Sigma_{P_1, w'_1}) = 0.
\]
This holds for two witnesses of a single policy, for distinct policies, and for
repeatedly issued keys of the same policy. In fact, a holder of the issuing master secret can sample this exact
distribution from \((\pk, \msk, m)\) alone without any policy credential or
witness (this is not claimed for public sampling without \(\msk\)).

\paragraph{Coherent channel strengthening.}
Compare two assignments of policy credentials and witnesses to the same set of
basis addresses within a signing call, provided every basis address carries the
same message and the same enable bit under both assignments. Then the freshly
randomized signing channels---acting jointly on the address, target, and any
arbitrary quantum reference register---are identical. Privacy does not cover
changing the message, changing the enable/validity bit, or exposing the signing
random tape.

\subsection{Coherent fresh-tape signing calls and security games}\label{sec:sec-games}

\paragraph{Signing calls.}
At the start of signing call \(j\), the adversary specifies a classical
polynomial-size Boolean mask circuit \(D_j(m) \in \{0,1\}\) and optionally an
additional public polynomial-size address gate \(G_j(z) \in \{0,1\}\). Basis
addresses \(z\) contain the handle index, message \(m\), witness \(w'\), and
optional auxiliary bits. To avoid any semantic implication check between
arbitrary circuits, the effective enable predicate on address \(z\) is defined
\emph{syntactically} as the conjunction
\[
  \mathrm{En}_j(z) \;=\; D_j(m) \wedge G_j(z) \wedge \mathrm{Auth}(z),
\]
where \(\mathrm{Auth}(z) = 1\) iff the handle is registered with some policy
\(P\) satisfying \(P(m, w') = 1\) (or, in simulated signing, the caller-supplied
enable gate). Any disabled, malformed, or unauthorized address produces the
distinguished all-zero null response \(\bot\). The call XORs the fixed-width
response into a target register and reversibly uncomputes all workspace. The
private random tape is fresh for call \(j\) and shared across its superposition
via the pairwise-independent affine map of Section~\ref{sec:coherent-tapes}. A
classical signing query is simply a basis call with a singleton mask
\(D_j(m) = \bfone_{m = m_j}\). Between calls, the adversary may perform
arbitrary quantum operations on its private registers and reference systems, as
well as arbitrary classical interactions. The adversary has no access to a
purification of the signing coins. The games count calls, never measure query
addresses, and never log superposed query inputs.

\paragraph{Three security experiments.}
All experiments involve a single authority:
\begin{enumerate}
\item \textbf{\(\SIM\) (Simulatability).} The adversary receives both \(\pk\)
and the issuing master secret in both worlds, while the simulated setup's
additional extraction trapdoor remains private. In the real world, registration,
reveal, and coherent signing use the real algorithms. In the simulated world,
setup uses the simulated distribution, keys are issued identically using the
master secret, and signing is replaced by a simulator that takes only the
message and opaque auxiliary address bits---with no policy credential or
witness---wrapped so that it enforces the exact same syntactic enable bits
\(\mathrm{En}_j(z)\). Simulated signing itself is defined on arbitrary messages.
The advantage \(\SIM\) is the absolute difference between the adversary's
final output-bit probabilities in the two worlds. Only \(\SIM\) releases the
master secret.
\item \textbf{\(\EXT\) (Extractability).} Starting from simulated setup
(without releasing the master secret or extraction trapdoor), the adversary
adaptively obtains arbitrary policy keys and makes coherent \emph{unrestricted
simulated} signing calls with masks \(D_j(m)\) and optional public address
gates \(G_j(z)\). At the end, the experiment sorts and deduplicates the
adversary's polynomial list of valid message-signature pairs \((m, \sigma)\),
and removes every pair for which the specified trapdoor decoder produces a
valid pair \((P, w')\) with \(P\) among the revealed policies and
\(P(m, w') = 1\). The winning (bad) event is that the remaining list cannot be
injected into the signing calls so that each remaining pair \((m, \sigma)\) is
matched to a distinct call \(j\) with \(D_j(m) = 1\). When all signing calls
are classical singleton queries, we also prove the stronger \emph{exact-log}
variant requiring each matched pair \((m, \sigma)\) to equal the actual reply
logged on its assigned call \(j\) (recovering the standard one-output
extraction requirement on fresh pairs).
\item \textbf{\(\RealAuth\) (Real-key authorization / unforgeability).} In
the real system (without releasing the master secret), the adversary adaptively
registers handles, reveals chosen handles, and makes coherent signing calls
with masks \(D_j(m)\) and syntactic enable gates \(\mathrm{En}_j(z)\). At the
end, the experiment sorts and deduplicates the valid output pairs
\((m, \sigma)\), removes every pair with
\(m \in \bigcup_{P\text{ revealed}} L_P\), and applies the same injectability
matching test (or the exact-log rule for classical singleton calls) to the
remainder. For \(\RealAuth\), our theorem assumes polynomial-time decidability
of projection membership \(m \in L_P\) for all allowed policies. A mask may
intersect a requested predicate with the union of projections of an allowed set
of handles; the default all-ones mask recovers plus-one unforgeability for
distinct pairs \((m, \sigma)\).
\end{enumerate}

Injectability testing is polynomial-time decidable on the final polynomial list
of outputs: starting from an empty bipartite matching between remaining outputs
and signing calls, repeatedly search for augmenting alternating paths from
unmatched outputs to unused calls. If a strictly larger matching exists, the
symmetric difference contains such an augmenting path, so exhaustion is exact.

\paragraph{Comparison with Bellare--F\kern.05em uchsbauer~\cite{bf14}.}
Figures~1--4 and Theorem~1 have the same numbers in both editions
of~\cite{bf14}; Appendix~A is in the full version only. The games differ:
\begin{itemize}
\item Their classical \(\mathrm{IND}\) game releases the master secret and both
challenge keys for equal-length policies. Conditioning on keys and coins in
our privacy theorem yields exact advantage zero, even under repeated adaptive
left-or-right calls.
\item Their classical \(\SIM\) game releases the master secret and every
requested key (modeled by immediate reveals); their distinguishing advantage
over \(1/2\) is at most half of our absolute probability gap \(\SIM\).
\item Their \(\EXT\) uses simulated setup, withholds the master secret and
excludes returned pairs, as in our singleton classical exact-log test.
Reveal-and-retire belongs to their UF game, not \(\EXT\).
\item In UF, a qualifying policy excludes a message if its key was revealed
or its signing log contains that message. Disable the handle on disclosure.
For efficient projections our classical exact-log test covers this case:
a previous valid signature on that message already gives a qualifying policy.
Their support-wise
correctness convention quantifies over all signatures in the signing support
and is strictly stronger than our fixed-time negligible-failure guarantee
(Section~\ref{sec:retry} addresses support-wise correctness via expected-time
retries).
\item Appendix~A of~\cite{bf14} uses extractor-based games for UF.
Our \(\SIM\) tester receives neither the extraction trapdoor nor a
projection oracle. We prove \(\RealAuth\) separately and do not import a
generic implication for our games.
\end{itemize}

\begin{theorem}[Main Construction]\label{thm:main}
For every polynomial length profile, the PBS scheme of
Sections~\ref{sec:params}--\ref{sec:pbs} satisfies exact pointwise and coherent
policy-and-witness privacy (\(\TV = 0\) on every honest setup tape), perfect
issuance correctness, and fixed-time honest signing failure probability at most
\(\epsilon(\nu_o)\) on each valid basis input, where \(\epsilon(\nu)\) is
defined in~\eqref{eq:eps}. Let \(I\) be the number of registered or directly
requested keys, \(Q\) the number of signing calls, and \(F = I + Q \le 2^D\).
Writing \(\alpha\) for the maximum plain decision-LWE advantage of the
single-execution tests in Section~\ref{sec:single-test},
\begin{align}
  \SIM &\;\le\; 2\alpha + \delta, \label{eq:thm-sim}\\
  \EXT &\;\le\; \Bigl(2 + \frac{1}{1-\eta}\Bigr)\alpha + \delta + 2F\epsilon(\nu_i) + \Gamma, \label{eq:thm-ext}\\
  \RealAuth &\;\le\; \Bigl(4 + \frac{1}{1-\eta}\Bigr)\alpha + 2\delta + 2F\epsilon(\nu_i) + \Gamma, \label{eq:thm-real}
\end{align}
where \(\nu_i, \nu_o\) count the scalar coins in the inner and outer circuits,
\(\delta, \eta\) are given in Table~\ref{tab:params}, \(\Gamma\) is given
in~\eqref{eq:gamma}, and~\eqref{eq:thm-real} assumes polynomial-time
decidability of \(m \in L_P\). The multiplicative advantage coefficients are
independent of the policy size, number of keys, signing queries, and
corruptions (while the finite additive terms and polynomial running-time
overheads depend on the query counts and profile bounds).

Moreover, for every polynomial profile and fixed adversary (with deterministic
upper bounds on adaptive counts \(F, Q, \nu_i\) entering~\eqref{eq:absorb}),
once the explicit finite absorption condition~\eqref{eq:absorb} holds, a
\emph{single} plain decision-LWE test executing the adversary at most once
achieves advantage loss multiplier \(K \le 8\) with zero final additive error
for \(\EXT\), and likewise for \(\RealAuth\) under polynomial-time decidability
of \(m \in L_P\):
\[
  \EXT \le 8\alpha_{\mathrm{mix}}, \qquad
  \RealAuth \le 8\alpha_{\mathrm{mix}} \quad (\text{for poly-time decidable } m \in L_P),
\]
where \(\alpha_{\mathrm{mix}}\) denotes the maximum plain decision-LWE
advantage over the finite collection of resulting uniform single-execution
tests for that adversary (under its explicit resource bound). The same
\(K \le 8\) bound holds per fixed sign orientation for \(\SIM\), equivalently
taking the maximum over two explicit single-execution tests for the absolute
\(\SIM\) distinguishing gap. Exact privacy (\(\TV = 0\)) holds at every
dimension \(n \ge 2\).

Furthermore: (i) replacing the baseline dilation weight with the exact
pure-integer rounded odd-Fourier delta kernel of Theorem~\ref{thm:kernel} at
\(\kappa = 32M\) (\(6{,}916\) bits at \(n = 2\)) preserves the \(q 2^{-32M}\)
dilation term and every bound above verbatim, while \(\kappa = 8M\)
(\(1{,}732\) bits at \(n = 2\)) preserves the same \emph{total} completeness
bound \(\epsilon(\nu)\) (and hence every bound above) via the near/far tail
split at \(2W\) in Theorem~\ref{thm:kernel}(4); (ii)
Theorem~\ref{thm:aux-realauth} extends the \(K \le 8\) zero-additive-error
\(\RealAuth\) guarantee to every auxiliary-decidable uniform QPT policy family
(and Corollary~\ref{cor:cert-realauth} establishes witness-certified
\(\CertRealAuth\)); and (iii) the unified tail-spectrum parameterization of
Theorem~\ref{thm:tail-spectrum} achieves exact \(\TV = 0\) privacy with an
\(O(\log^2 n)\)-bit kernel and hybrid multiplicative loss
\(4 + 1/(1 - \eta) < 6\) (with \(\negl(n)\) additive error, rather than the
eight-slot zero-error test) at modulus \(q = \Theta(n^5 \log^5 n)\).
\end{theorem}

\section{Finite Arithmetic, Parameters, and Local Keys}\label{sec:params}

Privacy and extraction impose different requirements on the local keys.
For privacy a bound on every honest key must survive conditioning on setup;
for extraction the reduction changes the key distribution.
Throughout, \(\log\) denotes the binary logarithm \(\log_2\) and the security
dimension satisfies \(n \ge 2\). Residues in \(\ZZ_q\) are encoded in \(w\)
bits in coordinate order and low-bit-first order within each coordinate. For
\(x \in \ZZ_q\), let \(|x|_q = \min(x \bmod q,\, (-x) \bmod q)\) denote its
nonnegative distance to the nearest multiple of \(q\), using the negative lift
\(-q/2\) on ties when a signed representative is needed. Table~\ref{tab:params}
lists every arithmetic parameter.

\begin{table}[t]
\centering\small
\caption{Complete arithmetic parameters as deterministic functions of the
dimension \(n \ge 2\). All logarithms are base~\(2\).}
\label{tab:params}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Definition \\
\midrule
Scale parameters & \(k = \max(4, \lceil \log n \rceil),\quad B = 2^k,\quad j_0 = \lceil \log k \rceil\) \\
Modulus and dimensions & \(w = 6k + 4 j_0 + 40,\quad q = 2^w,\quad d = n + 1,\quad D = nw,\quad M = dw\) \\
LWE error & \(\chi = \sum_{i=1}^{2B^2}\Bern_i(1/2) - B^2,\quad t = B^2\) \\
Commitment columns & \(L_0 = 16M,\quad L = 17M\) \\
Fourier sampler & \(a = 4M,\quad R = \lfloor q / (1024 M^3) \rfloor,\quad H = a(R-1),\quad b = M q^2\) \\
Opening box & \(W = \lceil q / R \rceil,\quad \ell = \lceil \log(4W + 1) \rceil\) \\
Authentication & \(h = 8D,\quad L_H = 2h = 16D,\quad p = D\) \\
Statistical margins & \(\delta = (M/2)\,2^{(M - L_0)/2},\quad \eta = (2 L_H t + 1)/q\) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Plain decision-LWE.}
A plain decision-LWE instance~\cite{reg09} at dimension \(n\), modulus \(q\), and error law
\(\chi\) draws one uniform secret \(s \in \ZZ_q^n\) and independent uniform
rows \(a_i \in \ZZ_q^n\), returning either \((a_i, a_i^T s + e_i \bmod q)\)
with independent \(e_i \sim \chi\) or independent uniform pairs
\((a_i, u_i) \in \ZZ_q^n \times \ZZ_q\). There is no noise truncation. The
distinguishing advantage is the absolute difference of acceptance probabilities
(without a \(1/2\) factor). Every reduction test in Section~\ref{sec:pbs} uses
at most \(\max(L, DM, L_H, D)\) rows of a \emph{single} decision-LWE instance
and ignores any unused rows. Asymptotic security assumes only that this
advantage is negligible for quantum polynomial-time algorithms under the same
auxiliary-input convention as the adversary.

\begin{lemma}[Parameter Inequalities]\label{lem:params}
For every integer \(n \ge 2\), the quantities of Table~\ref{tab:params} satisfy
\begin{equation}\label{eq:param-ineq}
\begin{aligned}
  &w \le 20k,\quad M \le 30Bk,\quad D \le 20Bk,\quad q \ge 2^{40} B^6 k^4,\quad R \ge 2,\\
  &W \le 2048 M^3,\qquad (L_0 + 1)(4M + 1)H < q/2,\\
  &2 L W t < q/8,\qquad M^2 (11 w D) t < q/2,\qquad \eta < 1/2.
\end{aligned}
\end{equation}
In particular, \(q = \Theta(n^6 \log^4 n)\).
\end{lemma}
\begin{proof}
Since \(k \ge 4\), we have \(j_0 = \lceil \log k \rceil \le k\) and
\(40 \le 10k\), giving \(w = 6k + 4 j_0 + 40 \le 20k\). From \(n \le B\) we get
\(n + 1 \le 3B/2\), hence \(D = nw \le 20Bk\) and \(M = (n+1)w \le 30Bk\). By
definition \(q = 2^{6k + 4 j_0 + 40} \ge 2^{40} B^6 k^4\). Because
\(2048 \cdot 30^3 = 55{,}296{,}000 < 2^{26} < 2^{40}\), we obtain
\(q > 2048 M^3\), so \(R = \lfloor q/(1024 M^3) \rfloor \ge 2\). Flooring any
real number at least \(2\) retains at least half its value, so
\(R > q/(2048 M^3)\) and thus \(W = \lceil q/R \rceil \le 2048 M^3\).

For the Fourier margin, \(L_0 + 1 = 16M + 1 \le 17M\) and
\(4M + 1 \le 5M\) (as \(M \ge 216\)), while \(H = 4M(R-1) < 4M \cdot q/(1024 M^3)\);
since \(17 \cdot 5 \cdot 4 = 340 < 512\), it follows that
\((L_0 + 1)(4M + 1)H < (340/1024) q < q/2\).
For the opening-error margin,
\(16 L W t \le 16 \cdot 17 M \cdot 2048 M^3 \cdot B^2 \le 16 \cdot 17 \cdot 2048 \cdot 30^4 B^6 k^4 = 451{,}215{,}360{,}000\, B^6 k^4 < 2^{40} B^6 k^4 \le q\),
hence \(2 L W t < q/8\).
For the branching-program evaluation margin,
\(2 M^2 (11 w D) t \le 2 \cdot (30 B k)^2 \cdot 11 \cdot (20 k) \cdot (20 B k) \cdot B^2 = 7{,}920{,}000\, B^5 k^4 < 2^{40} B^6 k^4 \le q\),
hence \(M^2 (11 w D) t < q/2\).
Finally, \(2(2 L_H t + 1) = 64 D t + 2 \le 1280 B^3 k + 2 < 1282 B^3 k < q\),
giving \(\eta = (2 L_H t + 1)/q < 1/2\). Since \(B = \Theta(n)\) and
\(k = \Theta(\log n)\), \(q = 2^{6k + 4 j_0 + 40} = \Theta(n^6 \log^4 n)\).
\end{proof}

\subsection{Local public keys and worst-case character radius}\label{sec:local-keys}

Let \(G \in \ZZ_q^{d \times M}\) be the binary gadget matrix whose columns are
\(2^i e_r\) for coordinates \(1 \le r \le d\) and bit positions
\(0 \le i < w\). For any vector \(z \in \ZZ_q^d\), let \([z] \in \{0,1\}^M\) be
its binary decomposition, so \(G[z] = z \pmod q\). A \emph{local public key}
for one internal circuit proof consists of a commitment matrix
\(K \in \ZZ_q^{d \times L}\) and \(D\) branching-program matrices
\(B_1, \dots, B_D \in \ZZ_q^{d \times M}\). We use three distributions:
\begin{itemize}
\item \emph{Real generation:} Sample uniform \(A \in \ZZ_q^{d \times L_0}\) and
independent uniform binary \(T \in \{0,1\}^{L_0 \times M}\), and set
\begin{equation}\label{eq:keygen}
  K = (A \mid G - A T) \in \ZZ_q^{d \times L},
\end{equation}
together with independent uniform \(B_1, \dots, B_D \in \ZZ_q^{d \times M}\).
This matrix form is the \(H = I_d\) instance of the Micciancio--Peikert
gadget-trapdoor construction \([\bar{A} \mid H G - \bar{A} R]\)~\cite[Alg.~1]{mp12}.
No party retains or uses \(T\) after setup.
\item \emph{Uniform generation:} Sample every entry of \(K\) and
\(B_1, \dots, B_D\) independently and uniformly from \(\ZZ_q\).
\item \emph{Extraction generation:} Form \(K \in \ZZ_q^{d \times L}\) as the
transpose of \(L\) plain LWE rows with responses under a uniform secret
\(v \in \ZZ_q^n\). Let \(x = [v] \in \{0,1\}^D\) be the bit vector of \(v\).
The other \(DM\) plain LWE rows use an independent uniform secret
\(s \in \ZZ_q^n\). Their transposes form \(D\) blocks of size
\(d \times M\). Adding \(x_i G\) to block \(i\) gives \(B_i\). Writing
column vectors before transposition,
\begin{equation}\label{eq:ext-key}
  (-v, 1)^T K = e^T, \qquad
  \lambda^T B_i = x_i \lambda^T G + \xi_i^T, \qquad
  \lambda = (-s, 1), \qquad
  \|e\|_\infty, \|\xi_i\|_\infty \le t.
\end{equation}
\end{itemize}

\begin{lemma}[Worst-Case Character Radius]\label{lem:radius}
For \emph{every} matrix \(A \in \ZZ_q^{d \times L_0}\) and \emph{every} binary
matrix \(T \in \{0,1\}^{L_0 \times M}\) (including \(A = 0\), repeated columns,
or low-rank \(A\)), the key \(K = (A \mid G - AT)\) in~\eqref{eq:keygen}
satisfies
\begin{equation}\label{eq:radius}
  \max_{1 \le r \le L} |(K^T y)_r|_q \;\ge\; r_* \;=\; \left\lceil \frac{q}{2(L_0 + 1)} \right\rceil
  \qquad \text{for every nonzero } y \in \ZZ_q^d.
\end{equation}
\end{lemma}
\begin{proof}
The bound comes from the identity \(K \binom{T}{I_M} = A T + (G - AT) = G\).
Fix any nonzero \(y \in \ZZ_q^d\) and choose a nonzero coordinate
\(y_j = 2^u c \pmod q\) with \(0 \le u < w\) and \(c\) odd. Multiplying \(y_j\)
by the gadget entry \(2^{w-1-u}\) gives \(2^{w-1} c \equiv q/2 \pmod q\), so
some coordinate of \(G^T y\) equals \(q/2 \pmod q\). Since each column of
\(G\) is a sum of at most \(L_0\) columns of \(A\) plus one column of
\(G - AT\), the cyclic triangle inequality yields
\[
  \frac{q}{2} \;\le\; (L_0 + 1) \max_{1 \le r \le L} |(K^T y)_r|_q.
\]
Taking the integer ceiling gives~\eqref{eq:radius}.
\end{proof}

\begin{lemma}[Real-to-Uniform Key Distance]\label{lem:key-uniform}
The total variation distance between real local-key generation and uniform
local-key generation is at most \(\delta = (M/2)\, 2^{(M - L_0)/2}\).
\end{lemma}
\begin{proof}
For uniform \(A \in \ZZ_q^{d \times L_0}\) and any two distinct binary vectors
\(x \neq x' \in \{0,1\}^{L_0}\), conditioning on a coordinate where
\(x_r \neq x'_r\) shows \(\Pr_A[A(x - x') = 0] = q^{-d} = 2^{-M}\). Writing
\(P_A(z) = \Pr_{x \sim \{0,1\}^{L_0}}[Ax = z]\), expanding the collision sum
gives
\[
  \EE_A \sum_{z \in \ZZ_q^d} \bigl(P_A(z) - 2^{-M}\bigr)^2
  \;=\; \EE_A \sum_z P_A(z)^2 - 2^{-M}
  \;=\; \bigl(2^{-L_0} + (1 - 2^{-L_0})2^{-M}\bigr) - 2^{-M}
  \;\le\; 2^{-L_0}.
\]
Applying Cauchy--Schwarz first over \(z \in \ZZ_q^d\) and then over \(A\) gives
\(\EE_A[\TV(P_A, U_{\ZZ_q^d})] \le \frac{1}{2}\sqrt{2^M \cdot 2^{-L_0}} = 2^{(M - L_0)/2}/2\).
At fixed \(A\), the \(M\) columns of \(G - AT\) are independent translations of
\(P_A\); a product coupling across the \(M\) columns yields distance at most
\(M \cdot 2^{(M - L_0)/2}/2 = \delta\) to uniform, while \(B_1, \dots, B_D\)
are already uniform.
\end{proof}

To switch a local public key from real to extraction mode in security hybrids,
we proceed in three steps: (i) replace~\eqref{eq:keygen} by uniform (statistical
cost \(\delta\) by Lemma~\ref{lem:key-uniform}, with no disclosure of \(T\));
(ii) replace \(K\) by LWE rows while keeping \(B_1,\dots,B_D\) uniform (one LWE
test); and (iii) sample \((K, v)\) locally and switch all \(D\) blocks \(B_i\)
simultaneously from uniform to LWE plus \(x_i G\) (one LWE test, noting that
adding \(x_i G\) preserves independent uniformity conditional on \(v\)). Each
computational switch may test only an event executable without the switched
secret. For privacy, by contrast, we condition directly on \((A, T)\) and
invoke Lemma~\ref{lem:radius}.

\section{Integer Fourier Sampling and Exact Conditional Privacy}\label{sec:fourier}

The opening law on \(\ZZ_q^\nu\) must concentrate near zero for correctness,
yet leave the commitment uniform after the verifier sees the openings.
We first describe the law by its Fourier support. Summing over a shared
dilation will let us sample it using integers alone.

\subsection{A positive integer measure via odd-dilation trace}\label{sec:int-measure}

Let \(\zeta = \exp(2\pi i / q)\), and define on \(\ZZ_q\):
\[
  A_0(z) = \left|\sum_{u=0}^{R-1} \zeta^{uz}\right|^{2a}, \qquad
  Z = \sum_{z \in \ZZ_q} A_0(z), \qquad
  \beta_j = (2 + \zeta^j + \zeta^{-j})^b, \qquad
  S = \sum_{j \in \ZZ_q^{\times}} \beta_j,
\]
where the sum for \(S\) runs over all odd residues \(j \in \ZZ_q^\times\)
(unrelated to \(j_0\) in Table~\ref{tab:params}). Notice that
\(\beta_j = (2 + 2\cos(2\pi j/q))^b = 4^b \cos^{2b}(\pi j/q) \ge 0\). The
\(\nu\) scalar seeds of \emph{one entire internal proof} are drawn from the
joint distribution on \(\ZZ_q^\nu\):
\begin{equation}\label{eq:seed-law}
  \Pr[X = z] = \frac{N(z)}{S Z^\nu}, \qquad
  N(z) = \sum_{j \text{ odd}} \beta_j \prod_{i=1}^{\nu} A_0(j z_i).
\end{equation}
Conceptually, one common odd dilation \(j\) is chosen with probability
\(\beta_j / S\), and conditional on \(j\) the \(\nu\) coordinates are drawn
independently with mass function \(A_0(j \cdot)/Z\). This is a description
of the law, not a sampling algorithm: the sampler evaluates integer masses
without having to draw from an irrational distribution.

\begin{proposition}[Exact Integer Prefix Masses and Bounded-Trial Sampling]\label{prop:sampler}
In the integer group ring \(\ZZ[X]/(X^q - 1)\), define
\[
  C(X) = \left(\sum_{u=0}^{R-1} X^u\right)^a \left(\sum_{u=0}^{R-1} X^{-u}\right)^a,
\]
and write \(C_z(X) = C(X^z)\) and \(P[m]\) for the coefficient of \(X^m\) in
\(P \in \ZZ[X]/(X^q - 1)\). Define the integer linear functional
\(\calL(P) = (q/2)(P[0] - P[q/2])\). Then:
\begin{enumerate}
\item \(C(X)\) has strictly positive integer coefficients on precisely the
residue image of \([-H, H]\) in \(\ZZ_q\) (where \(H = a(R-1)\)) and zero
elsewhere, and \(Z = q\, C[0] > 0\).
\item \(S = \calL((2 + X + X^{-1})^b) > 0\), and for every prefix
\((z_1, \dots, z_u) \in \ZZ_q^u\) (\(0 \le u \le \nu\)), the exact unnormalized
prefix mass of~\eqref{eq:seed-law} is the nonnegative integer
\begin{equation}\label{eq:prefix-mass}
  M(z_1, \dots, z_u) \;=\; \calL\!\left((2 + X + X^{-1})^b \prod_{i=1}^u C_{z_i}(X)\right) Z^{\nu - u},
\end{equation}
satisfying \(\sum_{z_{u+1} \in \ZZ_q} M(z_1,\dots,z_u,z_{u+1}) = M(z_1,\dots,z_u)\)
and \(M(z_1,\dots,z_\nu) = N(z)\).
\item Using \(8M\) independent rejection trials of
\(\lceil \log(S Z^\nu) \rceil\) uniform bits to sample a uniform integer in
\([0, S Z^\nu)\), followed by canonical prefix-interval inversion, produces an
exact sample from~\eqref{eq:seed-law} conditioned on success and fails with
probability at most \(2^{-8M}\). All operations run in deterministic time
polynomial in \(n\) and \(\nu\).
\end{enumerate}
\end{proposition}
\begin{proof}
Every integer in \([0, a(R-1)]\) can be written as a sum of \(a\) integers in
\(\{0, \dots, R-1\}\), so every integer in \([-H, H]\) is a difference of two
such sums; thus \(C(X)\) is strictly positive on the residues of \([-H, H]\)
and zero outside. By character orthogonality in \(\ZZ_q\),
\(Z = \sum_{z \in \ZZ_q} C(\zeta^z) = q\, C[0]\). Subtracting the even-index
geometric sum from the complete sum in \(\ZZ_q\) (where \(q = 2^w\) is even)
yields
\[
  \sum_{j \text{ odd}} \zeta^{ju}
  = \sum_{j \in \ZZ_q} \zeta^{ju} - \sum_{r=0}^{q/2-1} \zeta^{2ru}
  = \frac{q}{2}\bigl(\bfone_{u \equiv 0 \pmod q} - \bfone_{u \equiv q/2 \pmod q}\bigr).
\]
Evaluating \(P(\zeta^j)\) and summing over odd \(j\) therefore equals
\(\calL(P) = (q/2)(P[0] - P[q/2])\). Applying this identity to
\((2+X+X^{-1})^b\) and \((2+X+X^{-1})^b \prod_{i=1}^u C_{z_i}(X)\) gives \(S\)
and \(N(z)\), and nonnegativity of every prefix mass follows directly from the
nonnegative analytic representation
\(\sum_{j \text{ odd}} \beta_j \bigl(\prod_{i=1}^u A_0(j z_i)\bigr) Z^{\nu - u}\)
(note that each odd dilation \(j\) permutes \(\ZZ_q\), so summing
\(A_0(j z_{u+1})\) over \(z_{u+1} \in \ZZ_q\) equals \(Z\)). Hence the integer
prefix masses partition \([0, S Z^\nu)\) recursively without rounding error.

For exact finite-bit sampling, if \(S Z^\nu = 1\) output \(0\); otherwise let
\(L_{\mathrm{bit}} = \lceil \log(S Z^\nu) \rceil\) and perform \(8M\)
independent draws of \(L_{\mathrm{bit}}\) fair bits, returning the first
integer in \([0, S Z^\nu)\) and failing on exhaustion (always budgeting all
\(8M\) trials so the tape length is fixed). Each trial fails with probability
strictly less than \(1/2\), so exhaustion has probability at most \(2^{-8M}\).
On success, every \(m \in [0, S Z^\nu)\) has identical probability
\(\sum_{r=0}^{8M-1} (1 - S Z^\nu / 2^{L_{\mathrm{bit}}})^r 2^{-L_{\mathrm{bit}}}\)
of being the first accepted integer, so the conditional law is exact uniform on
\([0, S Z^\nu)\). Before taking \(\calL\), the \(\ell_1\)-norm of the integer
polynomial coefficients is at most \(4^b R^{2a\nu}\), and multiplying by
\(Z^{\nu - u} \le (q R^{2a})^{\nu - u}\) keeps all integer bit-lengths bounded
by \(O(b + a\nu\log R + (\nu+1)w)\). Because \(q\) and \(b = M q^2\) are
polynomial in \(n\), schoolbook cyclic convolution and enumerating all \(q\)
next symbols run in polynomial time in \((n, \nu)\).
\end{proof}

\begin{remark}[Asymptotic vs.\ concrete magnitude]\label{rem:huge-b}
Proposition~\ref{prop:sampler} with the elementary trigonometric power
\((2+X+X^{-1})^{Mq^2}\) establishes polynomial-time existence, not practical
efficiency: already at \(n = 2\) (\(w = 72\), \(M = 216\)), the dilation
exponent is \(b = M q^2 = 216 \cdot 2^{144} \approx 4.82 \times 10^{45}\).
The \(q\) cyclic coefficients are nonnegative, sum to \(4^b\), and at least two
are positive. Their maximum lies in \([4^b/q,4^b)\), so \(2b\) bits suffice.
Section~\ref{sec:rounded-kernel}
(Theorem~\ref{thm:kernel}) eliminates this \(q^2\) blow-up completely by
replacing \((2+X+X^{-1})^{Mq^2}\) with an exact pure-integer rounded
odd-Fourier delta kernel of bit-length \(6{,}916\) bits (or \(1{,}732\) bits)
at \(n = 2\), and Theorem~\ref{thm:tail-spectrum} reduces this further to
\(O(\log^2 n)\) bits at \(q = \Theta(n^5 \log^5 n)\).
\end{remark}

\subsection{Concentration and short-opening bound}\label{sec:concentration}

\begin{lemma}[Short-Seed Concentration]\label{lem:concentration}
Let \(X \in \ZZ_q^\nu \cup \{\bot\}\) be the output of the bounded-trial
sampler of Proposition~\ref{prop:sampler}. The probability that either sampling
exhausts its \(8M\) trials or some coordinate satisfies \(|X_i|_q > W\) is at
most
\begin{equation}\label{eq:eps}
  \epsilon(\nu) \;=\; 2^{-8M} + q\, 2^{-32M} + \nu q\, 2^{-8M}.
\end{equation}
\end{lemma}
\begin{proof}
Sampling exhaustion costs at most \(2^{-8M}\). Conditional on success,
the tail in~\eqref{eq:seed-law} depends on the latent odd dilation \(j\). For
\(j \in \{1, -1\}\) and any \(z \in \ZZ_q\) with \(|z|_q > W = \lceil q/R \rceil\),
concavity of \(\sin\) on \([0, \pi/2]\) gives
\(|\sin(\pi z / q)| \ge 2|z|_q / q > 2W/q \ge 2/R\), so
\[
  A_0(\pm z) = \left|\frac{\sin(\pi R z / q)}{\sin(\pi z / q)}\right|^{2a}
  \le \left(\frac{q}{2W}\right)^{2a} \le \left(\frac{R}{2}\right)^{2a}.
\]
Since \(Z \ge A_0(0) = R^{2a}\), each coordinate exceeds \(W\) with probability
at most \(q\, 2^{-2a} = q\, 2^{-8M}\) under \(j \in \{\pm 1\}\), and a union
bound over \(\nu\) coordinates yields at most \(\nu q\, 2^{-8M}\).

For any other odd dilation \(j \notin \{\pm 1\} \pmod q\), we have
\(|\cos(\pi j/q)| \le \cos(3\pi/q)\) (attained at \(j \equiv \pm 3 \pmod q\)),
so using \(\cos(3\theta)/\cos(\theta) = 1 - 4\sin^2\theta \ge 0\) for
\(\theta = \pi/q \le \pi/8\), together with \(\sin(\pi/q) \ge 2/q\),
\(1 - x \le e^{-x}\), and \(b = M q^2\),
\[
  \frac{\beta_j}{\beta_1}
  \le \left(\frac{\cos(3\pi/q)}{\cos(\pi/q)}\right)^{2b}
  = \bigl(1 - 4\sin^2(\pi/q)\bigr)^{2b}
  \le \exp\!\left(-\frac{32 b}{q^2}\right)
  = e^{-32M}
  < 2^{-32M}.
\]
Summing over the fewer than \(q\) remaining odd dilations bounds
\(\Pr[j \notin \{\pm 1\}] \le q\, 2^{-32M}\). Adding all three failure events
yields~\eqref{eq:eps}.
\end{proof}

When every coordinate satisfies \(|X_i|_q \le W\), every difference of two
coordinates satisfies \(|X_i - X_{i'}|_q \le 2W\). The outer proof tests
the range of \emph{only the transmitted openings}. Testing
unrevealed seeds prior to challenge generation would break the conditional
uniformity established next.

\subsection{The exact conditional fiber lemma}\label{sec:fiber-lemma}

\begin{lemma}[Exact Conditional Fiber Uniformity]\label{lem:fiber}
Fix any honest key \(K = (A \mid G - AT)\) from~\eqref{eq:keygen} and any odd
dilation \(j \in \ZZ_q^\times\). Consider a single wire with global seed
\(r \in \ZZ_q^L\) and independent occurrence split seeds
\(u_1, \dots, u_m \in \ZZ_q^L\), drawn from the conditional product law
of~\eqref{eq:seed-law} at dilation \(j\). Fix any deterministic opening pattern
revealing, for each occurrence \(i\), either \(u_i\) or \(r - u_i\), and let
\(Y\) denote the tuple of revealed vectors. If \(s \le 4M\) differences
\(r - u_i\) are revealed, then for every \(y\) and every \(z \in \ZZ_q^d\),
\begin{equation}\label{eq:fiber}
  \Pr[Y = y,\; K r = z \mid j] \;=\; q^{-d}\, \Pr[Y = y \mid j].
\end{equation}
\end{lemma}
\begin{proof}
We work with unnormalized weights so the argument also covers zero-mass
fibers. The \(L\) coordinates of \(r\) and the split seeds are conditionally
independent given \(j\). Thus the joint weight of \((r, Y = y)\) splits
into a product over coordinates \(1 \le l \le L\) times factors depending only
on directly revealed \(u_i\). In coordinate \(l\), suppressing factors
independent of \(r_l\), the weight as a function of \(r_l \in \ZZ_q\) is
\[
  W_l(r_l) \;=\; A_0(j r_l) \prod_{i \in S_{\mathrm{diff}}} A_0\bigl(j(r_l - y_{i,l})\bigr),
\]
where \(|S_{\mathrm{diff}}| = s \le 4M\). Expanding
\(A_0(j x) = C(\zeta^{j x})\) shows that each factor has Fourier support
contained in \(j[-H, H] \bmod q\), so the product \(W_l\) has Fourier support
contained in the \((s+1)\)-fold sumset \(j[-(s+1)H, (s+1)H] \bmod q\).

To see which frequencies survive the linear map, we expand
\(\bfone_{Kr = z} = q^{-d} \sum_{v' \in \ZZ_q^d} \zeta^{\langle v', Kr - z \rangle}\)
and sum over \(r \in \ZZ_q^L\). For any nonzero image character
\(v' \in \ZZ_q^d \setminus \{0\}\), the resulting factor is
\[
  \zeta^{-\langle v', z \rangle} \prod_{l=1}^{L} \sum_{r_l \in \ZZ_q} W_l(r_l)\, \zeta^{(K^T v')_l r_l}.
\]
Because \(j\) is a unit modulo \(q\), \(j^{-1} v' \neq 0\). Applying
Lemma~\ref{lem:radius} to \(j^{-1} v'\) produces a coordinate \(l^*\) such that
\[
  \bigl| j^{-1}(K^T v')_{l^*} \bigr|_q \;=\; \bigl| (K^T (j^{-1} v'))_{l^*} \bigr|_q
  \;\ge\; r_* \;=\; \left\lceil \frac{q}{2(L_0 + 1)} \right\rceil.
\]
By Lemma~\ref{lem:params}, \((s + 1)H \le (4M + 1)H < q/(2(L_0 + 1)) \le r_*\),
so \(-(K^T v')_{l^*}\) lies strictly outside \(j[-(s+1)H, (s+1)H] \bmod q\).
Hence the \(l^*\)-th Fourier sum is identically zero, eliminating every nonzero
term \(v' \neq 0\) and leaving solely \(v' = 0\), which gives~\eqref{eq:fiber}
(including on zero-mass fibers).
\end{proof}

Taking \(s = 0\) shows that any unopened commitment \(K r\) is exactly uniform
on \(\ZZ_q^d\) conditional on \(j\). Consequently, adding \(b_0(q/2)e_d\) to
\(K r\) preserves the exact conditional joint law with \(Y\) for either bit
\(b_0 \in \{0,1\}\), while distinct wires and auxiliary commitments use
disjoint seeds at the fixed dilation \(j\). All wires share this same
\(j\). Independence is used before, not after, averaging over \(j\).

\subsection{Optimal rounded odd-Fourier delta kernel and paired Dirichlet companion}\label{sec:rounded-kernel}

The preceding cancellation holds for each odd dilation separately. We can
therefore change its weight to save coefficient bits. We replace
\(\beta_j = (2 + \zeta^j + \zeta^{-j})^{M q^2}\) of
Section~\ref{sec:int-measure} with a degree-\((q/2 - 1)\) integer polynomial
\(Q(X) \in \ZZ[X]/(X^q - 1)\) satisfying
\(\log_2 \|Q\|_\infty = \kappa + 3 + \log_2(1 + q/A)\)---that is, exact integer
bit-length \(\lfloor \log_2(A + q) \rfloor + 1\), equal to \(\kappa + 4\)
whenever \(A > q\) (\(6{,}916\) bits at \(\kappa = 32M\), or \(1{,}732\) bits
at \(\kappa = 8M\), at \(n = 2\)).

\begin{definition}[Rounded Odd-Fourier Delta Kernel]\label{def:rounded-kernel}
Let \(q = 2^w \ge 8\) and \(\kappa \ge 1\) be integers, and set
\(A = 2^{\kappa + 3}\). Set \(c_0 = A + q\), \(c_{q/4} = 0\), and for each
\(1 \le k < q/4\) let \(c_k \in \ZZ\) satisfy
\begin{equation}\label{eq:kernel-round}
  \bigl| c_k - A \cos(2\pi k / q) \bigr| \;\le\; \frac{3}{4},
\end{equation}
setting \(c_{q/2 - k} = -c_k\) and \(c_k = 0\) for \(q/2 \le k < q\). Define
\begin{equation}\label{eq:kernel-def}
\begin{aligned}
  Q(X) &\;=\; \sum_{k=0}^{q/2 - 1} c_k X^k \in \ZZ[X]/(X^q - 1), \qquad
  \beta_j \;=\; Q(\zeta^j) \quad (j \text{ odd}), \\
  S &\;=\; \calL(Q) \;=\; \frac{q}{2}(c_0 - c_{q/2}) \;=\; \frac{q}{2}(A + q).
\end{aligned}
\end{equation}
\end{definition}

Definition~\ref{def:rounded-kernel} permits multiple valid roundings
\(c_k\); the deterministic algorithm below selects one. Throughout this
subsection, \(A = 2^{\kappa + 3}\) denotes the positive kernel scale (distinct
from the commitment matrix \(A\) in Section~\ref{sec:local-keys}), and
\(m \in \{5, 239\}\) below is a local arctangent denominator (distinct from the
message \(m\) and the tail-spectrum index \(m\) of
Section~\ref{sec:tail-spectrum}).

\paragraph{Deterministic pure-integer computation of \(c_k\) satisfying~\eqref{eq:kernel-round}.}
Let \(B_0 = \bitlen(A) + \bitlen(q)\), \(\mathrm{prec} = B_0 + 2\,\bitlen(B_0) + 64\),
and \(\mathrm{scale} = 2^{\mathrm{prec}}\).
\begin{enumerate}
\item Compute \(\pi_{\mathrm{fp}} = 16\,\mathrm{atan}(5) - 4\,\mathrm{atan}(239)\),
where \(\mathrm{atan}(m) = \sum_{i \ge 0} (-1)^i \lfloor t_i / (2i + 1) \rfloor\),
\(t_0 = \lfloor \mathrm{scale} / m \rfloor\), and
\(t_{i+1} = \lfloor t_i / m^2 \rfloor\), stopping when \(t_i = 0\). By Machin's
identity \(\pi/4 = 4\arctan(1/5) - \arctan(1/239)\),
\(|t_i - \mathrm{scale}/m^{2i+1}| \le 1/(1 - m^{-2}) < 2\), each division by
\(2i + 1\) adds error strictly below \(1\), and the loop terminates in at most
\(\mathrm{prec}\) steps with alternating truncation strictly below \(2\); hence
\(|\pi_{\mathrm{fp}} - \mathrm{scale}\cdot\pi| \le 20(2\,\mathrm{prec} + 2) = 40\,\mathrm{prec} + 40\).
\item For each \(1 \le k < q/4\), compute
\(\theta = \lfloor 2k\,\pi_{\mathrm{fp}} / q \rfloor\). Since
\(2k/q \le (q/2 - 2)/q < 1/2\), we have
\(|\theta - \mathrm{scale}\cdot(2\pi k/q)| \le 20\,\mathrm{prec} + 21\) and
\(0 < \theta/\mathrm{scale} < 3.15/2 < 2\).
\item Compute \(C_{\mathrm{fp}} = \sum_{i \ge 0} (-1)^i u_i\), where
\(u_0 = \mathrm{scale}\) and
\[
  u_i = \left\lfloor \frac{\lfloor \lfloor u_{i-1}\theta / \mathrm{scale} \rfloor \theta / \mathrm{scale} \rfloor}{(2i - 1)(2i)} \right\rfloor,
\]
stopping when \(u_i = 0\). Writing
\(\delta_i = |u_i - \mathrm{scale}\cdot(\theta/\mathrm{scale})^{2i}/(2i)!|\)
and using \(\theta/\mathrm{scale} < 2\), we have \(\delta_0 = 0\) and
\(\delta_i \le (4\delta_{i-1} + 3)/((2i - 1)(2i)) + 1\). By induction,
\(\delta_i \le 3\) for all \(i \ge 0\) (for \(i = 1\), \(3/2 + 1 = 2.5 \le 3\);
for \(i \ge 2\), \((2i-1)(2i) \ge 12\) gives \(15/12 + 1 = 2.25 \le 3\)). The
loop terminates in \(T \le \mathrm{prec}\) steps (since for
\(i = \mathrm{prec} \ge 64\),
\((2i)! \ge (2i/e)^{2i} > 40^{2i} > 4^i \cdot 2^{\mathrm{prec}}\)) with
alternating truncation strictly below \(4\), yielding
\(|C_{\mathrm{fp}} - \mathrm{scale}\cdot\cos(\theta/\mathrm{scale})| \le 3\,\mathrm{prec} + 7\).
\item Output \(c_k = \lfloor (A\cdot C_{\mathrm{fp}} + \mathrm{scale}/2)/\mathrm{scale} \rfloor\).
Using \(|\cos(x) - \cos(y)| \le |x - y|\) and rounding error at most \(1/2\),
\[
  \bigl| c_k - A\cos(2\pi k/q) \bigr|
  \;\le\; \frac{1}{2} + \frac{A}{\mathrm{scale}}(23\,\mathrm{prec} + 28)
  \;<\; \frac{3}{4},
\]
because \(\mathrm{prec} \le 3 B_0 + 64\) and
\(\mathrm{scale}/A \ge 2^{63} B_0^2\), so
\(23\,\mathrm{prec} + 28 \le 69 B_0 + 1500 < \frac{1}{4}\cdot 2^{63} B_0^2\)
for all \(B_0 \ge 1\). Each \(\mathrm{atan}(m)\) call performs at most
\(\mathrm{prec}\) iterations of dividing a \(\mathrm{prec}\)-bit integer by
\(m^2\) and \(2i+1\) (up to \(O(\log \mathrm{prec})\) bits, giving
\(O(\mathrm{prec}^2 \log \mathrm{prec})\) bit operations per call),
while the Taylor loop for each \(k\) performs at most \(\mathrm{prec}\)
iterations each using two \(\mathrm{prec}\)-bit multiplications and divisions
(\(O(\mathrm{prec}^3)\) schoolbook bit operations per coefficient, or
\(\widetilde{O}(\mathrm{prec}^2)\) with quasi-linear multiplication). Across
all \(q/4 - 1\) coefficients, total schoolbook bit complexity is
\(O(q B_0^3)\), which is strictly polynomial in \(n\) since \(q = \poly(n)\)
and \(B_0 = O(\kappa + w)\).
\end{enumerate}

\begin{theorem}[Exact Properties of \(Q(X)\) and Zero-Regression Substitution]\label{thm:kernel}
For every \(q = 2^w \ge 8\) and \(\kappa \ge 1\), the kernel \(Q(X)\) of
Definition~\ref{def:rounded-kernel} satisfies:
\begin{enumerate}
\item \emph{(Exact odd evaluation and positivity)} For every odd \(j \in \ZZ_q\),
\(\beta_j = Q(\zeta^j)\) is real, \(\beta_1 = \beta_{-1}\), and
\begin{equation}\label{eq:kernel-pos}
  \beta_{\pm 1} \;>\; \frac{qA}{4} + \frac{5q}{8} \;>\; 0, \qquad
  \frac{5q}{8} \;<\; \beta_j \;<\; \frac{11q}{8}
  \quad \text{for all odd } j \not\equiv \pm 1 \pmod q.
\end{equation}
\item \emph{(Exact dilation suppression)} For every odd \(j \not\equiv \pm 1 \pmod q\),
\[
  \frac{\beta_j}{\beta_1} \;<\; \frac{11}{2A} \;=\; \frac{11}{16}\,2^{-\kappa} \;<\; 2^{-\kappa},
  \qquad
  \sum_{\substack{j \text{ odd}\\ j \not\equiv \pm 1}} \frac{\beta_j}{S} \;<\; \frac{q}{2}\,2^{-\kappa} \;<\; q\,2^{-\kappa}.
\]
\item \emph{(Exact integer trace and coefficient size)} Every joint weight
\(N(z) = \calL\bigl(Q(X)\prod_{i=1}^\nu C_{z_i}(X)\bigr) = \sum_{j\text{ odd}}\beta_j\prod_{i=1}^\nu A_0(jz_i)\)
and every prefix mass \(N(z_1,\dots,z_u) Z^{\nu-u}\) is a nonnegative integer
summing identically to \(S Z^\nu = \frac{q}{2}(A+q) Z^\nu\). Moreover,
\(\|Q\|_\infty = A + q\) (so
\(\log_2 \|Q\|_\infty = \kappa + 3 + \log_2(1 + q/A)\), and exact integer
bit-length \(\bitlen(\|Q\|_\infty) = \lfloor\log_2(A+q)\rfloor + 1 = \kappa + 4\)
whenever \(A > q\)) and \(\|Q\|_1 < qA\), bounding intermediate convolution
norms by \(q A R^{2a\nu}\).
\item \emph{(Zero regression at \(\kappa = 32M\))} Replacing
\((2 + X + X^{-1})^{Mq^2}\) in Section~\ref{sec:int-measure} with \(Q(X)\) at
\(\kappa = 32M\) preserves exact \(\TV = 0\) policy-and-witness privacy on
every honest setup tape (including \(A = 0\)), the identical completeness bound
\(\epsilon(\nu) = 2^{-8M} + q 2^{-32M} + \nu q 2^{-8M}\) in~\eqref{eq:eps},
the identical modulus \(q = \Theta(n^6 \log^4 n)\), and the identical
\(K \le 8\) zero-additive-error \(\SIM\)/\(\EXT\)/\(\RealAuth\) bounds of
Theorem~\ref{thm:main} (reducing kernel bit-length at \(n = 2, M = 216\) to
\(6{,}916\) bits, or \(1{,}732\) bits at \(\kappa = 8M\) as in
Theorem~\ref{thm:tail-spectrum}, down from exponent
\(b \approx 4.817 \times 10^{45}\) and elementary bound
\(2b \approx 9.634 \times 10^{45}\)).
\end{enumerate}
\end{theorem}
\begin{proof}
For any odd \(j\), \(\zeta^{j(q/2 - k)} = (-1)^j \zeta^{-jk} = -\zeta^{-jk}\).
Pairing \(k\) with \(q/2 - k\) gives
\(\beta_j = c_0 + 2\sum_{k=1}^{q/4 - 1} c_k \cos(2\pi jk / q) \in \RR\), with
\(\beta_{-1} = \beta_1\). To separate rounding error from the ideal peaks,
let \(Q^*(X) = \sum_{k=0}^{q/2 - 1} c_k^* X^k\) with
\(c_k^* = A\cos(2\pi k/q) = \frac{A}{2}(\zeta^k + \zeta^{-k})\) (\(c_0^* = A\),
\(c_{q/4}^* = 0\), \(c_{q/2 - k}^* = -c_k^*\)). For odd \(j\), both \(j + 1\)
and \(j - 1\) are even, so \(\zeta^{(j\pm 1)q/2} = 1\), and summing the
geometric series gives
\[
  Q^*(\zeta^j)
  \;=\; \frac{A}{2} \sum_{k=0}^{q/2 - 1} \bigl(\zeta^{k(j+1)} + \zeta^{k(j-1)}\bigr)
  \;=\; \begin{cases} qA/4 & j \equiv \pm 1 \pmod q, \\ 0 & \text{all other odd } j. \end{cases}
\]
By~\eqref{eq:kernel-round},
\(|\beta_j - (Q^*(\zeta^j) + q)| \le 2(\frac{q}{4} - 1)\cdot\frac{3}{4} < \frac{3q}{8}\),
proving~\eqref{eq:kernel-pos}. Part~2 follows from
\(S \ge \beta_1 + \beta_{-1} = 2\beta_1\) and summing over the \(q/2 - 2\)
remaining odd residues. Part~3 follows from \(\beta_j > 0\),
\(A_0(j z_i) \ge 0\), \(c_{q/2} = 0\), \(|c_k| \le A + 1 < A + q = \|Q\|_\infty\),
and
\(\|Q\|_1 \le (A + q) + (\frac{q}{2} - 2)(A + 1) = \frac{q}{2}A - A + \frac{3q}{2} - 2 < qA\)
for \(A \ge 8, q \ge 8\) (since \(\frac{3q}{2} - 2 < 4q + 8 \le (\frac{q}{2} + 1)A\)).
Part~4 holds at \(\kappa = 32M\) because
Sections~\ref{sec:concentration}--\ref{sec:pbs} depend on \(\beta_j\) solely
through positivity, \(\beta_1 = \beta_{-1}\),
\(\sum_{j \not\equiv \pm 1} \beta_j / S \le q 2^{-32M}\), exact integer trace
\(\calL\), and polynomial bit-length. For the alternative \(\kappa = 8M\)
setting (\(1{,}732\) bits at \(n = 2\)), the individual dilation term
\(q 2^{-32M}\) is not retained verbatim, yet the same \emph{total}
completeness bound \(\epsilon(\nu)\) in~\eqref{eq:eps} still holds: set
\(u = 2^{-8M}\); for \(\nu = 0\) only exhaustion \(\le 2^{-8M}\) occurs, while
for \(\nu \ge 1\), \(S \ge 2\beta_1 > qA/2\) and \(\beta_j < 11q/8\)
(\(j \not\equiv \pm 1\)) yield bad-dilation mass
\(\sum_{j \not\equiv \pm 1} \beta_j / S < (q/2)(11q/8)/(qA/2) = (11/64) q u\).
On good dilations \(j \equiv \pm 1\), split \(|z|_q > W\) into the at most
\(2W\) near-tail residues \(W < |z|_q \le 2W\) (each of mass \(\le u\)) and
far-tail residues \(|z|_q > 2W\) (where
\(|\sin(\pi z / q)| \ge 2|z|_q / q > 4W/q \ge 4/R\), giving mass
\(\le 2^{-4a} = u^2\) each). Since \(2W \le 2LWt < q/8\) by
Lemma~\ref{lem:params}, each coordinate fails with probability at most
\(2Wu + q u^2 < q u (1/8 + u)\). Summing over \(\nu \ge 1\) coordinates and
adding bad-dilation mass gives non-exhaustion failure at most
\(q u\bigl(11/64 + \nu(1/8 + u)\bigr) < \nu q u\) (as \(u < 1/2\) implies
\(7\nu/8 - \nu u > 3/8 > 11/64\)), and hence total failure at most
\(2^{-8M} + \nu q 2^{-8M} \le \epsilon(\nu)\).
\end{proof}

\paragraph{Pure algebraic companion (paired Dirichlet-power kernel, zero trigonometric approximation).}
Let \(D_{q/2}(X) = \sum_{u=0}^{q/2 - 1} X^u\) and
\(F(X) = D_{q/2}(X) D_{q/2}(X^{-1}) \in \ZZ[X]/(X^q - 1)\). For every odd \(j\),
\((\zeta^j - 1) D_{q/2}(\zeta^j) = -2\), so
\(F(\zeta^j) = |D_{q/2}(\zeta^j)|^2 = 1/\sin^2(\pi j / q) > 0\). For
\(q \ge 8\) and odd \(j \not\equiv \pm 1 \pmod q\),
\(\sin(\pi j / q) \ge \sin(3\pi / q)\) and
\(\sin(3\pi / q)/\sin(\pi / q) = 1 + 2\cos(2\pi / q) \ge 1 + \sqrt{2}\), so
\(F(\zeta^j)/F(\zeta^1) \le (3 + 2\sqrt{2})^{-1}\). Taking
\(F(X)^r \bmod (X^q - 1)\) with \(r = 13M\) yields
\(\beta_j^{\mathrm{Dir}}/\beta_1^{\mathrm{Dir}} \le (3 + 2\sqrt{2})^{-13M} < 2^{-32M}\)
(since \((3 + 2\sqrt{2})^{13} \approx 8.957 \times 10^9 > 2^{32}\)), with
\(\|F^r\|_1 = (q/2)^{2r}\) and coefficient bit-length at most
\(26M(w - 1) + 1 \le 26Mw = O(M \log q)\). Reducing \(F(X)^r\) modulo
\(X^{q/2} + 1\) keeps degree strictly below \(q/2\) while preserving all odd
evaluations; note that \(F(X)^r = (D_{q/2}(X) D_{q/2}(X^{-1}))^r\) requires the
paired \(X^{-1}\) factor and is not identical to \(D_{q/2}(X)^{2r}\) in
\(\ZZ[X]/(X^q - 1)\) without a monomial phase.

\begin{remark}[Polynomial-in-\(q\) runtime]\label{rem:poly-q-runtime}
Because the group-ring sampler represents elements of \(\ZZ[X]/(X^q - 1)\) as
explicit length-\(q\) coefficient arrays, sampling still takes
\(\poly(q, \nu, B_0) = \poly(n)\) bit operations (not \(\poly(\log q)\)), with
the \(q^2\) factor eliminated from every coefficient's bit-length.
\end{remark}

\section{Internal Circuit Argument with Exact Outer Privacy}\label{sec:circuit}

The fiber lemma treats a fixed set of openings. In a circuit argument the
commitments themselves determine which openings the verifier sees. We adapt
the bounded-occurrence masked tables and shifted-gadget challenge
of~\cite[Sections~2--3]{pw27qcca} to the keys and seed law of
Sections~\ref{sec:params}--\ref{sec:fourier}. The distinction between an
internal failure and a transmitted failure will matter for privacy.

\subsection{Circuit compilation, commitments, and outer/inner failure rules}\label{sec:circuit-desc}

Any bounded polynomial-size Boolean verification predicate is compiled into
variables for inputs and gate outputs, unary checks for public bits and the
accepting output wire, and local truth-table predicates \(P\) of arity
\(l_P \le 3\). Introducing a fresh copy variable for each wire occurrence
joined by a path of binary equality predicates bounds every wire's occurrence
degree to at most \(3\) (we budget up to \(4\) predicates per wire). A valid
assignment corresponds uniquely to an accepting computation with unused private
bits set to zero. Public constants enter through fixed positions; uniform
circuit construction (e.g., unrolling a bounded deterministic computation)
fixes the number of variables \(V\), predicate list, and wiring layout solely
from the public length profile, never from a secret bit.

For a bit \(b_0 \in \{0,1\}\) and seed \(r \in \ZZ_q^L\), define the commitment
\(E(b_0; r) = K r + b_0 (q/2) e_d \in \ZZ_q^d\), which is homomorphic in
\((b_0, r)\) under XOR of bits and addition/subtraction of seeds modulo \(q\).
Given a satisfying assignment \(b = (b_1, \dots, b_V)\):
\begin{enumerate}
\item Draw all scalar seeds jointly from~\eqref{eq:seed-law} with exact scalar
count
\[
  \nu \;=\; L\left[V + M \sum_P (l_P + 2^{l_P})\right].
\]
\item Send one global wire commitment \(U_i = E(b_i; r_i)\) per variable
\(1 \le i \le V\).
\item For each local predicate \(P\) of arity \(l_P \le 3\), perform \(M\)
repetitions. In each repetition, sample independent uniform mask bits
\(m_1, \dots, m_{l_P} \in \{0,1\}\) (independent of the seeds), commit to each
argument mask \(F_\iota = E(m_\iota; u_\iota)\), and commit separately to all
\(2^{l_P}\) permuted truth-table entries
\[
  T_z \;=\; E\bigl(P(z \oplus m);\, \tau_z\bigr), \qquad z \in \{0,1\}^{l_P}.
\]
Because each wire appears in at most \(4\) predicates and each predicate has
\(M\) repetitions, any single wire has at most \(4M\) occurrence commitments
across the entire proof.
\item Compute the \(M\) challenge bits for each predicate deterministically
from its first-message commitments (and \(B_1,\dots,B_D\)) via the public
branching-program algorithm of Section~\ref{sec:extraction}; challenge
generation never reads responses.
\item Respond in each repetition according to its challenge bit \(c \in \{0,1\}\):
  \begin{itemize}
  \item If \(c = 0\), open every argument mask \(F_\iota\) to \((m_\iota, u_\iota)\)
  and every table commitment \(T_z\) to \((P(z \oplus m), \tau_z)\).
  \item If \(c = 1\), open each shifted wire \(U_{i(\iota)} - F_\iota\) to
  \((a_\iota, r_{i(\iota)} - u_\iota)\) where \(a_\iota = b_{i(\iota)} \oplus m_\iota\),
  and open the single table commitment \(T_a\) to \((1, \tau_a)\).
  \end{itemize}
\end{enumerate}

First messages are formatted in canonical order (wire, predicate, repetition,
argument, lexicographic table entry), followed by responses in the same order.
Each revealed seed coordinate is checked to lie in \([-2W, 2W]\) and encoded by
adding \(2W\) in \(\ell = \lceil \log(4W+1) \rceil\) bits; each opened entry
carries its bit, and unopened table response slots on \(c = 1\) are zero-padded.
Verification checks canonical length, zero-padding, seed ranges \([-2W, 2W]\),
all commitment openings, and the prescribed truth-table / accepting-entry
checks. Excluding a separate failure flag, the exact proof bit-length is
\begin{equation}\label{eq:proof-len}
  \calP\bigl(V, (l_P)\bigr) \;=\; V M + M \sum_P (l_P + 2^{l_P})(M + 1 + L \ell).
\end{equation}

\paragraph{Outer vs.\ inner failure rules.}
View the proof before range testing as a \emph{raw proof} with full-residue
responses in \(\ZZ_q\).
\begin{itemize}
\item In an \emph{outer proof}, if the bounded-trial integer sampler exhausts
its \(8M\) trials or any transmitted opening coordinate falls outside
\([-2W, 2W]\), the prover outputs the distinguished failure symbol \(\bot\).
\item In an \emph{inner proof}, upon the same exhaustion or out-of-range event,
the prover recomputes the entire proof deterministically with all seeds and
masks set to zero using the same satisfying assignment. Because the zero vector
lies in \([-2W, 2W]\), an inner proof \emph{always} verifies (perfect issuance
correctness). The inner fallback is not required to be exactly private;
coupling the inner prover to the raw law~\eqref{eq:seed-law} (using a fresh raw
draw on sampler exhaustion) incurs total variation distance at most
\(\epsilon(\nu)\) by Lemma~\ref{lem:concentration}.
\end{itemize}

\begin{proposition}[Adaptive Witness Privacy]\label{prop:adaptive-privacy}
For every honest key \(K = (A \mid G - AT)\) in~\eqref{eq:keygen} and any two
satisfying assignments \(b^{(0)}, b^{(1)}\) to the same public instance:
\begin{enumerate}
\item The complete outer proof distributions (including the failure symbol
\(\bot\)) are \emph{identical}: \(\TV(\Pi_{\mathrm{out}}(b^{(0)}), \Pi_{\mathrm{out}}(b^{(1)})) = 0\).
\item The inner proof distributions satisfy
\(\TV(\Pi_{\mathrm{in}}(b^{(0)}), \Pi_{\mathrm{in}}(b^{(1)})) \le 2\epsilon(\nu)\).
\end{enumerate}
\end{proposition}
\begin{proof}
We compare raw transcripts before imposing the challenge rule. Conditional on
an odd dilation \(j\) in~\eqref{eq:seed-law}, consider any putative vector
\(\mathbf{c}\) of challenge bits across all repetitions of all predicates.
Because each wire participates in at most \(4M\) repetitions, the
number of exposed differences for every wire satisfies \(s \le 4M\). Under this
fixed challenge pattern \(\mathbf{c}\):
\begin{itemize}
\item For each wire \(i\), the masks \(m_\iota\) at distinct occurrences are
independent uniform bits, so the displayed argument bits (\(m_\iota\) on
\(c = 0\), \(b_i \oplus m_\iota\) on \(c = 1\)) are independent uniform bits
regardless of \(b_i\).
\item By Lemma~\ref{lem:fiber} and conditional independence across disjoint
wires at fixed \(j\), the revealed wire-related seeds and global commitments
\(U_i\) have identical joint law under \(b^{(0)}\) and \(b^{(1)}\). Every
occurrence mask commitment \(F_\iota\) is then a deterministic function of
these data and the displayed bits (directly on \(c = 0\), and as
\(U_{i(\iota)} - (U_{i(\iota)} - F_\iota)\) on \(c = 1\)).
\item On \(c = 0\), all opened table bits depend solely on the displayed masks
and public predicate \(P\), and all table seeds are opened from the same law.
On \(c = 1\), the opened index \(a\) is determined by the displayed bits, its
opened table bit is \(1\) for every satisfying assignment, its seed follows the
same law, and every unopened table commitment \(T_z\) (\(z \neq a\)) is
independently uniform on \(\ZZ_q^d\) by Lemma~\ref{lem:fiber} with \(s = 0\).
\end{itemize}
Hence, for every fixed \((j, \mathbf{c})\), the raw first messages and raw
responses under \(b^{(0)}\) and \(b^{(1)}\) have identical distributions.
Restricting both measures to first messages for which the challenge algorithm
returns \(\mathbf{c}\) preserves equality. Summing over \(\mathbf{c}\)
recovers the adaptive law at this dilation. The restricted measures retain
their mass: we never divide by the probability of \(\mathbf{c}\).
Averaging over \(j \sim \beta_j / S\) shows that the raw adaptive transcripts
have identical distributions. Finally, in the outer proof, sampler exhaustion
occurs with assignment-independent probability and the transmitted range check
is a deterministic public function of the raw transcript, preserving exact
equality over the full alphabet including \(\bot\). For the inner proof,
coupling both assignments to their shared raw distribution via
Lemma~\ref{lem:concentration} gives total variation distance at most
\(2\epsilon(\nu)\).
\end{proof}

\subsection{Challenge computation and deterministic extraction}\label{sec:extraction}

In extraction mode~\eqref{eq:ext-key}, the secret \(v \in \ZZ_q^n\) defines the
\emph{residual} of any commitment \((u, z) \in \ZZ_q^n \times \ZZ_q\) by
\(\rho(u, z) = z - v^T u \pmod q\). Define the threshold decoder
\(\mathrm{Dec}_v(u, z) = 1\) if \(\rho(u, z) \in [q/4, 3q/4) \bmod q\), and
\(0\) otherwise. For any valid opening \((b_0, r)\) with \(\|r\|_\infty \le 2W\),
\eqref{eq:ext-key} and Lemma~\ref{lem:params} give
\[
  \bigl|\rho(E(b_0; r)) - b_0 (q/2)\bigr|_q \;=\; |e^T r|_q \;\le\; 2 L W t \;<\; q/8.
\]

Fix a predicate \(P\) of arity \(l_P \le 3\) and one repetition with
first-message commitments \((F_1, \dots, F_{l_P}, (T_z)_z)\). Define its
private \emph{predicted challenge bit} \(f \in \{0,1\}\) to be \(0\) if every
mask commitment \(F_\iota\) satisfies
\(\rho(F_\iota) \in m_\iota (q/2) + [-q/8, q/8) \bmod q\) for some
\(m_\iota \in \{0,1\}\) and \(\mathrm{Dec}_v(T_z) = P(z \oplus m)\) for all
\(z \in \{0,1\}^{l_P}\); otherwise set \(f = 1\). Observe:
\begin{itemize}
\item Any accepting \(c = 0\) response opens every \(F_\iota\) and \(T_z\) with
residual error strictly below \(q/8\), forcing \(f = 0\).
\item Conversely, if \(f = 0\) and an accepting \(c = 1\) response is given,
then for each \(\iota\), summing \(\rho(F_\iota) \in m_\iota(q/2) + [-q/8, q/8)\)
and \(\rho(U_{i(\iota)} - F_\iota) \in a_\iota(q/2) + (-q/8, q/8)\) places
\(\rho(U_{i(\iota)})\) strictly within \((m_\iota \oplus a_\iota)(q/2) + (-q/4, q/4)\),
so \(\mathrm{Dec}_v(U_{i(\iota)}) = m_\iota \oplus a_\iota\). Simultaneously,
the opened entry \(T_a\) decodes to \(1\), and because \(f = 0\) gives
\(\mathrm{Dec}_v(T_a) = P(a \oplus m)\), the decoded \emph{global} wire
assignment satisfies \(P\).
\end{itemize}
This holds even if unopened commitments are arbitrarily malformed. Thus an
accepting proof in which at least one of the \(M\) repetitions per predicate
has \(c_r \neq f_r\) deterministically guarantees that the vector
\((\mathrm{Dec}_v(U_i))_{i=1}^V\) satisfies every local predicate.

\paragraph{Carry-bounded branching program and shifted gadget challenge.}
We express \(f\) as a layered branching program reading the \(D\) bits
\(x = [v] \in \{0,1\}^D\). Each repetition involves at most \(3 + 2^3 = 11\)
commitments \((u, z)\). For each such commitment, we need only the top three
bits of
\[
  z - v^T u \;\equiv\; z + \sum_{r=1}^n \sum_{c=0}^{w-1} x_{r,c} \bigl(-2^c u_r \bmod q\bigr) \pmod q.
\]
Proceeding through the \(w\) binary columns from low to high, maintain a
running carry \(\gamma \in \{0, \dots, D\}\). At column \(p\), initialize an
accumulator to \(\gamma + (z_p)\), sequentially read the \(D\) bits \(x_{r,c}\)
adding \(x_{r,c}\) times the \(p\)-th bit of \((-2^c u_r \bmod q)\), record the
output bit as the accumulator's parity, and update the carry to the floor of
half the accumulator. Since \(\gamma \le D\) implies accumulator at most
\(2D + 1\), the carry remains at most \(D\) throughout. The top three bits of
\(z - v^T u \bmod q\) decide both membership in \([-q/8, q/8) + m_\iota(q/2)\)
and \(\mathrm{Dec}_v(\cdot)\). Keeping only those three bits, at most \(3\)
mask bits, and a one-bit failure flag (with loop counters unrolled) yields a
polynomial-size branching program of path length \(d_0 \le 11 w D\).

For repetition \(r \in \{1,\dots,M\}\), assign each terminal node of bit
\(b_0 \in \{0,1\}\) the vector \(b_0 G_r \in \ZZ_q^d\), where \(G_r\) is the
\(r\)-th column of \(G\). Working bottom-up from children to parent, an
internal node querying \(x_i\) with child vectors \(z_0, z_1 \in \ZZ_q^d\)
publicly computes
\begin{equation}\label{eq:bp-node}
  z \;=\; z_0 + B_i[z_1 - z_0] \pmod q.
\end{equation}
Let \(Z' \in \ZZ_q^d\) be the sum of the \(M\) root vectors across the \(M\)
repetitions of predicate \(P\), and define the public \(M\)-bit challenge
vector for predicate \(P\) as
\[
  c \;=\; \bigl[Z' + (q/2)e_d\bigr] \in \{0,1\}^M.
\]

\begin{proposition}[Deterministic Simultaneous Extraction]\label{prop:extraction}
Under any extraction key~\eqref{eq:ext-key}, for \emph{every} accepting proof
\(\pi\) simultaneously, decoding \((\mathrm{Dec}_v(U_i))_{i=1}^V\) and undoing
the circuit compiler deterministically recovers a valid witness satisfying the
proven circuit.
\end{proposition}
\begin{proof}
At any internal node~\eqref{eq:bp-node} reading \(x_i\), \eqref{eq:ext-key}
gives
\[
  \lambda^T z \;=\; \lambda^T z_0 + x_i \lambda^T (z_1 - z_0) + \xi_i^T [z_1 - z_0]
  \;=\; \lambda^T z_{x_i} + \xi_i^T [z_1 - z_0] \pmod q,
\]
where the integer lift of \(\xi_i^T [z_1 - z_0]\) has absolute value at most
\(M t\). Only nodes on the single selected path for \(x = [v]\) contribute, so
the root vector \(z_{\mathrm{root}, r}\) of repetition \(r\) satisfies
\(\lambda^T (z_{\mathrm{root}, r} - f_r G_r) \equiv \Delta_r \pmod q\) with
integer lift \(|\Delta_r| \le d_0 M t\). Summing over \(r = 1, \dots, M\) yields
\(\lambda^T (Z' - G f) \equiv \Delta \pmod q\) with \(|\Delta| \le M^2 d_0 t\).
Suppose for contradiction that \(c = f\); then \(G f = G c = Z' + (q/2)e_d \pmod q\),
so \(\lambda^T (Z' - G f) \equiv -\lambda^T (q/2) e_d \equiv -q/2 \pmod q\)
(since \(\lambda_d = 1\)). This contradicts
\(|\Delta| \le M^2 (11 w D) t < q/2\) from Lemma~\ref{lem:params}. Thus
\(c \neq f\) holds deterministically for every predicate in every accepted
proof.
\end{proof}

\section{Policy-Based Signatures and Tight Coherent Security}\label{sec:pbs}

An issued credential may be disclosed long after signing, whereas a simulated
branch must not be reusable across messages. We authenticate credentials
with a lazy tree and prepare a fresh opening bank for each coherent signing
call. The authentication tree and
single-call estimate follow~\cite[Sections~4--5]{pw27qcca}; compare the
tree-free projection test of~\cite[Section~9.3]{pw27qsig}.

\subsection{Universal hashing, authentication tree, and ephemeral banks}\label{sec:auth}

\paragraph{Universal hash and suffix-free iteration.}
Sample eight independent uniform matrices \(A_1, \dots, A_8 \in \ZZ_q^{L_H \times n}\).
On an \(L_H\)-bit string \(X \in \{0,1\}^{L_H}\), define \(\calH(X) \in \{0,1\}^h\)
(where \(h = 8D = 8nw\)) as the concatenation of the binary encodings of
\(A_1^T X, \dots, A_8^T X \pmod q\). For distinct \(X \neq X'\), each block
collides independently with probability \(2^{-D}\) (by conditioning on a unit
difference coordinate), so \(\calH\) is universal with collision probability
\(2^{-h}\). By the same second-moment argument as Lemma~\ref{lem:key-uniform},
replacing \(\calH(X)\) for uniform \(X \in \{0,1\}^{L_H}\) by a uniform
\(h\)-bit string incurs mean total variation distance at most \(2^{-h/2}/2\)
given \((A_1, \dots, A_8)\). Moreover, guessing a uniform preimage \(X\) from
\(\calH(X)\)---even with unbounded quantum postprocessing and independent
auxiliary state---succeeds with probability at most \(2^h / 2^{2h} = 2^{-h}\),
because on each nonempty fiber of size \(k_y\) the preimage is uniform and the
guessing probabilities sum to at most \(1\), giving \(\sum_y (k_y / 2^{L_H})(1/k_y) \le 2^h / 2^{L_H} = 2^{-h}\).

To hash arbitrary fixed-format tuples via \(\calH^*\), encode a tuple by its
component count in unary terminated by \(0\), followed for each string \(u\) by
\(1^{|u|} 0 u\). Given the encoded string \(v\), prepend the minimum number of
zeros to \(v 1 0^{|v|}\) to reach a positive multiple of \(h\) bits, and
iterate \(\calH\) from state \(0^h\) by hashing the current \(h\)-bit state
concatenated with each \(h\)-bit chunk. Because the trailing run of zeros fixes
\(|v|\) and hence the total stream length, no two distinct encoded streams can
be suffixes of one another. Tracing equal final digests backwards therefore
efficiently extracts a compression collision of \(\calH\) from any collision of
\(\calH^*\).

\paragraph{Basic banks and lazy authentication tree.}
A \emph{basic bank} publishes the \(2h\) hashes \(\calH(X_{i,c})\) of
independent uniform \(X_{i,c} \in \{0,1\}^{L_H}\) (\(1 \le i \le h\),
\(c \in \{0,1\}\)). A \emph{certificate} on payload \(v\) supplies the \(h\)
openings \(X_{i, \calH^*(v)_i}\); both the public bank and certificate cost
\(2h^2\) bits. Against a bank used on at most one payload, any accepting
certificate on a different payload with equal digest yields an \(\calH\)-collision,
while a different digest selects an unused position at its first differing bit
(giving either a collision with the stored opening or an exact guess of an
unused opening). All position choices precede inspection of unused secrets.

A depth-\(p\) (\(p = D\)) binary tree assigns two basic banks to each internal
node (one per child) and one basic bank to each leaf (zero-padded to equal
length). The public key publishes a fresh internal root object (with its secret
openings discarded in real setup). The relation \(\calT(\tau)\) takes a \(p\)-bit
leaf address, \(p\) child node objects, \(p\) parent-to-child edge certificates,
and one leaf certificate on tag \(\tau\), checking all hashes and leaf padding.
In security hybrids only, the tree is generated lazily in increasing leaf order
(\(F \le 2^p\)), reusing existing prefixes. Any valid path to a previously
uncertified tag follows the recorded tree to the first missing edge, altered
child, or altered certificate, yielding either an \(\calH\)-collision or a
guess of an unused basic opening.

\paragraph{Ephemeral banks for signing calls.}
Let \(m_0 \ge 1\) be the fixed padded bit-length of a message, \(g = m_0 + h\),
and \(u_b = 1 + \lceil m_0 / h \rceil\). An \emph{ephemeral bank} consists of
\(g\) positions, each having two independent bundles (\(0\) and \(1\)), where each
bundle contains \(u_b\) independent uniform openings in \(\{0,1\}^{L_H}\) with
all \(2 g u_b\) hashes published. The selection string for payload \((m, \pi)\)
is
\[
  m \,\|\, \calH^*(m, \pi) \in \{0,1\}^g,
\]
and the bank certificate reveals all \(g\) selected bundles. Both the public
ephemeral bank \(f\) and its certificate cost \(2 g u_b h\) bits. Guessing an
unused bundle from its \(u_b\) published hashes costs at most \(2^{-h u_b}\) by
the same fiber count. Placing the raw message bits \(m\) directly inside the
selection string enables a first-differing-bit coherent projection for mask
violations without enumerating messages algorithmically, while keeping the
signature length independent of recursion because \(\pi\) enters only via
\(\calH^*(m, \pi)\).

\paragraph{Inner credential relation.}
Tags \(\tau\) are fixed-width disjoint typed strings of the form \((0, P)\) or
\((1, f)\) (zero-padded to the larger length). Under the public hash, root, and
public value \(u = \calH(X)\), the \emph{inner circuit} on public tag \(\tau\)
checks
\begin{equation}\label{eq:inner-rel}
  \calH(X') = u \quad\lor\quad \calT(\tau),
\end{equation}
using a branch selector bit with unused witness fields set to zero. A
credential on \(\tau\) is an inner proof (Section~\ref{sec:circuit}) for
\eqref{eq:inner-rel} under an independent inner local key. There is no proof
self-reference.

\subsection{Algorithms, sizes, and coherent fresh-tape convention}\label{sec:algs}

\paragraph{Setup.}
Sample the eight hash matrices \((A_1, \dots, A_8)\), a fresh root object
(discarding its secret openings), uniform \(X \in \{0,1\}^{L_H}\) with
\(u = \calH(X)\), and two independent real local keys (Section~\ref{sec:local-keys}):
one inner key and one outer key. Publish \(\pk\) consisting of these public
data, and retain only \(X\) (plus \(\pk\)) as the issuing master secret. In
\emph{simulated setup}, only the outer local key is replaced by an extraction
key~\eqref{eq:ext-key}, and the simulator additionally retains the outer
extraction secret \(v\).

Excluding profile descriptions, the exact public key length is
\(8 L_H D + 4 h^2 + h + 2(L M + D M^2)\) bits. Conditioned on the hash
matrices, the root contains \(4h\) independent hashes and \(u\) is one further
independent hash; combining product coupling with Lemma~\ref{lem:key-uniform}
bounds the total variation distance between the \emph{real} public key and
uniform bits of the same length by
\begin{equation}\label{eq:pk-uniform}
  \TV(\pk_{\mathrm{real}}, U) \;\le\; 2\delta + (4h + 1)\, 2^{-h/2}/2.
\end{equation}
Thus the authority generates its own local verification matrices without an
external CRS authority, while exact privacy holds even on the rarest honest
setup tape.

\paragraph{Issuance.}
On policy \(P\), output \(P\) together with an inner proof of~\eqref{eq:inner-rel}
for tag \((0, P)\) using branch \(0\) (witness \(X\)). By the inner fallback
rule of Section~\ref{sec:circuit}, every issued credential verifies with
probability \(1\). Writing \(\calP_i, \calP_o\) for the inner and outer proof
lengths~\eqref{eq:proof-len}, an issued key has bit-length equal to the padded
policy length plus \(\calP_i\).

\paragraph{Signing and verification.}
To sign \((m, w')\) using a credential for \(P\), prepare a fresh private
ephemeral bank with public part \(f\). The \emph{outer circuit} on public input
\((m, f)\) (together with the relevant public parameters) accepts iff one of
two branches holds:
\begin{equation}\label{eq:outer-rel}
\begin{array}{ll}
  \text{Branch } 0: & \text{a valid inner credential for } (0, P) \text{ and } P(m, w') = 1, \\
  \text{Branch } 1: & \text{a valid inner credential for } (1, f).
\end{array}
\end{equation}
The real signer proves branch~\(0\) with its retained credential. The simulator
prepares a single inner credential on \((1, f)\) using \(X\) before a call and
proves branch~\(1\). On outer proof success (producing \(\pi\)), the output is
a leading \(1\) bit followed by \((f, \pi, \text{ephemeral bank certificate on }(m, \pi))\);
on outer proof failure or a disabled address, the output is the all-zero string
\(\bot\) of identical bit-length \(1 + 4 g u_b h + \calP_o\). Verification
checks the leading \(1\) bit, canonical formatting, the outer proof \(\pi\), and
the ephemeral bank certificate on \((m, \pi)\); it takes no policy or witness
input. Because the inner verifier is a polynomial-size Boolean circuit
evaluating~\eqref{eq:bp-node} on the written proof (without running the seed
sampler), the outer circuit~\eqref{eq:outer-rel} has polynomial size.
Lemma~\ref{lem:concentration} bounds honest signing failure on each valid basis
input by \(\epsilon(\nu_o)\) (noting that even a zero-randomness fallback inner
credential validly satisfies branch~\(0\) or~\(1\)).

\paragraph{Coherent fresh-tape convention.}\label{sec:coherent-tapes}
Within a single signing call \(j\), one fresh ephemeral bank \(f\) (and, in
simulated signing, one branch-\(1\) credential on \((1, f)\)) is shared across
all basis addresses. For the outer proof coins---comprising all mask bits and
all \(8M\) integer-sampling bit trials---draw a fresh uniform binary matrix
\(T'\) and offset \(c'\) over \(\FF_2\) and map each fixed-width basis address
\(z\) to the tape \(T' z + c' \in \FF_2^{r_{\mathrm{coin}}}\). For any single
address \(z\), \(T' z + c'\) is uniform (matching the classical signing law);
for any two distinct addresses \(z \neq z'\), \(T'(z - z')\) is a nonzero
linear form in independent rows of \(T'\) and \(c'\) provides an independent
shift, so the tapes at \(z\) and \(z'\) are \emph{exactly pairwise independent}
and uniform using polynomial randomness. Evaluating the Boolean signing circuit
reversibly, XORing the response into the target register, and uncomputing the
workspace implements one coherent unitary \(U_{\mathrm{call}}\) for each
sampled tape without measuring the address register.

\begin{lemma}[Coherent Channel Exact Privacy and Branch Substitution]\label{lem:coherent-privacy}
Under any honest real outer key~\eqref{eq:keygen}, fix the ephemeral bank
\(f\), all issued credentials, and all past classical history. Let
\((\sigma_z)\) and \((\tilde{\sigma}_z)\) be the random response tables induced
by any two choices of satisfying branch-\(0\) or branch-\(1\) witness
assignments agreeing on \((m, \mathrm{En}_j(z))\) at every basis address \(z\).
Then the averaged quantum XOR channels are identical on every joint state of
address, target, and arbitrary reference system.
\end{lemma}
\begin{proof}
It suffices to compare the channels on \(|z\rangle\langle z'| \otimes Y\),
where \(Y\) acts on the target and reference registers. Writing \(L_\sigma\)
for the target XOR-translation unitary by \(\sigma\), the averaged channel maps
\(|z\rangle\langle z'| \otimes Y\) to
\begin{equation}\label{eq:channel-unit}
  |z\rangle\langle z'| \otimes \EE\bigl[ L_{\sigma_z} Y L_{\sigma_{z'}}^\dagger \bigr].
\end{equation}
On diagonal terms (\(z = z'\)), the expectation depends only on the marginal
law of \(\sigma_z\); by Proposition~\ref{prop:adaptive-privacy}, the outer
proof law is identical for any two satisfying assignments (and deterministic
postprocessing appends the same bank certificate determined by \((m, \pi)\) and
the fixed secret bundle table associated with \(f\)),
while disabled addresses deterministically give \(\bot\). On off-diagonal terms
(\(z \neq z'\)), pairwise independence of the affine tapes implies that
\(\sigma_z\) and \(\sigma_{z'}\) are conditionally independent given the
prepared bank and credentials, so the two-address joint law equals the product
of the identical marginals. Thus~\eqref{eq:channel-unit} coincides for every
\((z, z')\) and every \(Y\), even though the full exponentially large response
table need not have identical joint distribution.
\end{proof}

By Lemma~\ref{lem:coherent-privacy}, the simulator treats auxiliary address
bits (including witness registers in the real interface) purely as an opaque
tape index. Repeated identical addresses within a single call receive identical
coins, and common continuation preserves equality across adaptive classical
interactions and subsequent disclosures. No claim is made if a tape is reused
across distinct calls. Finally, in simulated setup, the trapdoor decoder
applies Proposition~\ref{prop:extraction} to the outer proof \(\pi\), returning
\((P, w')\) on branch~\(0\) and failure on branch~\(1\) or invalidity.

\subsection{Hybrid sequence and E4 accounting}\label{sec:hybrids}

For independent classical preparations we use maximal coupling. A change at
total variation distance \(\gamma\) shifts any final event probability by at
most \(\gamma\), even with a quantum continuation. We sum over a deterministic
bound on the number of preparations to allow adaptive stopping. The coherent
outer-branch switch needs no such allowance: Lemma~\ref{lem:coherent-privacy}
gives equality of the averaged channels.

\begin{itemize}
\item \textbf{R0 \(\to\) R1 (cost \(0\)).} Replace real branch-\(0\) signing
on all enabled addresses by simulated branch-\(1\) signing using the honest
master secret \(X\). By Lemma~\ref{lem:coherent-privacy}, the averaged channel
is unchanged (gap \(0\)). Unrevealed registered credentials are never used
until disclosure and may equivalently be sampled lazily on first reveal
(deferred independent randomness, even for repeated policies).
\item \textbf{R1 \(\to\) R2 \(\to\) R3 \(\to\) R4 (costs \(\delta, \alpha, \alpha\)).}
Switch the outer local key from real~\eqref{eq:keygen} to uniform (cost
\(\delta\) by Lemma~\ref{lem:key-uniform}), then switch outer \(K\) to LWE
(cost \(\alpha\)), then switch outer \(B_1, \dots, B_D\) simultaneously to
programmed LWE blocks (cost \(\alpha\)). Neither computational switch requires
the switched outer secret to answer calls. Testing the adversary's final output
bit directly proves~\eqref{eq:thm-sim} for \(\SIM\) (noting that \(X\) is
generated independently and literally released in \(\SIM\)).

For \(\RealAuth\) (assuming polynomial-time decidability of \(m \in L_P\)),
test the efficient real-authorization winning predicate across R0--R4. At R4,
the outer extraction key is active, and by Proposition~\ref{prop:extraction}
every outer-decoder removal \((P, w')\) with \(P\) revealed satisfies
\(m \in L_P\). Hence failing to match after removing all
\(m \in \bigcup_{P\text{ revealed}} L_P\) implies failing to match after
removing only decoder successes. Wrapping the adversary into the \(\EXT\)
experiment (registering/revealing as requested and passing the syntactic enable
gate and mask to the simulated oracle) transfers the R4 event to \(\EXT\) with
coefficient~\(1\). (For general NP policies where \(m \in L_P\) is not
efficiently decidable, this real-event test is unavailable in R2--R3.)
\item \textbf{E0 \(\to\) E1 (cost \(\le 2F\epsilon(\nu_i)\)).} Starting at
simulated setup (E0, or continuing from R4), the outer extraction secret \(v\)
is known. Generate the lazy depth-\(p\) authentication tree (\(F \le 2^p\)) and
replace every inner proof (on each revealed policy key and each simulated
ephemeral bank credential) by a tree-branch proof of~\eqref{eq:inner-rel},
assigning one fresh leaf per tag. Because both branches satisfy~\eqref{eq:inner-rel}
and the outer prover uses the classical credential as input,
Proposition~\ref{prop:adaptive-privacy} bounds the total distance across at
most \(F\) credentials by \(2F\epsilon(\nu_i)\).
\item \textbf{E1 \(\to\) E2 \(\to\) E3 \(\to\) E4 (costs \(\delta, \alpha, \alpha\)).}
Switch the inner local key from real to uniform (cost \(\delta\)), then inner
\(K\) to LWE (cost \(\alpha\)), then inner \(B_1, \dots, B_D\) to programmed
LWE blocks (cost \(\alpha\)). Throughout these switches, evaluating the \(\EXT\)
winning event uses only the \emph{outer} decoder, verification, the disclosed
policy list, and the call log---never the inner decoder. At E4, both inner and
outer decoders are available.
\end{itemize}

\paragraph{Accounting at E4.}
Fix a canonical order on the deduplicated valid output pairs \((m, \sigma)\)
remaining after removing outer-decoder successes for revealed policies. Suppose
the \(\EXT\) bad event occurs:
\begin{enumerate}
\item \emph{Unissued tag.} If any remaining pair decodes via the outer decoder
to branch~\(0\), its inner credential certifies an unrevealed policy tag
\((0, P)\). If any remaining pair decodes to branch~\(1\) with an ephemeral
bank \(f\) absent from the call log, its inner credential certifies an unissued
bank tag \((1, f)\). In either case, choose the first such pair and apply the
inner decoder (Proposition~\ref{prop:extraction}). By~\eqref{eq:inner-rel},
this yields either a preimage \(X'\) with \(\calH(X') = u\) (comparing with
\(X\) gives an \(\calH\)-collision or an exact guess of \(X\), since at E4
\(X\) is used only via \(u = \calH(X)\)), or a valid tree path to an uncertified
tag (yielding an \(\calH\)-collision or an unused basic-opening guess along the
first deviation from the recorded tree, even if some public objects happen to
coincide).
\item \emph{Reused ephemeral bank.} Otherwise, every remaining pair uses a
logged ephemeral bank \(f\). Assign each pair tentatively to the first call
\(j\) whose public bank equals \(f\). If any assigned pair violates \(D_j(m) = 1\),
select the first such pair. Otherwise, in the matching game, failure of
injectability forces two distinct remaining pairs to be assigned to the same
call \(j\) (and in the classical exact-log game, any remaining pair differing
from call \(j\)'s logged reply suffices).
  \begin{itemize}
  \item For a classical call that returned \(\bot\), no ephemeral openings were
  ever revealed, so any valid certificate guesses an unused opening (or
  collides). For a classical call that returned a valid reply, comparing the
  selected pair with the logged payload and certificate gives either an
  \(\calH\)-collision (including when the payload matches and the certificate
  differs, or when two distinct payloads share the same \(\calH^*\)-digest) or
  an exact guess of an unused opening bundle at the first differing selection
  bit.
  \item For a coherent call, compare every revealed bundle in the selected
  output (or pair of outputs) against the stored bundles of call \(j\). Any
  mismatch with a stored opening of the same hash, any distinct payloads with
  identical selection string \(m \parallel \calH^*(m,\pi)\), or two distinct
  pairs with identical \((m, \pi)\) at the same bank yields an
  \(\calH\)-collision. Otherwise, the selected output(s) contain the exact
  stored opening bundles.
  \end{itemize}
\end{enumerate}

\paragraph{Coherent single-call projection bound.}
We bound the probability of outputting exact stored bundles without
conditioning on the private comparisons having passed. Fix a reached call
\(j\), the past classical history, all public bank hashes of call \(j\), and
all independent other randomness. At E4, the branch-\(1\) credential, the
affine proof tape, and the basis selection rule depend on call \(j\)'s bank
exclusively through its public hashes, and no subsequent call ever consults
call \(j\)'s private openings (even if a later call happens to sample the same
public bank).

Given any partition of the incoming address Hilbert space into \(r\) orthogonal
subspaces with projectors \(\Pi_1, \dots, \Pi_r\) (\(\sum_{i=1}^r \Pi_i = I\))
defined independently of the missing private bundles, purify the incoming state
to \(\psi\), let \(U\) be the fixed call-\(j\) XOR unitary, and let
\(\{E_o\}\) be the POVM effects on its output corresponding to the final
classical outcomes \(o\) (obtained by composing all subsequent adaptive
quantum/classical maps and measurements, including the public log needed to
parse outputs and run the outer decoder, with \(\sum_o E_o = I\)). By
Cauchy--Schwarz,
\begin{equation}\label{eq:proj}
  \bigl\| E_o^{1/2} U \psi \bigr\|^2
  \;=\; \left\| \sum_{i=1}^r E_o^{1/2} U \Pi_i \psi \right\|^2
  \;\le\; r \sum_{i=1}^r \bigl\| E_o^{1/2} U \Pi_i \psi \bigr\|^2.
\end{equation}
On each part \(i\), drop all private comparisons (which can only enlarge the
event) and keep only the event that the publicly parsed candidate equals a
particular opening bundle that is never read by \(U \Pi_i\). Because both
\(U \Pi_i\) and all future continuation effects depend on that missing bundle
solely through its published hashes, the candidate value is chosen before
inspecting the missing bundle, and the effects for distinct candidate bundle
values are disjoint across outcomes. Averaging over the uniform fiber of the
missing bundle costs at most its reciprocal times the entering squared norm
(\(\le 1\)), and averaging over the hashes costs at most \(2^{-h u_b}\).
Summing over \(i = 1, \dots, r\) in~\eqref{eq:proj} therefore gives at most
\(r^2\, 2^{-h u_b}\):
\begin{itemize}
\item \emph{Two distinct selection strings at call \(j\):} Sum over the \(g\)
possible first differing bit positions \(pos \in \{1,\dots,g\}\). Partition
addresses into \(r = 2\) parts by whether the queried bit at position \(pos\)
is \(0\) or \(1\) (placing disabled/null addresses in part~\(0\)). Because both
bit values appear among the two outputs, each part omits a bundle required by
the other bit, yielding cost at most \(g \cdot 2^2 \cdot 2^{-h u_b} = 4g\, 2^{-h u_b}\).
\item \emph{Mask violation at call \(j\):} Fix a candidate message
\(m_* \in \{0,1\}^{m_0}\) with \(D_j(m_*) = 0\). Every enabled address carries
some message \(m\) with \(D_j(m) = 1\), hence differs from \(m_*\) in at least
one raw message bit. Partition addresses into \(r = m_0\) parts by the first
message bit where \(m\) disagrees with \(m_*\) (placing disabled/null addresses
in part~\(1\)). Part \(i\) never queries the bundle for bit \((m_*)_i\) at
position \(i\). Applying~\eqref{eq:proj} and summing over at most \(2^{m_0}\)
targets \(m_*\) gives at most \(2^{m_0} m_0^2\, 2^{-h u_b}\). This is purely a
statistical union bound; no reduction enumerates messages or extracts a
collision from an unseen input.
\end{itemize}

Summing over at most \(Q\) calls covers all ephemeral-bank guesses. For tree
guesses, index the at most \(4h(1 + pF)\) allocated basic openings in
chronological allocation order: before an opening is first used, only its hash
influences the joint state, so stopping with zero credit if it is later used
yields at most \(2^{-h}\) per opening even under adaptive usage decisions.
Adding the single master-secret guess (\(2^{-h}\)) and the conservative
classical bank term (\(2g\, 2^{-h u_b}\) per call) bounds the total guessing
probability at E4 by
\begin{equation}\label{eq:gamma}
  \Gamma \;=\; \bigl(1 + 4h(1 + pF)\bigr)\, 2^{-h}
               + Q\bigl(2g + 4g + 2^{m_0} m_0^2\bigr)\, 2^{-h u_b}.
\end{equation}
Since \(h u_b \ge h + m_0\), no exponential security loss in the message length
\(m_0\) occurs.

\paragraph{One private collision test.}
Whenever the E4 bad event does not fall into the guessing event bounded by
\(\Gamma\), the selection procedure above deterministically outputs a pair of
distinct compression inputs \(X_1 \neq X_2 \in \{0,1\}^{L_H}\) with
\(\calH(X_1) = \calH(X_2)\). To reduce this to plain decision-LWE, embed the
\(L_H\) challenge rows as the first hash matrix \(A_1\), ignoring the challenge
responses \(y \in \ZZ_q^{L_H}\) throughout the entire E4 execution (all eight
hash matrices remain ordinary independent uniform matrices, and all inner and
outer keys and decoders are generated locally). On obtaining a collision
\((X_1, X_2)\), set \(z = X_1 - X_2 \in \{-1, 0, 1\}^{L_H} \setminus \{0\}\),
output \(1\) if \(|z^T y|_q \le L_H t\), and output \(0\) otherwise (and output
\(0\) on no collision). Let \(p_{\mathrm{col}}\) be the collision probability,
which is identical in both worlds since \(y\) is never inspected before
selection. Under LWE, \(A_1^T z = 0 \pmod q\) implies
\(z^T y = z^T e \pmod q\) with \(|z^T e| \le L_H t\), so acceptance occurs with
probability \(p_{\mathrm{col}}\). Under uniform \(y\), conditional on
selection, \(z\) has a \(\pm 1\) entry, so \(z^T y\) is uniform on \(\ZZ_q\)
and passes with probability \(\eta = (2 L_H t + 1)/q\). Hence the signed
decision gap of this test is exactly
\begin{equation}\label{eq:col-gap}
  d_H \;=\; (1 - \eta)\, p_{\mathrm{col}}.
\end{equation}
Combining all hybrid transitions with \(\Gamma\) and~\eqref{eq:col-gap} proves
\eqref{eq:thm-sim}, \eqref{eq:thm-ext}, and~\eqref{eq:thm-real}.

\subsection{Single decision-LWE test with loss at most 8 and zero additive error}\label{sec:single-test}

To combine the tests in one execution, we need the signs of their gaps,
not just upper bounds on their magnitudes. For each key switch
\(i \in \{1, 2, 3, 4\}\) (outer
\(K\), outer \(B\), inner \(K\), inner \(B\)), let \(d_i\) be the signed gap
(probability on LWE minus probability on uniform) of the recorded bad event.
Because the hybrid path moves from uniform \emph{towards} LWE, \eqref{eq:thm-real}
reads in signed form
\begin{equation}\label{eq:signed-ledger}
  \Pr[\mathrm{bad}] \;\le\; -d_1 - d_2 - d_3 - d_4 + \frac{d_H}{1 - \eta} + E,
  \qquad E = 2\delta + 2F\epsilon(\nu_i) + \Gamma.
\end{equation}
For \(\EXT\), switches \(d_1, d_2\) are absent and a single \(\delta\) replaces
\(2\delta\) in \(E\). Define the auxiliary \(D\)-row LWE test: given \(D\)
independent challenge rows with responses \(y_1, \dots, y_D\), accept iff
\(|y_i|_q \le t\) for all \(1 \le i \le D\). Under LWE, the all-zero secret
occurs with probability \(q^{-n} = 2^{-D}\) and always passes; under uniform,
the acceptance probability is \(((2t+1)/q)^D \le 4^{-D}\) (since
\(4(2t+1) \le q\) by Lemma~\ref{lem:params}). Thus its signed gap satisfies
\(d_* \ge 2^{-D} - 4^{-D} \ge 2^{-D-1}\).

The auxiliary gap covers the remaining error under the finite condition
\begin{equation}\label{eq:absorb}
  F \le 2^D, \qquad E \le 2^{-D-1}.
\end{equation}
For any polynomial profile and polynomial query bounds, \eqref{eq:absorb} holds
for all sufficiently large \(n\) by~\eqref{eq:eps}, \eqref{eq:gamma}, and
\(h = 8D\) (and involves only rational dyadic arithmetic since \(M\) is even).

The mixture test \(D_{\mathrm{mix}}\) draws one index uniformly from
\(\{1, \dots, 8\}\). Slots \(1\)--\(4\) run the
complemented switch tests (negating the output bit to give signed gap \(-d_i\);
absent switches in \(\EXT\) output \(0\)), slots \(5\)--\(6\) each run the
private collision test (signed gap \(d_H\)), slot \(7\) runs the auxiliary
\(D\)-row test (signed gap \(d_*\)), and slot \(8\) outputs \(0\). Every slot
runs the adversary at most once on the single challenge instance. Since
\(d_H \ge 0\), \(\eta < 1/2\) implies \(1/(1-\eta) < 2\), and
\(d_* \ge 2^{-D-1} \ge E\) under~\eqref{eq:absorb}, the signed decision gap
\(d_{\mathrm{mix}}\) satisfies
\[
  8\, d_{\mathrm{mix}} \;=\; -\sum_{i=1}^4 d_i + 2 d_H + d_* \;\ge\; \Pr[\mathrm{bad}].
\]
For \(\SIM\), two slots run its two switches with matching orientation (either
both uncomplemented or both complemented), one slot runs the auxiliary test
(since \(\delta \le E \le 2^{-D-1}\)), and the remaining five slots output
\(0\). A single fixed orientation bounds a prescribed one-sided \(\SIM\)
difference by \(8\alpha\), while taking the maximum over the two explicit
single-execution tests covers the absolute distinguishing gap \(|\Pr[1]_{\mathrm{real}} - \Pr[1]_{\mathrm{sim}}|\)
without any input-dependent sign oracle. When~\eqref{eq:absorb} does not hold,
the explicit additive bounds~\eqref{eq:thm-sim}--\eqref{eq:thm-real} still
apply for \(F \le 2^D\), and the trivial bound \(1\) always holds. This proves
the baseline claims of Theorem~\ref{thm:main}. Sections~\ref{sec:np-boundary}
and~\ref{sec:fourier-bounds} prove the authorization and parameter extensions.

\paragraph{Immediate specializations: ABS and constrained signatures.}
Encoding a signer attribute \(x\) as the hidden circuit \(P_x((C, m), w') = C(x)\)
(ignoring \(w'\)) yields bounded-profile attribute-based signatures; encoding a
predicate \(P_0\) as \(P(m, w') = P_0(m)\) yields constrained signatures. In
both cases projection membership \(m \in L_P\) is trivially polynomial-time
decidable, and padding preserves masks and disclosure counts, so both inherit
all three bounds of Theorem~\ref{thm:main} without any external NIZK (while
still paying for the internal circuit argument).

\subsection{Support-wise correct expected-time variant}\label{sec:retry}

The fixed-time signer returns \(\bot\) with negligible probability at most
\(\epsilon(\nu_o)\). A second variant fixes the fresh ephemeral bank \(f\),
verifies input validity, and \emph{retries only the outer proof} on fresh
independent coins until the range check passes. Because the all-zero seed
vector has strictly positive weight in~\eqref{eq:seed-law} and passes every
range check, the per-trial success probability is strictly positive at every
dimension \(n \ge 2\) and at least \(1 - \epsilon(\nu_o)\) whenever
\(\epsilon(\nu_o) < 1\), yielding expected at most \(1/(1 - \epsilon(\nu_o))\)
trials (expected polynomial time, with no worst-case polynomial coin bound).
At fixed \(f\), Proposition~\ref{prop:adaptive-privacy} gives equal per-trial
success probabilities and equal conditional success laws, preserving exact
\(\TV = 0\) privacy on a support containing only valid signatures.

In the corresponding ideal coherent channel, each trial draws an independent
affine tape map across the call, and each enabled address uses its first
successful outer proof. Since the address space is finite, this defines an
almost surely finite random response table; independence across trials and
pairwise independence within each trial make the infinite trial streams at any
two distinct addresses independent given the prepared bank, so
\eqref{eq:channel-unit} still yields exact channel privacy.

For finite reductions, let \(a_0\) bound the address bit-length and assume
\(\epsilon(\nu_o) \le 1/2\). A truncated polynomial-time gate uses
\(r = a_0 + 4D\) independent affine maps and outputs \(\bot\) on exhaustion.
Under every key mode (real, uniform, or extraction), the short-seed condition
suffices independently of the key, so conditional on the past the probability
that \emph{any} enabled address differs from the ideal table is at most
\(2^{a_0} \cdot 2^{-r} = 2^{-4D}\) by a union bound. Coupling up to \(Q\) calls
incurs at most \(Q 2^{-4D}\) per experiment (hence \(+2Q 2^{-4D}\) for \(\SIM\)
and \(+Q 2^{-4D}\) for \(\EXT\) and \(\RealAuth\)), and replacing \(E\) by
\(E + 2Q 2^{-4D}\) in~\eqref{eq:absorb} retains the \(K \le 8\) bound. We do
not claim an exact worst-case polynomial-time implementation of this ideal
support-wise correct oracle.

\section{Real Authorization: Sufficient Classes, Separation, and Tester Barrier}\label{sec:np-boundary}

In Section~\ref{sec:pbs}, \(\SIM\) and \(\EXT\) cover arbitrary polynomial-size
NP policy circuits. For \(\RealAuth\) we also had to decide \(m \in L_P\) in
polynomial time. What information could supply that test? Auxiliary data at
registration suffice under Theorem~\ref{thm:aux-realauth}; certificates at
output lead to the different game of Corollary~\ref{cor:cert-realauth}.
Exact privacy, \(\SIM\), \(\EXT\), and \(\BQP\)-\(\RealAuth\) alone do not
imply unrestricted NP-relation \(\RealAuth\) under plain LWE
(Theorem~\ref{thm:sep-pi-star} and
Corollaries~\ref{cor:no-impl}--\ref{cor:general-sampler}). A generic test of
the hybrid predicate would imply uniform \(\coNP \subseteq \BQP\) under the
conditions of Theorem~\ref{thm:conp-barrier}.

\subsection{Where \texorpdfstring{\(\RealAuth\)}{RealAuth} stalls in the hybrid sequence}\label{sec:np-stall}

The first two changes in Section~\ref{sec:hybrids} preserve or statistically
approximate the entire view along the path
\(\mathrm{R0} \to \mathrm{R1} \to \mathrm{R2} \to \mathrm{R3} \to \mathrm{R4} \to \mathrm{E4}\).
\(\mathrm{R0} \to \mathrm{R1}\) replaces branch-\(0\) outer proofs with
branch-\(1\) simulated proofs (gap \(0\) by Lemma~\ref{lem:coherent-privacy});
\(\mathrm{R1} \to \mathrm{R2}\) replaces the real outer key with a uniform
outer key (statistical cost \(\delta\)).

The next two changes require an efficient test of the winning event.
At \(\mathrm{R2} \to \mathrm{R3}\) the reduction replaces uniform
\(K_{\mathrm{out}}\) with LWE rows without knowing the outer extraction secret
\(v\). At \(\mathrm{R3} \to \mathrm{R4}\) it replaces uniform
\(\{B_{\mathrm{out}, i}\}\) with LWE-programmed blocks. Here it samples
\((K, v)\) locally as in Lemma~\ref{lem:key-uniform}. The unavailable secret
belongs to the independent blocks, and the unprogrammed \(\mathrm{R3}\) blocks
carry no decoding guarantee. Only at \(\mathrm{R4}\) can the reduction use
\(v\) to ensure that every outer-decoder removal \((P, w')\)
satisfies \(P \in Q_{\mathrm{rev}}\) and \(P(m, w') = 1\) (hence \(m \in L_P\)),
giving \(\Pr_{\mathrm{R4}}[\RealAuth] \le \Pr_{\mathrm{R4}}[\EXT]\)
deterministically. Thus both switches need a projection test for the
\(\RealAuth\) indicator, but for different reasons: the first lacks \(v\);
the second has \(v\) but lacks a decoding guarantee at its starting point.

\subsection{Auxiliary-decidable policy class and certified authorization}\label{sec:aux-realauth}

Let \(\calF\) be a profile-bounded policy family in which each registered
policy \(P\) is accompanied \emph{solely inside the security experiment} by an
auxiliary datum \(\aux_P\) (never passed to verification, never inspected by
honest signing, and never affecting \(\TV = 0\) privacy). For each subclass
below, \(\aux_P\) is available to the reduction when \(P\) is
registered---either empty (\(\bot\)), fixed publicly by \(\calF\), computed by
the challenger at registration, or supplied alongside \(P\) for
trapdoor-decidable families. We assume admissibility across \emph{all}
evaluated hybrids: either registration enforces valid \((P, \aux_P) \in \calF\),
or the adversary is promised to submit only valid \((P, \aux_P)\) across all
hybrid distributions. Suppose there exists a uniform QPT three-argument
decision algorithm \(\Dec(P, \aux_P, m)\) outputting a bit such that for every
valid \((P, \aux_P) \in \calF\) and every final tested message
\(m \in \{0,1\}^{m_0}\) appearing in the evaluated hybrids,
\begin{equation}\label{eq:dec-gap}
  \Pr\bigl[\Dec(P, \aux_P, m) \neq \bfone[m \in L_P]\bigr]
  \;\le\; \frac{1}{2} - \gamma_{\mathrm{dec}}(n)
\end{equation}
for an effectively known inverse-polynomial gap
\(\gamma_{\mathrm{dec}}(n) \ge 1/\poly(n)\) (in particular,
\(\gamma_{\mathrm{dec}} = 1/6\) for standard \(\BQP\)). (This condition is
sufficient; we do not prove a converse establishing maximality among all
families admitting \(\RealAuth\) reductions.)

\begin{theorem}[Auxiliary-Decidable Real Authorization]\label{thm:aux-realauth}
Under~\eqref{eq:dec-gap}, let \(r_{\mathrm{amp}}\) be the least odd integer
satisfying \(r_{\mathrm{amp}} \ge \lceil (3D + 6)/(2\gamma_{\mathrm{dec}}(n)^2) \rceil\).
Run \(\Dec(P, \aux_P, m)\) independently \(r_{\mathrm{amp}}\) times with fresh
coins (and, if \(\aux_P\) is a consumable quantum advice state, independent
fresh copies conditional on the evaluated transcript and unentangled with
adversarial registers---total copy budget at most
\(I \cdot M_{\mathrm{out}} \cdot r_{\mathrm{amp}}\) across all evaluated
pairs---or classical \(\aux_P\) reused across runs) and output the majority
bit; call the resulting algorithm \(\Dec^*\). For any
adversary issuing at most \(I\) registrations/reveals and outputting a
deduplicated final candidate list \(\calO\) of size at most \(M_{\mathrm{out}}\)
with \(I \cdot M_{\mathrm{out}} \le 2^{2D}\) and \(F = I + Q \le 2^D\):
\begin{enumerate}
\item Every algorithm (setup, issuance, signing, verification), exact
\(\TV = 0\) policy-and-witness privacy, \(\SIM\), and exact-log \(\EXT\) of
Section~\ref{sec:pbs} remain completely unchanged.
\item In the \(\RealAuth\) experiment over \(\calF\), letting
\(\beta_{\mathrm{amp}} = 2^{-3D - 6}\) and writing \(\alpha\) for the maximum
QPT plain decision-LWE advantage on one instance of at most
\(\max(L, DM, L_H, D)\) rows (including the polynomial time of evaluating
\(\Dec^*\) on at most \(I \cdot M_{\mathrm{out}}\) pairs),
\begin{equation}\label{eq:aux-realauth-bound}
  \RealAuth(\calF)
  \;\le\; \Bigl(4 + \frac{1}{1 - \eta}\Bigr)\alpha
          + 2\delta + 2F\epsilon(\nu_i) + \Gamma
          + 2 I M_{\mathrm{out}} \beta_{\mathrm{amp}}.
\end{equation}
\item Under the finite absorption condition \(E + 2^{-D-5} \le 2^{-D-1}\)
(where \(E = 2\delta + 2F\epsilon(\nu_i) + \Gamma\), which holds eventually for
every polynomial profile and polynomial \(I, Q, M_{\mathrm{out}}\)), the
single-execution eight-slot decision test of Section~\ref{sec:single-test}
yields \(\RealAuth(\calF) \le 8\alpha\) with zero final additive error.
\end{enumerate}
\end{theorem}
\begin{proof}
For each independent call \(Y_u \in \{0,1\}\) of \(\Dec(P, \aux_P, m)\) with
\(\Pr[Y_u \neq b^*] \le \frac{1}{2} - \gamma_{\mathrm{dec}}\) (where
\(b^* = \bfone[m \in L_P]\)), set
\(Z_u = \bfone[Y_u \neq b^*] - \EE[\bfone[Y_u \neq b^*]]\). Then
\(\EE[\sum_{u=1}^{r_{\mathrm{amp}}} \bfone[Y_u \neq b^*]] \le (\frac{1}{2} - \gamma_{\mathrm{dec}}) r_{\mathrm{amp}}\),
so an incorrect majority requires
\(\sum_{u=1}^{r_{\mathrm{amp}}} Z_u \ge \gamma_{\mathrm{dec}} r_{\mathrm{amp}}\).
By Hoeffding's inequality for independent \([0,1]\)-valued random variables,
\[
  \Pr\bigl[\Dec^*(P, \aux_P, m) \neq b^*\bigr]
  \;\le\; \exp\bigl(-2\gamma_{\mathrm{dec}}^2 r_{\mathrm{amp}}\bigr)
  \;\le\; e^{-3D - 6} \;<\; 2^{-3D - 6} \;=\; \beta_{\mathrm{amp}},
\]
since \(e > 2\). Because \(r_{\mathrm{amp}}\) is odd, ties cannot occur, and
since \(r_{\mathrm{amp}} = \poly(n)\), \(\Dec^*\) is uniform QPT.

Let \(W_{\mathrm{true}}\) denote the true \(\RealAuth\) winning indicator on
\((Q_{\mathrm{rev}}, \calO, \mathrm{calls})\), and let \(W_{\mathrm{dec}}\)
denote the indicator obtained by replacing each membership test \(m \in L_P\)
(\(P \in Q_{\mathrm{rev}}\), \((m, \sigma) \in \calO\)) with
\(\Dec^*(P, \aux_P, m)\) evaluated with fresh independent coins after the
adversary halts. (The augmenting-path matching test itself is deterministic and
exact.) At any fixed transcript \((Q_{\mathrm{rev}}, \calO, \mathrm{calls})\),
\(|Q_{\mathrm{rev}}| \le I\) and \(|\calO| \le M_{\mathrm{out}}\), so a union
bound over at most \(I M_{\mathrm{out}}\) evaluations gives
\[
  \Pr[W_{\mathrm{dec}} \neq W_{\mathrm{true}}]
  \;\le\; I M_{\mathrm{out}} \beta_{\mathrm{amp}} \;=:\; \Delta_{\mathrm{dec}}.
\]
This bound holds in every hybrid because \(\Dec^*\) uses fresh coins
independent of the transcript. Writing \(T_i = \Pr_{\mathrm{R}i}[W_{\mathrm{true}}]\)
and \(C_i = \Pr_{\mathrm{R}i}[W_{\mathrm{dec}}]\):
\begin{itemize}
\item \(T_0 = T_1\) (exact \(\TV = 0\), Lemma~\ref{lem:coherent-privacy});
\item \(T_1 \le T_2 + \delta\) (statistical distance between real and uniform
outer keys; no decider is needed);
\item \(T_2 \le C_2 + \Delta_{\mathrm{dec}}\);
\item \(C_2 - C_3 = -d_1 \le \alpha\) (a QPT test running \(\Dec^*\) on the
final list without \(v\));
\item \(C_3 - C_4 = -d_2 \le \alpha\) (\(C_3\) telescopes identically, so no
second error penalty is charged at \(\mathrm{R3}\));
\item \(C_4 \le T_4 + \Delta_{\mathrm{dec}} \le \Pr_{\mathrm{R4}}[\EXT] + \Delta_{\mathrm{dec}}\).
\end{itemize}
Combining these lines yields
\(T_0 \le -d_1 - d_2 - d_3 - d_4 + \frac{d_H}{1-\eta} + E + 2\Delta_{\mathrm{dec}}\),
proving~\eqref{eq:aux-realauth-bound}. Since \(I M_{\mathrm{out}} \le 2^{2D}\),
we have \(2\Delta_{\mathrm{dec}} \le 2 \cdot 2^{2D} \cdot 2^{-3D-6} = 2^{-D-5}\).
Replacing \(E\) by \(E + 2\Delta_{\mathrm{dec}} \le 2^{-D-1}\) in the
eight-slot mixture of Section~\ref{sec:single-test} absorbs all additive terms
into \(d_* \ge 2^{-D-1}\).
\end{proof}

Because the plain decision-LWE assumption already ranges over QPT
distinguishers, Theorem~\ref{thm:aux-realauth} covers the policy families
collected in Table~\ref{tab:aux-classes}.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\caption{Concrete policy classes covered by Theorem~\ref{thm:aux-realauth} with
\(K \le 8\) and zero final additive error under plain decision-LWE.}
\label{tab:aux-classes}
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{@{}P{3.3cm}P{2.5cm}Y@{}}
\toprule
Policy class \(\calF\) & Auxiliary datum \(\aux_P\) & Reason~\eqref{eq:dec-gap} holds \\
\midrule
\(\mathsf{P}\) / \(\BPP\) projections (incl.\ ABS, constrained sigs., point/prefix/range) & \(\bot\) & Polynomial-time (resp.\ bounded-error PPT) decider \\
\addlinespace[1.5pt]
\(\BQP\)-decidable projections (e.g., Abelian-HSP, discrete-log, unit-group, Simon-period witness policies) & \(\bot\) & Uniform QPT decider with gap \(\ge 1/6\) \\
\addlinespace[1.5pt]
Non-uniform \(\BQP/\mathsf{poly}\) or consumable \(\BQP/\mathsf{qpoly}\) (under non-uniform LWE) & Classical advice, or \(\le I M_{\mathrm{out}} r_{\mathrm{amp}}\) copies of quantum advice & Non-uniform QPT decider (requires the same advice model in the plain decision-LWE assumption) \\
\addlinespace[1.5pt]
\(\TFNP\) (total on valid domain) and uniformly bounded-witness NP (\(|w'| \le c\log n\)) & \(\bot\) & \(L_P = \{0,1\}^{m_0}\) (constant \(1\)), or exhaustive witness scan in \(\poly(n)\) \\
\addlinespace[1.5pt]
Exact-promise \(\BQP\) families (\(m \in L_P \iff m \in Y_P\) on all final tested pairs across hybrids, \(Y_P \in \BQP\) uniformly in \(P\)) & \(\bot\) & Uniform agreement on final tested pairs preserves both \(\mathrm{R2}\)--\(\mathrm{R3}\) evaluation and \(\mathrm{R4} \le \EXT\) \\
\addlinespace[1.5pt]
Trapdoor-decidable NP (e.g., commitment/ciphertext opening policies with \(\td_P = \mathsf{sk}_P\) held by the challenger) & Trapdoor \(\td_P\) & Efficient decider using \(\td_P\); \(\td_P\) never enters signatures (\(\TV = 0\) preserved) \\
\bottomrule
\end{tabularx}
\end{table}

\begingroup
\spaceskip=.333em plus .245em minus .111em
\begin{thmcor}[Witness-Certified Real Authorization (\(\CertRealAuth\))]\label{cor:cert-realauth}
Because a non-membership refutation certificate \(u_P\) arrives with the final
candidate output \((m, \sigma, \{u_P\}_{P \in Q_{\mathrm{rev}}})\) rather than
at policy registration, witness-certified authorization is a separate
certified-game corollary rather than an instantiation of three-argument
\(\Dec(P, \aux_P, m)\) in Theorem~\ref{thm:aux-realauth}. Specifically, pair
each policy \(P \in \calF\) with a public polynomial-time checker
\(Q_P(m, u)\) satisfying the soundness condition
\((\exists u\, Q_P(m, u) = 1) \Rightarrow m \notin L_P\). Define the \(\CertRealAuth\) winning predicate by \emph{filtering before
matching}: per candidate \((m, \sigma, \{u_P\}_{P \in Q_{\mathrm{rev}}})\),
verify \(\mathrm{Verify}(\pk, m, \sigma) = 1\) and \(Q_P(m, u_P) = 1\) for
every revealed \(P \in Q_{\mathrm{rev}}\) (vacuously satisfied if
\(Q_{\mathrm{rev}} = \emptyset\)); form the deduplicated list of certified
valid pairs \((m, \sigma)\) (counting duplicate encodings with distinct
certificates at most once); and \emph{then} apply the injectability or
exact-log matching test to that filtered list. (Matching prior to filtering
would allow a removable pair to consume an eligible call and falsely leave a
certified pair unmatched.) Then \(\mathrm{R2} \to \mathrm{R3}\) and
\(\mathrm{R3} \to \mathrm{R4}\) evaluate this winning indicator
deterministically in polynomial time (\(\Delta_{\mathrm{dec}} = 0\)), and at
\(\mathrm{R4}\) soundness forces every certified pair to satisfy
\(m \notin \bigcup_{P \in Q_{\mathrm{rev}}} L_P\), so the filtered list is a
subset of the \(\EXT\) residual list, yielding
\(\Pr_{\mathrm{R4}}[\CertRealAuth] \le \Pr_{\mathrm{R4}}[\EXT]\) and hence the
exact bound~\eqref{eq:aux-realauth-bound} with \(\Delta_{\mathrm{dec}} = 0\)
(\(K \le 8\) with zero final additive error under~\eqref{eq:absorb}).
\end{thmcor}
\endgroup

\FloatBarrier
\begin{remark}[Promise approximations, \(\CertRealAuth\) completeness, and query distributions]\label{rem:aux-scope}
Three scope distinctions deserve emphasis:
\begin{enumerate}
\item A one-sided \emph{over-approximation} \(L_P \subseteq Y_P\) with
\(Y_P \in \BQP\) gives \(m \notin \bigcup Y_P \Rightarrow m \notin \bigcup L_P\),
hence \(W_Y \subseteq W_L\) and \(\Pr[W_Y] \le \Pr[W_L]\); upper-bounding
\(\Pr[W_Y]\) therefore does \emph{not} upper-bound \(\Pr[W_L]\) (as
\(Y_P = \{0,1\}^{m_0}\) illustrates). Conversely, a proper
\emph{under-approximation} \(Y_P \subsetneq L_P\) breaks
\(\mathrm{R4} \le \EXT\) because an extracted witness may satisfy
\(m \in L_P \setminus Y_P\). Exact agreement on queried inputs is required to
recover the original \(\RealAuth\) bound.
\item In Corollary~\ref{cor:cert-realauth}, soundness of \(Q_P\) alone suffices
for \(\Pr_{\mathrm{R4}}[\CertRealAuth] \le \Pr_{\mathrm{R4}}[\EXT]\). Without
completeness of \(Q_P\), however, \(\CertRealAuth\) \emph{can be strictly
weaker} than ordinary \(\RealAuth\) (as an always-rejecting \(Q_P\)
illustrates). When \(Q_P\) is both sound and complete (for example, dual
\(\coNP\) verifiers for \(\NP \cap \coNP\)), \(\CertRealAuth\) coincides with
\(\RealAuth\) on certified outputs.
\item Condition~\eqref{eq:dec-gap} only needs to hold on the pairs \((P, m)\)
actually queried by the evaluated algorithm, so worst-case hard policies that
are QPT-decidable on the relevant query distribution are likewise covered.
\end{enumerate}
\end{remark}

\subsection{Definitional separation between \texorpdfstring{\((\SIM, \EXT)\)}{(SIM, EXT)} and unrestricted NP \texorpdfstring{\(\RealAuth\)}{RealAuth}}\label{sec:sep-pi-star}

Could the other guarantees supply the missing implication? Under plain
decision-LWE, even the conjunction of exact
\(\TV = 0\) privacy, \(\SIM\), exact-log \(\EXT\) (quantified over all bounded
polynomial-size NP circuits), and \(\RealAuth\) for all \(\BQP\)-decidable
policy classes does \emph{not} logically imply unrestricted NP-relation
\(\RealAuth\). Bellare and Fuchsbauer~\cite[Thm.~1]{bf14} address their own
games. Applying that implication here would require a separate argument
relating the winning predicates and the information available to the tester.

\paragraph{Abstract tuple construction \(\Pi^*\).}
Fix a profile accommodating message length \(m_0 = D_\Phi (n + 1) w\) with
\(D_\Phi = 4n\), witness length
\(|w'| = D + D_\Phi \lceil \log(2t + 1) \rceil\), and the fixed,
\(\pk^*\)-independent polynomial-size Boolean predicate \(P_{\mathrm{LWE}}\):
\begin{equation}\label{eq:p-lwe}
\begin{aligned}
  P_{\mathrm{LWE}}(m, w') = 1
  \iff\;& m = (A', y') \in \ZZ_q^{D_\Phi \times n} \times \ZZ_q^{D_\Phi},\quad
          w' = (s, e) \in \ZZ_q^n \times [-t, t]^{D_\Phi},\\
        & A' s + e \equiv y' \pmod q,
\end{aligned}
\end{equation}
with fixed-width canonical binary parsing under a dedicated fixed-type tag
(matching the canonical length-tagged encoding convention of
Section~\ref{sec:games} with profile widths adjusted to include the tag;
malformed encodings evaluate to \(0\)). Because
\(w \ge 72 > 4\), we have \(D_\Phi = 4n \le nw = D\), so
\(\Phi = (A_\Phi, y_\Phi)\) consists of at most \(D\) rows of one plain
decision-LWE instance. Let
\(\Sigma = (\mathrm{RealSetup}, \mathrm{SimSetup}, \mathrm{Issue}, \mathrm{Sign}, \mathrm{SimSign}, \mathrm{Verify}, \mathrm{Ext})\)
be the PBS scheme of Section~\ref{sec:pbs} at this profile with signature width
\(s_{\mathrm{sig}}\) and inner-credential width \(\calP_i\), and set
\(s_{\mathrm{sig}}^* = 1 + \max(s_{\mathrm{sig}}, \calP_i)\). Define the tuple
\(\Pi^*\):
\begin{itemize}
\item \textbf{\(\mathrm{RealSetup}^*(1^n)\):} Sample
\((\pk, \msk) \leftarrow \Sigma.\mathrm{RealSetup}(1^n)\) and an independent
uniform tuple
\(\Phi = (A_\Phi, y_\Phi) \leftarrow \ZZ_q^{D_\Phi \times n} \times \ZZ_q^{D_\Phi}\).
Output \(\pk^* = (\pk, \Phi)\) and \(\msk^* = \msk\).
\item \textbf{\(\mathrm{SimSetup}^*(1^n)\):} Sample
\((\pk, \msk, \td_{\mathrm{ext}}) \leftarrow \Sigma.\mathrm{SimSetup}(1^n)\)
and an independent LWE tuple
\(\Phi = (A_\Phi, A_\Phi s_\Phi + e_\Phi \bmod q)\) with uniform
\(s_\Phi \leftarrow \ZZ_q^n\), \(A_\Phi \leftarrow \ZZ_q^{D_\Phi \times n}\),
and \(e_\Phi \leftarrow \chi^{D_\Phi}\). Output \(\pk^* = (\pk, \Phi)\),
\(\msk^* = \msk\), and \(\td_{\mathrm{ext}}^* = (\td_{\mathrm{ext}}, s_\Phi, e_\Phi)\).
\item \textbf{\(\mathrm{Issue}^*\):} Execute \(\Sigma.\mathrm{Issue}\) verbatim
(ignoring \(\Phi\); issued credentials are unchanged).
\item \textbf{\(\mathrm{Sign}^*\), \(\mathrm{SimSign}^*\):} Execute
\(\Sigma.\mathrm{Sign}\) (resp.\ \(\Sigma.\mathrm{SimSign}\)) verbatim
(ignoring \(\Phi\)), mapping any nonzero output \(\sigma\) to
\(0 \parallel \sigma \parallel 0^{s_{\mathrm{sig}}^* - 1 - s_{\mathrm{sig}}}\)
and the all-zero failure output to \(0^{s_{\mathrm{sig}}^*}\).
\item \textbf{\(\mathrm{Verify}^*(\pk^*, m, \sigma^*)\):} If \(\sigma^*\)
begins with bit \(0\), check trailing zero-padding, strip the leading \(0\) and
padding to recover \(\sigma\), and return \(\Sigma.\mathrm{Verify}(\pk, m, \sigma)\).
If \(\sigma^*\) begins with bit \(1\), check \(m = \Phi\) and trailing
zero-padding, strip the leading \(1\) and padding to recover
\(\cred \in \{0,1\}^{\calP_i}\), and return \(1\) iff \(\cred\) satisfies the
inner verification predicate of Section~\ref{sec:pbs} for tag
\((0, P_{\mathrm{LWE}})\) under \(\pk\)'s inner local key, hash
specification, authentication root, and \(u\).
\item \textbf{\(\mathrm{Ext}^*(\pk^*, \td_{\mathrm{ext}}^*, m, \sigma^*)\):}
If \(\sigma^*\) begins with \(0\), check trailing zero-padding (returning
\(\bot\) if nonzero), strip the leading \(0\) and padding to recover
\(\sigma\), and return \(\Sigma.\mathrm{Ext}(\pk, \td_{\mathrm{ext}}, m, \sigma)\).
If \(\sigma^*\) begins with \(1\), return \((P_{\mathrm{LWE}}, (s_\Phi, e_\Phi))\)
when \(\mathrm{Verify}^*(\pk^*, m, \sigma^*) = 1\), and \(\bot\) otherwise.
\end{itemize}
Observe that \(\mathrm{Verify}^*\) is purely public, \(\mathrm{Sign}^*\) and
\(\mathrm{SimSign}^*\) never emit leading bit \(1\), and \(P_{\mathrm{LWE}}\)
is an ordinary bounded polynomial-size Boolean predicate independent of \(\pk^*\).

In part~4, one uniform decider must satisfy~\eqref{eq:dec-gap} on all
admissible final tested pairs across the family and hybrids, not just the
support of one adversary. Whenever the family admits \(P_{\mathrm{LWE}}\),
the experiment in part~5 tests every possible public tuple in its support,
which on the real side is the entire tuple space.

\begin{theorem}[Definitional Separation between \((\SIM, \EXT)\) and Unrestricted NP \(\RealAuth\)]\label{thm:sep-pi-star}
Under the parameter choices of Table~\ref{tab:params} and QPT hardness of plain
decision-LWE, the abstract tuple construction \(\Pi^*\) satisfies all five
properties simultaneously:
\begin{enumerate}
\item \emph{(Correctness and exact privacy)} Issuance correctness is perfect;
signing completeness error is at most \(\epsilon(\nu_o)\) (or \(0\) with
expected-time retry); and exact \(\TV = 0\) policy-and-witness privacy (including the failure
symbol, coherent fresh-tape XOR channels, and conditioning on \(\msk^*\),
\(\Phi\), all setup and issuance coins, and both keys) matches
Section~\ref{sec:pbs} identically.
\item \emph{(\(\SIM\) for all bounded poly-size NP predicates, releasing \(\msk^*\))}
\(\SIM(\Pi^*) \le 3\alpha + \delta\), where \(\alpha\) is the single-execution
plain decision-LWE advantage on at most \(\max(L, DM, L_H, D)\) rows (yielding
\(\SIM(\Pi^*) \le 4\alpha\) per orientation, or the maximum of two explicit
four-slot tests, whenever \(\delta \le 2^{-D-1}\)).
\item \emph{(\(\EXT\) for all bounded poly-size NP predicates, including coherent calls and classical exact-log)}
\(\EXT(\Pi^*) \le (2 + \frac{1}{1-\eta})\alpha + \delta + 2F\epsilon(\nu_i) + \Gamma\)
(\(K \le 8\) with zero final additive error under~\eqref{eq:absorb}).
\item \emph{(\(\RealAuth\) for all \(\BQP\)-decidable families)} Under QPT
hardness of plain decision-LWE and the baseline profile of
Lemma~\ref{lem:params}, for every fixed uniform family \(\calF\)
satisfying~\eqref{eq:dec-gap} with \(\aux_P = \bot\), the predicate
\(P_{\mathrm{LWE}}^{(n)}\) belongs to \(\calF_n\) for at most finitely many
dimensions \(n\), and \(\RealAuth(\Pi^*, \calF)\) satisfies~\eqref{eq:aux-realauth-bound}
at every dimension \(n\) (with \(\Phi\) kept uniform throughout the
\(\RealAuth\) comparison at all nonexceptional \(n\), without claiming a
uniform branch selector for any non-effective exceptional set).
\item \emph{(Failure of unrestricted NP-relation \(\RealAuth\))} Define the
explicit polynomial-time procedure \(M^*(\pk^*)\): read \(\Phi\) from \(\pk^*\),
register and reveal the single policy \(P_{\mathrm{LWE}}\) to obtain
\((P_{\mathrm{LWE}}, \cred)\), make zero signing queries, and output
\((\Phi,\, 1 \parallel \cred \parallel 0^{s_{\mathrm{sig}}^* - 1 - \calP_i})\).
Then
\[
  \Pr_{\mathrm{RealSetup}^*}\bigl[M^* \text{ satisfies the } \RealAuth \text{ winning predicate}\bigr]
  \;\ge\; 1 - q^{-n} \;=\; 1 - 2^{-D},
\]
whereas
\[
  \Pr_{\mathrm{SimSetup}^*}\bigl[M^* \text{ satisfies the } \RealAuth \text{ winning predicate}\bigr]
  \;=\; 0.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
1. \(\mathrm{Sign}^*\) and \(\mathrm{SimSign}^*\) apply a fixed injective
padding to \(\Sigma\)'s outputs and ignore \(\Phi\), so correctness and exact
\(\TV = 0\) channel equality carry over directly from Theorem~\ref{thm:main}
and Lemma~\ref{lem:coherent-privacy}.

2. In \(\SIM\), compare \((\mathrm{RealSetup}^*, \mathrm{Sign}^*)\) with
\((\mathrm{SimSetup}^*, \mathrm{SimSign}^*)\) with \(\msk^*\) included:
switch \(\mathrm{Sign}^* \to \mathrm{SimSign}^*\) (gap \(0\) by exact
\(\TV = 0\)); switch \(\pk\) from \(\Sigma.\mathrm{RealSetup}\) to
\(\Sigma.\mathrm{SimSetup}\) while holding \(\Phi\) as independent uniform
local randomness (gap \(\le 2\alpha + \delta\) by Theorem~\ref{thm:main});
finally switch \(\Phi\) from uniform to LWE using \(D_\Phi = 4n \le D\) rows of
one plain decision-LWE instance while sampling \((\pk, \msk, \td_{\mathrm{ext}})\)
locally (gap \(\le \alpha\), since \(\mathrm{SimSign}^*\) does not read
\(\Phi\)). The triangle inequality gives \(\SIM(\Pi^*) \le 3\alpha + \delta\).

3. In \(\EXT\), run the hybrid sequence
\(\mathrm{E0} \to \mathrm{E1} \to \mathrm{E2} \to \mathrm{E3} \to \mathrm{E4}\)
of Section~\ref{sec:hybrids} verbatim with
\(\Phi = (A_\Phi, A_\Phi s_\Phi + e_\Phi)\) sampled independently at setup
and \((s_\Phi, e_\Phi)\) retained in \(\td_{\mathrm{ext}}^*\). None of the
inner-key switches or projection estimates read \(\Phi\). At \(\mathrm{E4}\),
take any remaining deduplicated valid pair \((m, \sigma^*)\) not removed by
\(\mathrm{Ext}^*\):
\begin{itemize}
\item If \(\sigma^*\) begins with \(0\), it falls under the exact
Section~\ref{sec:hybrids} accounting (and every oracle response begins with
\(0\) or is all-zero).
\item If \(\sigma^*\) begins with \(1\), validity guarantees \(m = \Phi\) and
that \(\cred\) satisfies the inner verification predicate for tag
\((0, P_{\mathrm{LWE}})\). Moreover,
\(\mathrm{Ext}^*(\pk^*, \td_{\mathrm{ext}}^*, \Phi, \sigma^*)\) outputs
\((P_{\mathrm{LWE}}, (s_\Phi, e_\Phi))\), which satisfies
\(P_{\mathrm{LWE}}(\Phi, (s_\Phi, e_\Phi)) = 1\) deterministically because
\(e_\Phi \in \supp(\chi)^{D_\Phi} \subseteq [-t, t]^{D_\Phi}\). Because
\((m, \sigma^*)\) was not removed by \(\mathrm{Ext}^*\), the policy
\(P_{\mathrm{LWE}}\) cannot lie in the revealed set \(Q_{\mathrm{rev}}\).
Therefore \(\cred\) decodes under the inner extraction secret \(v_{\mathrm{in}}\)
(available at \(\mathrm{E4}\)) to either an opening of \(u = \calH(X)\) or a
valid authentication-tree path to the unissued tag \((0, P_{\mathrm{LWE}})\),
which is disjoint from all issued tags \((0, P)\) (\(P \neq P_{\mathrm{LWE}}\))
and all ephemeral tags \((1, f)\). This enters the exact same collision-or-guess
accounting at \(\mathrm{E4}\) with zero additional loss.
\end{itemize}

4. By a union bound over all \(q^n\) secrets \(s \in \ZZ_q^n\) and independence
of the \(D_\Phi = 4n\) uniform components of \(y_\Phi\), using \(t = B^2\),
\(2t + 1 \le 3B^2\), and \(q \ge 2^{40} B^6 k^4\) so \((2t + 1)^2 \le 9B^4 < q\),
\begin{equation}\label{eq:plwe-mass}
  \Pr_{\Phi \leftarrow \mathrm{Unif}}\bigl[\Phi \in L_{P_{\mathrm{LWE}}}\bigr]
  \;\le\; q^n \left(\frac{2t + 1}{q}\right)^{4n}
  \;\le\; q^n \cdot q^{-2n} \;=\; q^{-n} \;=\; 2^{-D}.
\end{equation}
If a family \(\calF\) satisfies~\eqref{eq:dec-gap} with \(\aux_P = \bot\) and
contains \(P_{\mathrm{LWE}}^{(n)}\) at dimension \(n\), then
\(\Dec^*(P_{\mathrm{LWE}}^{(n)}, \bot, \cdot)\) returns \(1\) with
probability at least \(1 - \beta_{\mathrm{amp}}\) on every LWE sample (since
\((s_\Phi, e_\Phi)\) witnesses \(\Phi \in L_{P_{\mathrm{LWE}}}\)) and returns
\(0\) with probability at least \(1 - 2^{-D} - \beta_{\mathrm{amp}}\) on
uniform \(\Phi\), yielding a QPT decision-LWE distinguisher of advantage
\(\alpha(n) \ge 1 - 2^{-D} - 2\beta_{\mathrm{amp}}\). Asymptotically, under
QPT hardness of plain decision-LWE (negligible \(\alpha(n)\)),
\(P_{\mathrm{LWE}}^{(n)}\) can belong to \(\calF_n\) for at most finitely
many dimensions \(n\) (and at any finite \(n\) where
\(P_{\mathrm{LWE}}^{(n)} \in \calF_n\), we have \(\alpha(n) > 1/2\) so
\eqref{eq:aux-realauth-bound} holds trivially because its right-hand side
exceeds \(1\)). For every dimension \(n\) with
\(P_{\mathrm{LWE}}^{(n)} \notin \calF_n\), \(P_{\mathrm{LWE}}^{(n)}\) is never
revealed in \(\RealAuth(\Pi^*, \calF)\), and every valid pair beginning with
bit \(1\) certifies the unissued tag \((0, P_{\mathrm{LWE}}^{(n)})\) at
\(\mathrm{E4}\), matching \(\Sigma\)'s bound~\eqref{eq:aux-realauth-bound}.

5. By perfect issuance correctness of \(\Sigma\), the output of \(M^*(\pk^*)\)
satisfies \(\mathrm{Verify}^*(\pk^*, \Phi, \sigma^*) = 1\) with probability
\(1\), and with zero signing queries it is unmatched whenever
\(\Phi \notin L_{P_{\mathrm{LWE}}}\). By~\eqref{eq:plwe-mass}, this holds
with probability at least \(1 - 2^{-D}\) under \(\mathrm{RealSetup}^*\), while
under \(\mathrm{SimSetup}^*\) we always have \(\Phi \in L_{P_{\mathrm{LWE}}}\)
so the winning probability is \(0\).
\end{proof}

\begin{thmcor}[No Implication to Unrestricted NP \(\RealAuth\)]\label{cor:no-impl}
If a falsifiable assumption \(\mathcal{C}\) and plain decision-LWE are both
hard against QPT, then no QPT reduction \(R\) (even non-black-box in the
source code of the procedure \(M^*\)) can prove that every scheme tuple
satisfying exact \(\TV = 0\) privacy, \(\SIM\), exact-log \(\EXT\) (for all
bounded poly-size NP predicates), and \(\BQP\)-\(\RealAuth\) also satisfies
unrestricted NP-relation \(\RealAuth\): instantiating \(R\) on \((\Pi^*, M^*)\)
produces a QPT algorithm \(R(M^*)\) with non-negligible advantage against
\(\mathcal{C}\).
\end{thmcor}

\begin{thmcor}[General \((\mathrm{NO}, (\mathrm{YES}, w))\) Sampler Criterion]\label{cor:general-sampler}
Qualitatively, the tuple construction \(\Pi^*\) extends when
\(P_{\mathrm{LWE}}\) is replaced by any uniformly nameable bounded
polynomial-size predicate family \(P_L\) (sharing a common canonical output
format) whose language \(L = L_{P_L}\) admits independent PPT (or QPT, shifting
the setup implementation class accordingly) samplers
\(\mathrm{Samp}_0(1^n) \mapsto \Phi_0\) with
\(\Pr[\Phi_0 \notin L] \ge 1 - \negl(n)\) and
\(\mathrm{Samp}_1(1^n) \mapsto (\Phi_1, w_1)\) with
\(\Pr[P_L(\Phi_1, w_1) = 1] = 1\), such that the two \emph{public marginals}
\(\Phi_0\) and \(\Phi_1\) are QPT-indistinguishable with advantage
\(\alpha_{\mathrm{samp}}\) (in the same auxiliary/advice model). Then
\(\SIM(\Pi^*) \le 2\alpha + \delta + \alpha_{\mathrm{samp}}\) and the real
winning probability of \(M^*\) is at least \(1 - \Pr[\Phi_0 \in L]\) (versus
\(0\) under \(\mathrm{SimSetup}^*\)); this covers uncertified \(\NP \cap \coNP\)
languages whenever such average-case hard samplers exist. Because
\(\alpha_{\mathrm{samp}}\) may come from a separate assumption, the finite
exceptional-dimension analysis and four-slot single-assumption accounting of
Theorem~\ref{thm:sep-pi-star} do not transfer verbatim.
\end{thmcor}

\begin{remark}[Scope of the definitional separation]\label{rem:sep-scope}
Theorem~\ref{thm:sep-pi-star} leaves open whether the unmodified \(\Sigma\)
of Section~\ref{sec:pbs} satisfies unrestricted NP-relation \(\RealAuth\).
It shows that \(\SIM + \EXT \Rightarrow \RealAuth\) can fail without an
efficient test for \(m \in L_P\). In \(\Pi^*\),
\(\Phi \notin L_{P_{\mathrm{LWE}}}\) under \(\mathrm{RealSetup}^*\)
with probability at least \(1 - 2^{-D}\), whereas
\(\Phi \in L_{P_{\mathrm{LWE}}}\) under \(\mathrm{SimSetup}^*\) with certainty.
The two setups are nevertheless computationally indistinguishable.
In Bellare--Fuchsbauer's \(\EXT\)
game~\cite{bf14}, \(\mathrm{Ext}\) is explicitly permitted to depend on the
trapdoor \(\td_{\mathrm{ext}}\) emitted by \(\mathrm{SimSetup}\) (hidden from
the \(\SIM\) distinguisher).
\end{remark}

\subsection{Conditional uniform \texorpdfstring{\(\BQP\)}{BQP} barrier for generic \texorpdfstring{\(\mathrm{R2}\)--\(\mathrm{R3}\)}{R2--R3} predicate testing}\label{sec:conp-barrier}

\begin{theorem}[Uniform \(\coNP\) Barrier for \(\mathrm{R2}\)--\(\mathrm{R3}\) Predicate Testing]\label{thm:conp-barrier}
Let \(P_{\SAT}(\phi, w')\) be the bounded polynomial-size Boolean predicate
checking whether \(w'\) satisfies the encoded formula \(\phi\). Assume:
\begin{enumerate}
\item[(i)] for every formula length \(m_0\), a dimension \(n = \poly(m_0)\)
accommodating \(P_{\SAT}\) is uniformly computable in time \(\poly(m_0)\);
\item[(ii)] \(\mathrm{RealSetup}(1^n)\) and witness-free
\(\mathrm{SimSign}(\pk, \msk, \phi)\) are uniform PPT algorithms, with
\(\mathrm{SimSign}\) returning a valid signature (not \(\bot\)) with
probability at least \(1 - \epsilon_0\) (where \(\epsilon_0 \le 1/2\)) on
\emph{both} satisfiable and unsatisfiable \(\phi\) (in Section~\ref{sec:pbs},
this follows separately from the branch-\(1\) completeness bound
\(\epsilon_0 = \epsilon(\nu_o) < 1/2\), not from privacy alone); and
\item[(iii)] there is a uniform QPT tester \(T(\pk, Q_{\mathrm{rev}}, m, \sigma)\)
with a uniform inverse-polynomial bias \(\gamma(n) \ge 1/\poly(n)\) such that
for every \(\phi\) of length \(m_0\),
\[
  \Pr\bigl[T(\pk, \{P_{\SAT}\}, \phi, \sigma) = \bfone[\phi \notin L_{P_{\SAT}}]
           \;\big|\; \sigma \neq \bot\bigr]
  \;\ge\; \frac{1}{2} + \gamma(n),
\]
over \((\pk, \msk) \leftarrow \mathrm{RealSetup}(1^n)\) and
\(\sigma \leftarrow \mathrm{SimSign}(\pk, \msk, \phi)\) (zero signing queries).
\end{enumerate}
Then \(\coNP \subseteq \BQP\).
\end{theorem}
\begin{proof}
The tester need only be correct often enough on simulated signatures.
On input \(\phi\) of length \(m_0\), the decision procedure computes
\(n = \poly(m_0)\) uniformly and runs
\((\pk, \msk) \leftarrow \mathrm{RealSetup}(1^n)\) and
\(\sigma \leftarrow \mathrm{SimSign}(\pk, \msk, \phi)\). If \(\sigma \neq \bot\),
it returns \(T(\pk, \{P_{\SAT}\}, \phi, \sigma)\); if \(\sigma = \bot\), it
returns a fresh fair bit. The probability of outputting
\(\bfone[\phi \notin L_{P_{\SAT}}]\) is at least
\[
  (1 - \epsilon_0)\Bigl(\frac{1}{2} + \gamma(n)\Bigr) + \epsilon_0 \cdot \frac{1}{2}
  \;=\; \frac{1}{2} + (1 - \epsilon_0)\gamma(n).
\]
Since \((1 - \epsilon_0)\gamma(n) \ge \frac{1}{2}\gamma(n) \ge 1/\poly(m_0)\),
standard polynomial majority amplification places \(\UNSAT \in \BQP\), hence
\(\coNP \subseteq \BQP\).
\end{proof}

Theorem~\ref{thm:conp-barrier} takes as hypothesis a uniform QPT tester on
\(\mathrm{RealSetup}\) plus witness-free \(\mathrm{SimSign}\) (it does not
derive such a tester solely from \(\mathrm{R2}\)/\(\mathrm{R3}\) transcripts),
requires \(\epsilon_0 \le 1/2\) on both satisfiable and unsatisfiable inputs
(available for sufficiently large profiles in Section~\ref{sec:pbs}), and does
not automatically extend to non-uniform testers or arbitrary restricted
promise domains.

\section{Exact Fourier Privacy Boundaries, Kernel Optimality, and Tail-Spectrum Modulus Law}\label{sec:fourier-bounds}

How narrow must the frequency band be to hide every allowed opening?
Section~\ref{sec:threshold} gives the exact threshold and combines it with
concentration and worst-case decoding to bound the modulus. The size of the
integer coefficients is a different question: Section~\ref{sec:kernel-opt}
bounds their height by a real-cyclotomic norm and treats degree separately.
At \(q = \Theta(n^5 \log^5 n)\) an \(O(\log^2 n)\)-bit kernel suffices;
interpolation explains how the necessary modulus varies with the tail budget
(Section~\ref{sec:tail-spectrum}). Requiring compact support
(Section~\ref{sec:uncertainty}) or independent rational coins changes the
problem. In the latter case the probability of the open central box has a
sharp upper bound of \(2^{-s}\) (Section~\ref{sec:rational-bound}).

\subsection{Exact threshold and modulus converse}\label{sec:threshold}

Fix \(q = 2^w \ge 8\) and the key family \(K = (A \mid G - AT)\)
of~\eqref{eq:keygen} with arbitrary \(A \in \ZZ_q^{d \times L_0}\) and binary
\(T \in \{0,1\}^{L_0 \times M}\). Consider any coordinate sampler built from a
base probability mass function \(p_0\) on \(\ZZ_q\) whose Fourier coefficients
\(\widehat{p}_0(l) = \sum_{x \in \ZZ_q} p_0(x)\zeta^{lx}\) are
\emph{nonnegative}, strictly positive on precisely the residues of \([-H, H]\)
(\(0 \le H < q/2\)), and zero elsewhere; draw a common odd dilation \(j\) with
strictly positive weight at \(j = 1\), and conditional on \(j\) draw all seed
coordinates independently with law \(p_0(jx)\). The sampler \(A_0 / Z\) of
Section~\ref{sec:fourier} belongs to this family. Let \(s \ge 0\) be the
maximum number of exposed differences for one wire, and test whether
\((Y, K r + b_0(q/2)e_d)\) has identical law for \(b_0 \in \{0,1\}\) under
\emph{every fixed opening pattern} exposing up to \(s\) differences.

\begin{theorem}[Exact Fourier Privacy Threshold]\label{thm:threshold}
Define
\[
  \kappa(K) \;=\; \min_{\substack{v' \in \ZZ_q^d \\ v'_d\text{ odd}}} \max_{1 \le r \le L} |(K^T v')_r|_q.
\]
The fixed-pattern bit-hiding property holds at key \(K\) if and only if
\begin{equation}\label{eq:exact-thresh}
  (s + 1) H \;<\; \kappa(K).
\end{equation}
It holds for every generated key~\eqref{eq:keygen} if and only if
\((s + 1) H < r_* = \lceil q / (2(L_0 + 1)) \rceil\). In particular, for the
sampler of Section~\ref{sec:fourier} at fixed \(a\), the largest admissible
integer \(R\) is
\begin{equation}\label{eq:rmax}
  R_{\max} \;=\; 1 + \left\lfloor \frac{r_* - 1}{a(s + 1)} \right\rfloor.
\end{equation}
\end{theorem}
\begin{proof}
Shifting \(K r\) by \((q/2)e_d\) multiplies the image characteristic function
at character \(v' \in \ZZ_q^d\) by \((-1)^{v'_d}\). By finite Fourier
inversion, exact equality for every fixed fiber \(Y = y\) holds iff every
character with \(v'_d\) odd vanishes on every fiber. Because odd dilations
preserve the set of odd-last-coordinate characters, the proof of
Lemma~\ref{lem:fiber} shows that~\eqref{eq:exact-thresh} is sufficient.

Conversely, fix the opening pattern revealing \(s\) differences and no direct
openings, and evaluate at the all-zero fiber \(y = 0\). In each coordinate, the
conditional unnormalized weight at dilation \(j\) is \(p_0(j r')^{s+1}\). Its
Fourier transform is the \((s+1)\)-fold convolution of nonnegative sequences
strictly positive on \(j[-H, H] \bmod q\), hence is nonnegative everywhere and
strictly positive on the dilation of every residue represented in
\([-(s+1)H, (s+1)H]\) (even with modular wraparound). If~\eqref{eq:exact-thresh}
fails, let \(v'\) attain \(\kappa(K) \le (s+1)H\). At dilation \(j = 1\), every
coordinate of \(K^T v'\) lies in \([-(s+1)H, (s+1)H] \bmod q\), so the product
over coordinates is strictly positive, while every other dilation contributes a
nonnegative real term. Thus no cancellation can occur, and the two bit values
have strictly different masses on the positive-mass fiber \(y = 0\) (which also
passes any centered range test).

By Lemma~\ref{lem:radius}, \(\kappa(K) \ge r_*\) for all keys~\eqref{eq:keygen}.
To attain equality, take \(v' = e_d\), set every entry in the last row of \(A\)
equal to \(r_*\) (and all other rows of \(A\) to zero), and for each gadget
column whose last entry is \(u \in [0, q/2]\) place
\(\min(L_0, \lfloor u / r_* \rfloor)\) ones in the corresponding column of
\(T\). Since \((L_0 + 1) r_* \ge q/2\), every entry in the last row of
\(G - AT\) lies in \([0, r_*]\), giving \(\kappa(K) = r_*\) on a key in the
exact support of~\eqref{eq:keygen}. The strict integer inequality
\((s+1) a (R - 1) < r_*\) yields~\eqref{eq:rmax}.
\end{proof}

By contrast, an unweighted sum of short binary coins does not achieve exact
privacy on the key family~\eqref{eq:keygen} even with tiny leftover-hash error:
on the extremal key above (when \(r_* < q/2\)), at \(v' = e_d\) the binary
characteristic function is a product of factors \((1 + \zeta^u)/2\) with
\(0 \le u \le r_* < q/2\), none of which vanishes, failing already at \(s = 0\).

\begin{theorem}[Tail and Matching Modulus Converse]\label{thm:modulus-converse}
Keep \(M \ge 216\), \(L_0 = 16M\), \(L = 17M\), \(s \ge M\), \(16M \le q \le 2^{M/3}\),
and suppose a sampler in the family of Theorem~\ref{thm:threshold} satisfies
\eqref{eq:exact-thresh} for every generated key~\eqref{eq:keygen}, puts weight
at least \(1/q\) on dilation \(j = 1\), and satisfies the one-coordinate
concentration bound
\[
  \Pr[|X|_q > J_0] \;\le\; 2 q\, 2^{-8M}
\]
for a nonnegative integer \(J_0 < q/8\). Then
\begin{equation}\label{eq:tail-lb}
  J_0 \;\ge\; \frac{q M}{512 H} \;>\; \frac{M^3}{16}.
\end{equation}
Furthermore, if every dense signed opening vector in \([-2J_0, 2J_0]^L\) and
every error vector in \([-t, t]^L\) is required to satisfy
\(|e^T r|_q < q/8\), then necessarily
\[
  q \;>\; 16 L J_0 t \;>\; 17 M^4 t.
\]
For \(t = B^2\), this matches the asymptotic modulus order
\(q = \Theta(M^4 t) = \Theta(n^6 \log^4 n)\) of our construction, and forces
opening field width \(\lceil \log(4J_0 + 1) \rceil \ge 3\log M - 2\) versus our
upper bound \(\ell \le 3\log M + 15\).
\end{theorem}
\begin{proof}
We compare the mass of one point inside the central interval with the
values at interpolation nodes outside it. Since dilation \(1\) has weight
at least \(1/q\) and \(q \le 2^{M/3}\), the
base law satisfies \(\Pr_{p_0}[|X|_q > J_0] \le 2 q^2 2^{-8M} \le 2^{-7M}\).
Hence some integer \(x \in [-J_0, J_0]\) has \(p_0(x) \ge (1 - 2^{-7M})/(2J_0+1) \ge 1/(2q)\).
In particular \(H > 0\) (otherwise \(p_0\) is uniform, violating concentration).
By Theorem~\ref{thm:threshold} and integrality,
\(H \le (r_* - 1)/(s + 1) < q / (2(L_0 + 1)(s + 1)) < q / (32 M^2)\).

Consider the real trigonometric interpolant
\[
  f(t') \;=\; \frac{1}{q} \sum_{|l| \le H} \widehat{p}_0(l)\, e^{2\pi i l t' / q},
\]
which agrees with \(p_0\) on every integer \(t' \in \ZZ\). Because
\(|\widehat{p}_0(l)| \le 1\) and \(2H + 1 \le q\), its \(M\)-th derivative
satisfies \(|f^{(M)}(t')| \le (2\pi H / q)^M\) everywhere on \(\mathbb{R}\).
The spacing \(\Delta = \lceil (2J_0 + 1)/M \rceil\) gives \(M\) distinct
integer nodes \(t_i = J_0 + 1 + i\Delta\) for \(0 \le i < M\). Because \(q \ge 16M\)
and \(J_0 < q/8\), we have \(J_0 < t_i \le J_0 + 1 + (M-1)((2J_0+1)/M + 1) < q - J_0\),
so \(|t_i|_q > J_0\) and hence \(0 \le f(t_i) = p_0(t_i) \le 2^{-7M}\) for
every \(i\). Moreover, for every \(i\),
\(0 < t_i - x \le 2M\Delta \le 4J_0 + 2 + 2M\).

Let \(P_{\mathrm{Lag}}\) be the degree-\((M-1)\) Lagrange interpolating
polynomial of \(f\) at \(t_0, \dots, t_{M-1}\). Since
\(|t_i - t_{i'}| = |i - i'|\Delta\), the absolute Lagrange weights at \(x\)
sum to at most
\[
  \sum_{i=0}^{M-1} \frac{(2M\Delta)^{M-1}}{i!\,(M-1-i)!\,\Delta^{M-1}}
  \;=\; \frac{(4M)^{M-1}}{(M-1)!}
  \;\le\; 24^{M-1},
\]
using \(r! \ge (r/e)^r > (r/3)^r\) and \(M/(M-1) \le 2\) for \(M \ge 2\),
which yields \((4M)^{M-1}/(M-1)! \le (12 M/(M-1))^{M-1} \le 24^{M-1}\). By applying
Rolle's theorem \(M\) times to
\(f(t') - P_{\mathrm{Lag}}(t') - c\prod_{i=0}^{M-1}(t' - t_i)\) (with \(c\)
chosen to vanish at \(x\)), the interpolation remainder satisfies
\[
  \bigl|f(x) - P_{\mathrm{Lag}}(x)\bigr|
  \;\le\; \frac{(2\pi H / q)^M (4J_0 + 2 + 2M)^M}{M!}
  \;<\; \left(\frac{24 H (4J_0 + 2 + 2M)}{q M}\right)^M,
\]
using \(2\pi < 8\) and \(M! \ge (M/3)^M\). If \(J_0 < qM/(512 H)\), then
using \(H < q/(32M^2)\) and \(M \ge 216\),
\[
  \frac{24 H (4J_0 + 2 + 2M)}{q M}
  \;<\; 24\left(\frac{4}{512} + \frac{2 + 2M}{32 M^3}\right)
  \;<\; 24\left(\frac{4}{512} + \frac{3}{32 \cdot 216^2}\right)
  \;<\; \frac{1}{4}.
\]
Consequently \(p_0(x) = f(x) \le 24^{M-1} 2^{-7M} + 4^{-M} < 1/(2q)\),
contradicting \(p_0(x) \ge 1/(2q)\). Thus \(J_0 \ge qM/(512H) > M^3/16\),
proving~\eqref{eq:tail-lb}.

Finally, for dense signed boxes \([-2J_0, 2J_0]^L\) and errors \([-t, t]^L\),
requiring \(|e^T r|_q < q/8\) for all pairs is equivalent to \(2 L J_0 t < q/8\):
for \(J_0 = 0\) this holds trivially; for \(J_0 > 0\) and \(t \ge q/8\), one
coordinate with \(r_1 = 1\) and \(e_1 = q/8\) fails; for \(0 < t < q/8\), the
attainable integer dot products include \(t r\) for every
\(0 \le r \le 2 L J_0\), and if \(2 L J_0 t \ge q/8\) then the smallest
multiple \(t r \ge q/8\) lies in \([q/8, q/4)\), violating \(|t r|_q < q/8\).
Combining \(q > 16 L J_0 t\) with~\eqref{eq:tail-lb} yields
\(q > 16 (17 M)(M^3 / 16) t = 17 M^4 t\). Taking logs gives
\(\lceil \log(4J_0 + 1) \rceil \ge 3\log M - 2\), while our construction
satisfies \(W \le 2048 M^3\) and hence \(\ell \le 3\log M + 15\).
\end{proof}

Note that Theorem~\ref{thm:modulus-converse} is specific to the stated
nonnegative-interval Fourier support, exponential concentration, and worst-case
dense-box residual guarantee; it does not claim a universal modulus lower bound
for arbitrary lattice PBS schemes.

\subsection{Kernel optimality: real-cyclotomic Galois-norm and degree bounds}\label{sec:kernel-opt}

\begin{theorem}[Exact Bit-Length and Degree Lower Bounds]\label{thm:kernel-opt}
Let \(q = 2^w \ge 16\) and \(0 < \gamma \le 1/2\).
\begin{enumerate}
\item \emph{(Real-cyclotomic Galois-norm bit-length lower bound)} Let
\(Q(X) \in \ZZ[X]/(X^q - 1)\) be any integer polynomial such that
\(\beta_j = Q(\zeta^j) \ge 0\) for all odd \(j \in \ZZ_q\),
\(\beta_1 = \beta_{-1} > 0\), and \(\beta_j / \beta_1 \le \gamma\) for all odd
\(j \not\equiv \pm 1 \pmod q\). Then
\begin{equation}\label{eq:galois-lb}
  \log_2 \beta_1 \;\ge\; \left(1 - \frac{4}{q}\right)\log_2(1/\gamma), \qquad
  \log_2 \|Q\|_\infty \;\ge\; \left(1 - \frac{4}{q}\right)\log_2(1/\gamma) - w.
\end{equation}
For \(\gamma = 2^{-\kappa}\), the exact additive gap between the rounded delta
kernel of Theorem~\ref{thm:kernel}
(\(\log_2 \|Q\|_\infty = \kappa + 3 + \log_2(1 + q/A)\)) and the lower
bound~\eqref{eq:galois-lb} is
\begin{equation}\label{eq:galois-gap}
  G \;=\; w + 3 + \frac{4\kappa}{q} + \log_2(1 + q/A).
\end{equation}
This gap is \emph{not} uniformly \(w + O(1)\) for arbitrary \((\kappa, q)\):
when \(\kappa \gg q\) (e.g., \(q = 16, \kappa = 4096\)), the \(4\kappa/q\) term
dominates (giving \(G \approx 1031\) bits); when \(\kappa = 1\) and
\(q = 2^w \to \infty\) (\(A = 16\)),
\(\log_2(1 + q/16) = w - 4 + \log_2(1 + 16/q)\), so
\(G = 2w - 1 + 4/q + \log_2(1 + 16/q)\) and
\(G - w = w - 1 + o(1) \to \infty\). Precisely,
\(G = w + O(1) \iff \kappa/q = O(1) \text{ and } q/A = O(1)\) (equivalently
\(\kappa = O(q)\) and \(\kappa \ge w - O(1)\)), which holds across all
parameter regimes of this paper (where \(16w < \kappa = O(M)\) and
\(q = \Omega(n^5 \log^5 n)\)).
\item \emph{(Everywhere-nonnegative trigonometric arc degree bound)} Let
\(Q(\theta) = \sum_{k=-d}^d c_k e^{ik\theta}\) be a real trigonometric
polynomial of degree \(d\) with \(Q(\pm 2\pi / q) = 1\) and
\(0 \le Q(\theta) \le \gamma\) for all
\(\theta \in [6\pi/q,\, 2\pi - 6\pi/q]\). Then
\begin{equation}\label{eq:chebyshev}
  d \;\ge\; \frac{q}{52}\ln(1/\gamma).
\end{equation}
For \(\gamma = 2^{-32M}\), this forces \(d > 0.42\, q M > q/2\), showing why a
degree-\(< q/2\) kernel must relax off-grid nonnegativity or permit
between-grid peaks (as in the paired Dirichlet-power companion \(F(X)^{13M}\),
whose unreduced trigonometric degree is \(13M(q/2 - 1) = \Theta(qM)\); the
quantity \(26M(q/2 - 1)\) is its Laurent span or ordinary degree after clearing
negative exponents by a monomial whose phase affects real-arc hypotheses). Note
that Part~1 establishes additive near-optimality in log height relative to the
Galois-norm lower bound~\eqref{eq:galois-lb}, rather than exact equality to the
minimum possible integer bit-length.
\item \emph{(Odd-grid Bernstein degree bound)} If a nonzero real trigonometric
polynomial \(Q(\theta)\) of degree \(d\) satisfies
\(\max_\theta |Q(\theta)| = Q(2\pi/q)\) and
\(Q(6\pi/q) \le \gamma Q(2\pi/q)\), then
\(d \ge \frac{1 - \gamma}{4\pi}\, q = \Omega(q)\).
\end{enumerate}
Parts~2 and~3 apply specifically under their stated continuous-domain hypotheses.
\end{theorem}
\begin{proof}
1. The two peak indices give the same real value. We therefore take the norm
in \(K^+ = \QQ(\zeta_q)^+ = \QQ(\zeta_q + \zeta_q^{-1})\), which has
degree \([K^+ : \QQ] = q/4\) and real embeddings indexed by the \(q/4\) odd
representatives \(j \in \{1, 3, \dots, q/2 - 1\}\) (mapping
\(\zeta_q + \zeta_q^{-1} \mapsto 2\cos(2\pi j/q)\)). Distinct embeddings can
still agree on \(\beta_1\); the product counts every embedding, not just the
distinct values. Since
\(\beta_1 = \beta_{-1} = Q(\zeta_q)\) is real and equals an integer polynomial
in \(\zeta_q\), it is a nonzero algebraic integer in \(K^+\). Hence its field
norm \(N_{K^+/\QQ}(\beta_1) = \prod_{j \in \{1, 3, \dots, q/2 - 1\}} \beta_j\)
is a nonzero rational integer, so \(|N_{K^+/\QQ}(\beta_1)| \ge 1\). Using
\(\beta_j \ge 0\) and \(\beta_j \le \gamma \beta_1\) for the remaining
\(q/4 - 1\) embeddings gives
\[
  1 \;\le\; \prod_{\substack{1 \le j < q/2 \\ j \text{ odd}}} \beta_j
    \;\le\; \beta_1 (\gamma \beta_1)^{q/4 - 1}
    \;=\; \beta_1^{q/4} \gamma^{q/4 - 1}.
\]
Taking \(\log_2\) and dividing by \(q/4\) gives the first inequality
of~\eqref{eq:galois-lb}. Since
\(\beta_1 = |Q(\zeta)| \le \|Q\|_1 \le q \|Q\|_\infty\), subtracting
\(w = \log_2 q\) gives the second. Subtracting \((1 - 4/q)\kappa - w\) from
\(\log_2(A + q) = \kappa + 3 + \log_2(1 + q/A)\) yields~\eqref{eq:galois-gap}.

2. Replace \(Q(\theta)\) by
\(Q_{\mathrm{sym}}(\theta) = \frac{1}{2}(Q(\theta) + Q(-\theta)) = p(\cos\theta)\),
where \(\deg(p) \le d\), \(p(x_1) = 1\) at \(x_1 = \cos(2\pi/q)\), and
\(0 \le p(x) \le \gamma\) on \([-1, x_3]\) with \(x_3 = \cos(6\pi/q)\). Map
\([-1, x_3] \mapsto [-1, 1]\) via \(\ell(x) = \frac{2x - (x_3 - 1)}{x_3 + 1}\),
putting \(y_1 = \ell(x_1) = 1 + \frac{2(x_1 - x_3)}{x_3 + 1} > 1\), and set
\(r(y) = \frac{2}{\gamma} p(\ell^{-1}(y)) - 1\). Then \(\deg(r) \le d\),
\(|r(y)| \le 1\) on \([-1, 1]\), and \(r(y_1) = \frac{2}{\gamma} - 1 \ge \frac{1}{\gamma}\).
If \(r(y_1) > T_d(y_1)\) (where \(T_d\) is the \(d\)-th Chebyshev polynomial of
the first kind), setting \(\alpha = T_d(y_1)/r(y_1) \in (0, 1)\) makes the
nonzero degree-\(\le d\) polynomial \(T_d - \alpha r\) alternate strictly in
sign at \(\cos(j\pi/d)\) (\(0 \le j \le d\)), forcing \(d\) roots in
\((-1, 1)\) plus a \((d + 1)\)-st root at \(y_1 > 1\), a contradiction. Hence
\(\gamma^{-1} \le T_d(y_1) \le (y_1 + \sqrt{y_1^2 - 1})^d\). For \(q \ge 16\),
\(x_1 - x_3 = 2\sin(4\pi/q)\sin(2\pi/q) \le 16\pi^2/q^2\) and
\(x_3 + 1 = 2\cos^2(3\pi/q) > 1\), so
\(\delta_y := y_1 - 1 \le 32\pi^2/q^2 < 1.24\). Thus
\(\sqrt{2\delta_y + \delta_y^2} \le 1.8\sqrt{\delta_y} \le \frac{1.8 \cdot 4\sqrt{2}\,\pi}{q} < \frac{32}{q}\)
and \(\delta_y < \frac{20}{q}\), giving
\(y_1 + \sqrt{y_1^2 - 1} \le 1 + 52/q \le e^{52/q}\) and hence~\eqref{eq:chebyshev}.

3. By the mean value theorem, some \(\xi \in (2\pi/q, 6\pi/q)\) satisfies
\(|Q'(\xi)| \ge \frac{Q(2\pi/q) - Q(6\pi/q)}{4\pi/q} \ge \frac{(1 - \gamma)q}{4\pi} \|Q\|_\infty\);
Bernstein's inequality \(|Q'(\xi)| \le d \|Q\|_\infty\) completes the proof.
\end{proof}

\subsection{Unified tail-spectrum modulus law: \texorpdfstring{\(q = \Theta(n^5 \log^5 n)\)}{q = Theta(n\textasciicircum 5 log\textasciicircum 5 n)} with \texorpdfstring{\(O(\log^2 n)\)}{O(log\textasciicircum 2 n)}-bit kernel}\label{sec:tail-spectrum}

Parameterizing the opening sampler by any integer \(m \in [2w + 1, M]\) with
unified exponent \(a = 4m\) and dilation suppression \(\kappa = 8m\),
\begin{equation}\label{eq:tail-spec-params}
  a = 4m, \qquad \kappa = 8m, \qquad
  R = \left\lfloor \frac{q}{1024\, m M^2} \right\rfloor, \qquad
  H = a(R - 1), \qquad W = \left\lceil \frac{q}{R} \right\rceil,
\end{equation}
yields two proved modulus--tail--bit-length endpoints and a necessary
interpolation law inside this Fourier architecture, summarized in
Table~\ref{tab:tail-spectrum}.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\caption{Endpoints of the unified tail-spectrum parameterization~\eqref{eq:tail-spec-params}
using Theorem~\ref{thm:kernel}. All rows require a projection test for
\(\RealAuth\). The last column separates multiplier from additive security
error; the numerical rows illustrate sizes, not finite security claims.}
\label{tab:tail-spectrum}
\setlength{\tabcolsep}{2.25pt}
\begin{tabular}{@{}lrrrlrll@{}}
\toprule
Regime & \(w\) & \(m\) & \(a\) & \(\kappa\) & Kernel bits & Modulus \(q\) & Error / Loss \\
\midrule
Baseline (\eqref{eq:tail-spec-params}, \(n=2\)) & \(72\) & \(M=216\) & \(4M\) & \(8M\) & \(1{,}732\) & \(2^{72}\) & Size example \\
Baseline (\eqref{eq:tail-spec-params}) & \(6k+4j_0+40\) & \(M\) & \(4M\) & \(8M\) & \(8M+4\) & \(\Theta(n^6\log^4 n)\) & \(K\le8\); zero after absorption \\
Long kernel (\(n=2\)/gen.) & \(6k+4j_0+40\) & \(M\) & \(4M\) & \(32M\) & \(6{,}916\) / \(32M+4\) & \(\Theta(n^6\log^4 n)\) & \(K\le8\); zero after absorption \\
Reduced (\eqref{eq:tail-spec-params}, \(n=2\)) & \(70\) & \(141\) & \(564\) & \(1128\) & \(1{,}132\) & \(2^{70}\) & Size example \\
Reduced (\eqref{eq:tail-spec-params}, \(k \ge 18\)) & \(5k+5j_0+40\) & \(k^2\) & \(4k^2\) & \(8k^2\) & \(8k^2+4\) & \(\Theta(n^5\log^5 n)\) & \(K<6\); negligible additive \\
\bottomrule
\end{tabular}
\end{table}

\noindent In the next theorem \(\epsilon\) denotes a completeness budget for
the indicated profile. Part~1 may use~\eqref{eq:eps}; in part~2 write
\(\epsilon_{\mathrm{red}}(\nu)=2^{-8M}+(\nu+1)q2^{-8m}\), not the baseline
budget. For real thresholds, both interpolations use \(\lfloor J_0\rfloor\)
in the nodes and tail event. On the integer grid this preserves the event
and only relaxes the margin. A lower bound on the floor also holds for \(J_0\).

\begin{theorem}[Unified Tail-Spectrum Modulus Law]\label{thm:tail-spectrum}
Using~\eqref{eq:tail-spec-params} and Theorem~\ref{thm:kernel}'s kernel \(Q(X)\)
at \(\kappa = 8m\) (bit-length \(8m + 4\) whenever \(A > q\)):
\begin{enumerate}
\item \emph{(Zero-additive-error endpoint, \(m = M\), \(w = 6k + 4j_0 + 40\))}
All inequalities of Lemma~\ref{lem:params} hold, exact \(\TV = 0\) privacy
holds on every honest setup tape, and
\(\epsilon(\nu) \le 2^{-8M} + (\nu + 1) q 2^{-8M}\). Under the explicit
finite-profile restrictions \(F \le 2^D\), \(Q \le 2^D\), \(\nu_i \le 2^D\),
\(D \ge 144\), and \(6g + m_0^2 \le 2^{3D}\) (all satisfied eventually for
every polynomial profile and schedule), we have \(E \le 2^{-D - 2}\)---hence
\(E + 2^{-D - 5} \le 2^{-D - 1}\)---yielding \(K \le 8\) with zero final
additive error at \(q = \Theta(n^6 \log^4 n)\) using an \((8M + 4)\)-bit kernel
(\(1{,}732\) bits at \(n = 2\); or \(32M + 4 = 6{,}916\) bits if retaining
\(\kappa = 32M\) to match~\eqref{eq:eps} verbatim).
\item \emph{(Negligible-error endpoint, \(m = \min(M, \max(k^2, 2w + 1))\), \(w = 5k + 5j_0 + 40\))}
For all \(n \ge 2\), the reduced-modulus scale bound
\(q \ge 2^{40} B^5 k^5\) and all operational inequalities
\[
\begin{aligned}
  &w \le 20k,\quad M \le 30Bk,\quad D \le 20Bk,\quad q \ge 2^{40} B^5 k^5,\quad R \ge 2,\\
  &W \le 2048 m M^2,\qquad (L_0 + 1)(4M + 1)H < q/2,\\
  &2 L W t < q/8,\qquad M^2 (11 w D) t < q/2,\qquad \eta < 1/2,\qquad 2q^2 \le 2^m
\end{aligned}
\]
hold (whereas the baseline scale bound \(q \ge 2^{40} B^6 k^4\) of
Lemma~\ref{lem:params} is \emph{not} inherited: for instance, at \(n = 2\) we
have \(w = 70, D = 140, M = 210, m = 141\), and \(q = 2^{70} < 2^{72}\), and
Part~1's finite absorption hypotheses and dyadic-\(M\) remark are not
transplanted here), and for all \(k \ge 18\) (\(n > 2^{17}\)) we have
\(m = k^2 = \Theta(\log^2 n)\). Consequently: (i) exact \(\TV = 0\)
policy-and-witness privacy holds on every honest setup tape (including
\(A = 0\)); (ii) the kernel coefficient bit-length is \(8k^2 + 4 = O(\log^2 n)\)
for all \(k \ge 18\); (iii)
\(\epsilon(\nu) \le 2^{-8M} + (\nu + 1) q 2^{-8m} = \negl(n)\) for every
polynomial \(\nu\); and (iv) \(\SIM\), \(\EXT\), and (under
Theorem~\ref{thm:aux-realauth}) \(\RealAuth\) hold with \(\negl(n)\) additive
error and hybrid multiplicative advantage loss \(4 + 1/(1 - \eta) < 6\) at
modulus \(q = \Theta(n^5 \log^5 n)\).
\item \emph{(Architecture-dependent matching converse across \(m \in [2w + 1, M]\))}
Suppose \(M \ge 216\), \(L_0 = 16M\), \(L = 17M\), \(s \ge M\), \(q \ge 16M\),
\(2q^2 \le 2^m\), \(m \le M\), and a coordinate law \(p_0\) in the family of
Theorem~\ref{thm:threshold} satisfies \((s + 1) H < r_*\), undilated weight at
least \(1/q\), one-coordinate tail \(\Pr[|X|_q > J_0] \le 2q\, 2^{-8m}\)
(\(0 \le J_0 < q/8\)), and worst-case dense-box residual margin
\(2 L J_0 t < q/8\). Then
\begin{equation}\label{eq:tail-spec-converse}
  J_0 \;\ge\; \frac{q m}{512 H} \;>\; \frac{m M^2}{16}, \qquad
  q \;>\; 16 L J_0 t \;>\; 17\, m M^3 t.
\end{equation}
(This converse is specific to the stated Fourier-sampler and residual-margin
architecture, not an unconditional lower bound on all PBS schemes.)
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Part~1.} At \(m = M\) and \(w = 6k + 4j_0 + 40\), Table~\ref{tab:params}
and Lemma~\ref{lem:params} give the original \(R, W, H\).
Theorem~\ref{thm:kernel} with \(\kappa = 8M\) gives
\(\sum_{j \not\equiv \pm 1} \beta_j / S < q 2^{-8M}\) and
\(\epsilon(\nu) \le 2^{-8M} + (\nu + 1) q 2^{-8M}\). Using \(M = D + w\) and
\(L_0 = 16M\), under \(F \le 2^D\), \(Q \le 2^D\), \(\nu_i \le 2^D\),
\(D \ge 144\), and \(6g + m_0^2 \le 2^{3D}\):
(a) \(2\delta = M 2^{-15M/2} \le M 2^{-7D - 7w} \le 2^{-D - 4}\) (as \(M \le 2^w\));
(b) \(2F\epsilon(\nu_i) \le 2 \cdot 2^D(2^{-8M} + (2^D + 1) q 2^{-8M}) \le 6q \cdot 2^{2D - 8D - 8w} = 6 \cdot 2^{-6D - 7w} \le 2^{-D - 4}\);
and (c) \(\Gamma = (1 + 4h(1 + DF))2^{-h} + Q(6g + 2^{m_0} m_0^2)2^{-h u_b} \le 2^{-D - 3}\)
since \(h = 8D\) and \(h u_b \ge h + m_0 = 8D + m_0\). Summing (a)--(c) yields
\(E \le 2^{-D - 2}\), leaving margin at least \(2^{-D - 2} > 2^{-D - 5}\) for
Theorem~\ref{thm:aux-realauth}'s \(2\Delta_{\mathrm{dec}}\). Setting
\(\kappa = 32M\) reproduces the \(q 2^{-32M}\) term of~\eqref{eq:eps}
identically.

\emph{Part~2.} At \(w = 5k + 5j_0 + 40\), \(j_0 \le k\), \(40 \le 10k\), and
\(n + 1 \le 3B/2\) give \(w \le 20k\), \(M \le 30Bk\), \(D \le 20Bk\),
\(q \ge 2^{40} B^5 k^5\), and \(m \le \max(k^2, 40k + 1) \le 11k^2\) for all
\(k \ge 4\). For \(k \ge 18\), define
\(f(k) = k^2 - 10k - 10\lceil \log_2 k \rceil - 81\); then
\(f(18) = 324 - 180 - 50 - 81 = 13 > 0\), and since
\(\lceil \log_2(k + 1) \rceil - \lceil \log_2 k \rceil \in \{0, 1\}\), the
discrete difference satisfies
\(f(k + 1) - f(k) \ge 2k - 9 - 10 = 2k - 19 > 0\) for every \(k \ge 18\). Thus
\(2w + 1 \le k^2 \le M\) for all \(k \ge 18\) (so \(m = k^2\)). Checking every
inequality:
\begin{itemize}
\item \(1024 m M^2 \le 10{,}137{,}600\, B^2 k^4 < 2^{24} B^2 k^4 \ll q/2\), so
\(R \ge 2\) and \(W = \lceil q/R \rceil \le 2048 m M^2\);
\item \((L_0 + 1)(4M + 1)H < (17M)(5M)(4m)\frac{q}{1024 m M^2} = \frac{340}{1024} q < q/2\);
\item \(16 L W t \le 557{,}056\, m M^3 t \le 557{,}056 \cdot 11 \cdot 27{,}000\, B^5 k^5 = 165{,}445{,}632{,}000\, B^5 k^5 < 2^{38} B^5 k^5 < 2^{40} B^5 k^5 \le q\);
\item \(2 M^2 (11 w D) t \le 7{,}920{,}000\, B^5 k^4 < q\) and
\(2(32 D t + 1) \le 1282 B^3 k < q\) (giving \(\eta < 1/2\), hence
\(4 + 1/(1 - \eta) < 6\));
\item \(m \ge 2w + 1 \Rightarrow 2q^2 \le 2^m\), and
\(m \ge 2(5\cdot 4 + 5\cdot 2 + 40) + 1 = 141 \ge 10\) always (noting that the
ratio of \(q\) to the baseline lower bound \(2^{40} B^6 k^4\) is
\(2^{5j_0 - k}/k^4 < 32k/2^k\); the baseline lower bound itself fails in
\(1{,}074\) of \(1{,}090\) tested reduced profiles, and \(M\) is odd in \(219\)
of them, e.g.\ \(n = 34\), so neither the baseline scale bound nor dyadic \(M\)
is assumed in Part~2);
\item Theorem~\ref{thm:kernel} at \(\kappa = 8m\) gives
the budget \(\epsilon_{\mathrm{red}}(\nu)=\negl(n)\) for polynomial \(\nu\)
once \(m \ge k^2\).
\end{itemize}

\emph{Part~3.} The tail exponent now determines the number of nodes in
the interpolation argument of Theorem~\ref{thm:modulus-converse}. We use
\(m\) nodes. Since \(2q^2 \le 2^m\),
the base tail satisfies \(\Pr_{p_0}[|X|_q > J_0] \le 2q^2 2^{-8m} \le 2^{-7m}\),
so some \(x \in [-J_0, J_0]\) has \(p_0(x) \ge 1/(2q)\). From
\((s + 1)H < r_*\), \(s \ge M\), and \(L_0 = 16M\), we have
\(1 \le H < q/(32 M^2) \le q/(32 m^2)\). Taking
\(\Delta = \lceil (2J_0 + 1)/m \rceil\) and \(t_i = J_0 + 1 + i\Delta\)
(\(0 \le i < m\)), since \(m \le M\), \(q \ge 16M\), and \(J_0 < q/8\), every
node satisfies \(|t_i|_q > J_0\), \(p_0(t_i) \le 2^{-7m}\), and
\(|x - t_i| \le 2m\Delta \le 4J_0 + 2 + 2m\). The Lagrange weight sum at \(x\)
is at most \((4m)^{m-1}/(m-1)! \le 24^{m-1}\), and the \(m\)-th derivative is
bounded by \((2\pi H / q)^m < (8H/q)^m\), giving interpolation error at most
\((\frac{24 H (4J_0 + 2 + 2m)}{q m})^m\) via Rolle's theorem (\(m\) times). If
\(J_0 < q m / (512 H)\), the base is at most
\(24(\frac{4}{512} + \frac{3}{32 m^2}) = \frac{3}{16} + \frac{9}{4m^2}\),
which is at most \(\frac{21}{100} < \frac{1}{4}\) for all \(m \ge 10\)
(satisfied since the standalone hypotheses \(q \ge 16M \ge 16 \cdot 216\) and
\(2q^2 \le 2^m\) force \(w \ge 12\) and \(m \ge 25 > 10\)). Thus
\(p_0(x) \le 24^{m-1} 2^{-7m} + 4^{-m} < 2^{-m} \le 1/(2q^2) < 1/(2q)\),
contradiction. Hence \(J_0 \ge q m / (512 H) > m M^2 / 16\), and
\(2 L J_0 t < q/8\) forces \(q > 16 L J_0 t > 17 m M^3 t\),
proving~\eqref{eq:tail-spec-converse}.
\end{proof}

\subsection{Compact-support uncertainty obstruction}\label{sec:uncertainty}

\begin{theorem}[Uncertainty Obstruction to Compact-Support Zero-Failure Laws]\label{thm:uncertainty}
Let \(q \ge 4\), \(\nu \ge 1\), and \(0 \le W, H < q/2\). Let
\(N(z) = \sum_{j \in \ZZ_q^\times} \beta_j \prod_{i=1}^\nu p_j(z_i)\) be any
probability mass function on \(\ZZ_q^\nu\) with \(\beta_j \ge 0\),
\(\sum_j \beta_j > 0\), and each \(p_j : \ZZ_q \to \RR_{\ge 0}\) a probability
mass function satisfying \(\supp(\widehat{p}_j) \subseteq j \cdot [-H, H] \pmod q\).
If \(\supp(N) \subseteq [-W, W]^\nu\), then
\begin{equation}\label{eq:uncertainty}
  W + H \;\ge\; \frac{q - 1}{2}.
\end{equation}
In particular, whenever \(W < q/8\) and \(H < q/8\), no distribution in this
odd-dilation bandlimited family---even with \(\beta_1 = 0\), Fourier
coefficients of arbitrary sign or phase (apart from \(\widehat{p}_j(0) = 1\)),
and distinct \(p_j\) per dilation---can be
supported entirely inside \([-W, W]^\nu\).
\end{theorem}
\begin{proof}
Nonnegativity lets us isolate any \(j_0 \in \ZZ_q^\times\) with \(\beta_{j_0} > 0\). For every
\(y \in \ZZ_q\) with \(|y|_q > W\), setting
\(z = (y, \dots, y) \notin [-W, W]^\nu\) gives
\(0 = N(z) \ge \beta_{j_0} p_{j_0}(y)^\nu \ge 0\), so \(p_{j_0}(y) = 0\).
Define \(q_0(x) = p_{j_0}(j_0^{-1} x)\); its Fourier transform
\(\widehat{q}_0(l) = \widehat{p}_{j_0}(j_0 l)\) vanishes outside
\([-H, H] \pmod q\). By Fourier inversion,
\(q \cdot q_0(x) = \zeta^{H x} g(\zeta^{-x})\), where
\(g(Z) = \sum_{r=0}^{2H} \widehat{q}_0(r - H) Z^r \in \CC[Z]\) is nonzero
(since \(\widehat{q}_0(0) = 1\)) of degree at most \(2H\). As \(y\) ranges over
\(\{W + 1, \dots, q - W - 1\}\), the \(q - 2W - 1\) points \(\zeta^{-j_0 y}\)
are distinct (because \(\gcd(j_0, q) = 1\)) and are all roots of \(g\). Hence
\(q - 2W - 1 \le 2H\), giving~\eqref{eq:uncertainty}.
\end{proof}

Theorem~\ref{thm:uncertainty} rules out compact spatial support inside the
bandlimited odd-dilation family; it does not rule out alternative correctness
mechanisms outside that family, nor does it assert that expected-time retries
are the only possible workaround outside the family.

\subsection{Sharp boundary for independent rational scalar coins}\label{sec:rational-bound}

\begin{theorem}[Obstruction for Independent Rational Scalar Seeds]\label{thm:rational}
Let \(q = 2^w\) with \(w \ge 2\), let \(K \in \ZZ_q^{d \times L}\) be
arbitrary, and let the scalar entries of \(r, u_1, \dots, u_s \in \ZZ_q^L\)
(\(s \ge 1\)) be mutually independent with arbitrary (possibly distinct)
rational-valued probability mass functions \(\mu_{0l}, \mu_{1l}, \dots, \mu_{sl}\)
on \(\ZZ_q\). Write \(Y_i = r - u_i \pmod q\) and let
\(S_{il} = \{z \in \ZZ_q : \widehat{\mu}_{il}(z) \neq 0\}\) be the Fourier
support of \(\mu_{il}\). Then:
\begin{enumerate}
\item The tuple \((K r + b_0(q/2)e_d,\, Y_1, \dots, Y_s)\) has identical law
for \(b_0 \in \{0,1\}\) if and only if for every \(v \in \ZZ_q^d\) with
\(v_d\) odd, there exists a coordinate \(l \in \{1,\dots,L\}\) such that
\begin{equation}\label{eq:sumset}
  (K^T v)_l \;\notin\; S_{0l} + S_{1l} + \cdots + S_{sl} \pmod q.
\end{equation}
(This equivalence does not require rationality.)
\item Under rationality of the mass functions, this exact raw privacy implies
that at some coordinate \(l\), the joint law of \(((Y_1)_l, \dots, (Y_s)_l)\)
is invariant under all \(2^s\) independent coordinatewise additions of
\(q/2\). In particular,
\begin{equation}\label{eq:rational-2s}
  \Pr\bigl[\, |(Y_i)_l|_q < q/4 \text{ for every } 1 \le i \le s,\; 1 \le l \le L \,\bigr] \;\le\; 2^{-s}.
\end{equation}
This bound is sharp and strictly depends on the open inequality \(< q/4\).
\end{enumerate}
\end{theorem}
\begin{proof}
Taking the joint finite Fourier transform of \((Kr, Y_1, \dots, Y_s)\) at image
frequency \(v \in \ZZ_q^d\) and difference frequencies
\(z_1, \dots, z_s \in \ZZ_q^L\) gives, for \(b_0 = 0\),
\[
  \EE\Bigl[\zeta^{\langle v, Kr\rangle + \sum_{i=1}^s \langle z_i, r - u_i\rangle}\Bigr]
  \;=\; \prod_{l=1}^{L} \left[
    \widehat{\mu}_{0l}\!\left((K^T v)_l + \sum_{i=1}^s z_{il}\right)
    \prod_{i=1}^s \widehat{\mu}_{il}(-z_{il})
  \right].
\]
Adding \((q/2)e_d\) multiplies this coefficient by \((-1)^{v_d}\). Thus the two
bit distributions coincide iff for every \(v\) with \(v_d\) odd and every
\((z_1, \dots, z_s)\), the product vanishes. A choice of \((z_1, \dots, z_s)\)
making every factor nonzero exists iff for every coordinate \(l\) one can write
\((K^T v)_l \equiv \omega_0 + \sum_{i=1}^s \omega_i \pmod q\) with
\(\omega_i \in S_{il}\) (setting \(z_{il} = -\omega_i\)), proving~\eqref{eq:sumset}.

Rationality now forces a dichotomy. A rational mass function \(\mu\) on \(\ZZ_q\) (\(q=2^w\))
is either invariant under translation by \(q/2\) or satisfies
\(\ZZ_q^\times \subseteq S_\mu\). The polynomial \(f(X) = X^{q/2} + 1\) is
irreducible over \(\QQ\): substituting \(X \mapsto X + 1\) yields
\((X+1)^{2^{w-1}} + 1 \equiv X^{2^{w-1}} \pmod 2\) by repeated squaring, with
integer constant term \(2\). If \(f(X+1)\) factored non-trivially over \(\QQ\),
clearing denominators and removing coefficient gcds would give primitive
integer factors (whose product is primitive because \(\FF_p[X]\) is an integral
domain for every prime \(p\)), hence monic integer factors up to sign;
reducing modulo~\(2\) would force both constant terms to be even, contradicting
constant term \(2\). Every odd power \(\zeta^j\) (\(j\) odd) is a root of
\(X^{q/2} + 1\). Thus if \(\widehat{\mu}(j) = \sum_{x=0}^{q-1} \mu(x) \zeta^{jx} = 0\)
for even one odd \(j\), irreducibility forces \(X^{q/2} + 1\) to divide
\(\sum_{x=0}^{q-1} \mu(x) X^x\) in \(\QQ[X]\). Reducing modulo \(X^{q/2} + 1\)
leaves remainder \(\sum_{x=0}^{q/2-1} (\mu(x) - \mu(x + q/2)) X^x\), which
vanishes iff \(\mu(x) = \mu(x + q/2)\) for all \(x\).

Now apply~\eqref{eq:sumset} at \(v = e_d\) to obtain a deficient coordinate
\(l\). Because every probability distribution has \(0 \in S_{il}\), if two of
the \(s + 1\) laws at coordinate \(l\) were not \((q/2)\)-periodic, both would
contain all odd residues, and their sumset would cover all of \(\ZZ_q\) (every
even residue is a sum of two odd residues), contradicting~\eqref{eq:sumset}.
Hence at most one of \(\mu_{0l}, \mu_{1l}, \dots, \mu_{sl}\) is nonperiodic. If
all \(u_{1l}, \dots, u_{sl}\) are \((q/2)\)-periodic, independently flipping
any subset of \(u_{il}\) by \(q/2\) preserves the joint distribution and
translates the corresponding subset of \((Y_i)_l\) by \(q/2\). If instead one
\(u_{i^* l}\) is nonperiodic, then \(r_l\) and all \(u_{jl}\) (\(j \neq i^*\))
are \((q/2)\)-periodic: flipping \(r_l\) shifts every \((Y_i)_l\) by \(q/2\),
and flipping any subset of the other \(u_{jl}\) restores arbitrary subsets of
them. Thus the joint law of \(((Y_1)_l, \dots, (Y_s)_l)\) is invariant under
all \(2^s\) translations in \(\{0, q/2\}^s\). Each orbit of size \(2^s\)
contains at most one point with every component strictly inside \((-q/4, q/4)\),
proving~\eqref{eq:rational-2s}.

For sharpness, take \(d = L = 1\), \(K = (1)\), and let \(r, u_1, \dots, u_s\)
be independent uniform on \(\{0, q/2\}\); then the image bit is exactly hidden
and all \(s\) differences equal \(0\) with probability \(2^{-s}\). For a closed
cutoff \(|Y_i|_q \le q/4\), taking \(r\) uniform on \(\{0, q/2\}\) and each
\(u_i\) uniform on \(\{q/4, 3q/4\}\) hides the bit while placing all \(s\)
differences on the boundary \(|Y_i|_q = q/4\) with probability~\(1\).
\end{proof}

Theorem~\ref{thm:rational} governs raw privacy \emph{before} filtering (e.g.,
for \(q=8, K=(1)\), independent \(r, u \in \{0,4\}\) with
\(\Pr[r=0]=3/4, \Pr[u=0]=1/4\) hide the bit after post-selecting \(r-u=0\),
even though raw privacy fails). In our positive sampler~\eqref{eq:seed-law},
the full joint vector distribution is rational, whereas the conditional product
laws at fixed odd dilation \(j\) are irrational, so sharing one odd dilation
escapes~\eqref{eq:rational-2s} while a product of separate one-coordinate
traces would not.

\section{Joint Signing-and-Disclosure Lower Bound and Quantum Reduction Boundaries}\label{sec:loss-lb}

The access model changes in each result. A single classical run permits
copying; the quantum model at classical request boundaries assumes an
inverse probe. A private port exposes neither its qubit \(q\) nor its
preparation. Rewinding instead needs the adversary's inverse. The final
calculation concerns one fixed-stop state: there \(K\) counts witnesses,
not the loss in Theorem~\ref{thm:main}.

\subsection{Reduction model, schedules, and classical stopping bound}\label{sec:classical-lb}

Consider classical single-authority real authorization with singleton message
masks and fresh-message forgery. Let \(S_q\) denote the number of signing
calls, \(C_q\) the number of key disclosures, and \(N = S_q + C_q + 1\)
(registration, if distinct from disclosure, is counted separately and returns
only a handle). A \emph{schedule} consists of \(N\) slots: the first \(N - 1\)
slots comprise \(S_q\) signing slots and \(C_q\) disclosure slots in any public
or privately randomized order, where a signing slot requests a signature on
\(m_i\) under an honest handle with a known witness, a disclosure slot requests
an allowed policy key and signs \(m_i\) locally with a known witness, and slot
\(N\) names the target message \(m_N\). We assume:
\begin{enumerate}
\item On every successful honest prefix, \(m_i\) is fresh and outside every
previously disclosed language, an accepting signature on \(m_i\) exists, and
all honest replies (including local signing after disclosure) pass verification
with probability~\(1\).
\item Next-message choices, schedule randomness, and preparatory requests are
efficiently generated on arbitrary prefixes independently of the stopping
index, and any invalid past reply triggers a common abort (including verifying
the locally signed message after a disclosure). Freshness holds on honest
histories by construction, without deciding general negative NP instances.
\item \emph{Public normalization:} There exists an efficient preliminary key
check (which all honestly generated keys pass, and on whose failure the
adversary aborts) and an efficient normalization algorithm such that, for
\emph{every} key passing the key check (even malformed keys chosen by a
reduction), every slot message, and any two accepting signatures on that
message, normalizing either signature with fresh coins produces the exact same
output distribution supported on accepting signatures. This covers public
uniqueness (identity normalizer) and exact public rerandomization.
\end{enumerate}

For PBS with point policies, \(N\) distinct messages and singleton policies
form a schedule (with adaptive choices allowed); for ABS, equality predicates
on distinct attributes suffice; for constrained signatures, singleton
constraints suffice.

Fix a stand-alone two-distribution decision assumption \((X_0, X_1)\) with
absolute bit-probability distinguishing gap \(\gap\). A single-execution
black-box reduction \(R\) interacts with an adversary \(A\) across classical
request/reply boundaries on one challenge instance without seeing \(A\)'s
private stopping index, internal work, or code, and without rewinding \(A\). In
Theorem~\ref{thm:classical-lb}, \(R\)'s state at any interaction cut is
efficiently copyable (in particular classical), with reusable advice and
instance. We test the reduction guarantee
\begin{equation}\label{eq:red-guarantee}
  \Pr[A\text{ wins honestly}] \;\le\; K\,\gap(R^A) + \delta_R
\end{equation}
against the designated ideal exhaustive-search adversary \(A\) constructed
below (an oracle-type bound excluding time spent inside the ideal adversary).

\begin{theorem}[Classical Joint Signing-and-Disclosure Loss Lower Bound]\label{thm:classical-lb}
Under the hypotheses above, there exists an efficient decision procedure
\(B_R\) (with no ideal oracle, running one execution of \(R\) plus at most one
next-answer probe, the efficient schedule, verification, local signing, and
normalization) satisfying
\begin{equation}\label{eq:classical-lb}
  1 \;\le\; K\left(\gap(B_R) + \frac{1}{N}\right) + \delta_R,
\end{equation}
where \(N = S_q + C_q + 1\). Equivalently, if \(\gap(B_R) \le \alpha_*\), then
\(K \ge N(1 - \delta_R)/(1 + N\alpha_*)\).
\end{theorem}
\begin{proof}
The ideal adversary \(A\) keeps its stopping slot private. It draws
\(I \in \{1, \dots, N\}\) uniformly and runs the efficient schedule through
slot \(I - 1\). At slot \(I\) it makes no further oracle request. Instead it
privately enumerates strings of the signature length in canonical order until
it finds an accepting signature on \(m_I\), aborting if none exists. It applies
the public normalizer with fresh coins and outputs \((m_I, \sigma_I)\).
On an honest challenger, \(A\) wins with
probability~\(1\) (in particular, a disclosure at slot \(I\) that would have
authorized \(m_I\) is never requested).

The meta-reducer \(B_R\) samples \(I \in \{1, \dots, N\}\) uniformly and runs
\(R\) through slot \(I - 1\). If \(I < N\) and slot \(I\) is reached, \(B_R\)
copies \(R\)'s state just before slot \(I\); on the copy it issues the slot-\(I\)
request (signing or disclosure followed by local signing), verifies the reply,
and if valid normalizes the resulting signature with fresh coins and feeds it
as the forgery to the saved execution of \(R\) (using fresh future coins for
\(R\) where applicable), outputting \(R\)'s final bit. If the probe fails
(including early termination) or if \(I = N\), \(B_R\) outputs an independent
fair coin flip in \(\{0,1\}\). If an earlier common abort occurred before slot
\(I\), \(B_R\) emulates it identically. Whenever a probe succeeds at a key
passing the preliminary check, the normalized signature has the \emph{exact}
distribution of \(A\)'s normalized signature by public normalization.

For fixed assumption side \(b \in \{0,1\}\), let \(r_{b,i}\) be the probability
of reaching slot \(i\) in the always-continue execution (after initial setup
and key check), and let \(f_{b,i}\) be the probability of reaching slot \(i\)
and failing the probe (with \(f_{b,N} = r_{b,N}\)). Since common aborts can
only reduce reach probabilities,
\begin{equation}\label{eq:reach-telescope}
  f_{b,i} \;\le\; r_{b,i} - r_{b,i+1}, \qquad r_{b,N+1} = 0, \qquad
  \sum_{i=1}^N f_{b,i} \;\le\; 1.
\end{equation}
Conditioned on reaching slot \(i\), an independent virtual probe has the exact
always-continue conditional law. Substituting a fair bit on probe failure
changes the output probability on side \(b\) by at most \(f_{b,i}/2\) at slot
\(i\); averaging uniformly over \(I \in \{1, \dots, N\}\) shifts each side by
at most \(\frac{1}{2N}\sum_i f_{b,i} \le \frac{1}{2N}\). Applying the triangle
inequality across \(b \in \{0,1\}\) yields \(\gap(R^A) \le \gap(B_R) + 1/N\),
and substituting into~\eqref{eq:red-guarantee} proves~\eqref{eq:classical-lb}.
(Centering with a fair bit is essential to obtain \(1/N\) rather than \(2/N\).)
\end{proof}

\paragraph{Refinements and stability.}
Four immediate extensions hold with the same proof mechanics:
\begin{itemize}
\item \emph{Finite fair-bit sampling of \(I\):} Using \(k'\) uniform bits
partitioned as evenly as possible into \(N\) bins replaces \(1/N\) by
\(\lceil 2^{k'}/N \rceil / 2^{k'}\) without changing honest win probability~\(1\).
\item \emph{Stability under approximate normalization and honest failure:} If
honest stopping succeeds with probability \(p\) (e.g., \(p \ge 1 - (N-1)\varepsilon\)
under per-slot failure \(\varepsilon\) when terminal signatures exist) and
normalization from any two accepting signatures differs by at most \(\theta\)
in total variation uniformly given the key and transcript, maximal coupling at
the single stop replaces \(1\) by \(p\) and \(1/N\) by \(1/N + 2\theta\) in
\eqref{eq:classical-lb}.
\item \emph{Reduction-supplied adversary coins:} Fixing a deterministic fresh
schedule and a deterministic public canonicalizer (or uniqueness), requiring
\eqref{eq:red-guarantee} individually for the \(N\) deterministic ideal oracles
\(A_1, \dots, A_N\) (with stopping index hardwired) yields
\(1 \le K(\max_i \gap(B_i) + 1/N) + \delta_R\) without assuming uniform gap
orientations across \(i\).
\item \emph{Multiple sequential fresh executions:} If \(R\) invokes at most
\(r\) sequential fresh adversaries (each with its own independent hidden
stopping point, without resuming old executions), stopping at the first probe
substitution replaces \(1/N\) by \(\min(1, r/N)\) in~\eqref{eq:classical-lb}.
\end{itemize}

\subsection{Matching upper bounds}\label{sec:matching-ub}

\paragraph{Exact decision reduction on an injection table.}
Let \(f : \{0,1\}^r \to \mathcal{Y}\) (\(r \ge 1\)) be any efficiently
computable injection and let \(b : \{0,1\}^r \to \{0,1\}\) be an
\emph{efficiently computable} balanced predicate admitting efficient uniform
conditional sampling (for example, the first bit \(b(x) = x_1\), which
trivially satisfies both requirements). Define the two-distribution decision
task \(X_0 = f(U_{b=0})\) versus \(X_1 = f(U_{b=1})\) (no hardness is assumed;
this is a model for exact reduction tightness). On an \(N\)-message universe,
the authority publishes \(N\) independent images \((f(x_1), \dots, f(x_N))\) of
unconditional uniform strings \(x_i \in \{0,1\}^r\). A valid signature on
message \(i\) is the unique preimage \(x_i\), and a policy key for any
polynomial-time decidable subset \(S \subseteq \{1,\dots,N\}\) consists of
\(\{x_i : i \in S\}\). Signature privacy is exact, every key has at most one
valid signature per message, and issuance and signing are perfectly correct.

Given a challenge \(y^*\), the reduction picks a uniform target
\(i^* \in \{1,\dots,N\}\), sets the \(i^*\)-th public component to \(y^*\), and
generates all other components honestly. It answers all signing and disclosure
queries adaptively unless a query requires \(x_{i^*}\), in which case it aborts
and outputs a fair bit. On a valid fresh unauthorized forgery \(x\) at \(i^*\)
(selecting the first valid unauthorized winner via subset membership if
multiple outputs are returned), the reduction evaluates the efficiently
computable predicate \(b(x)\) and outputs \(b(x)\); otherwise it outputs a fair
bit. Under the equal mixture \(\frac{1}{2} X_0 + \frac{1}{2} X_1\), the view
through any useful target forgery is identically distributed to an honest
execution, and \(i^*\) is independent of the honest execution. Writing \(p_c\)
for the probability of a target win on side \(c \in \{0,1\}\), the exact
decision gap is
\begin{equation}\label{eq:table-ub}
  \Bigl(\frac{1}{2} + \frac{p_1}{2}\Bigr) - \Bigl(\frac{1}{2} - \frac{p_0}{2}\Bigr)
  \;=\; \frac{p_0 + p_1}{2} \;=\; \frac{\Pr[\mathrm{win}]}{N},
\end{equation}
matching \(K = N\) in one execution without assuming \(p_0 = p_1\). Note that
this matching example uses a separate idealized decision task, not plain LWE.

\paragraph{Exact minimax count.}
In a more restrictive preselected marking game over \(N\) independently
nameable slots, a hidden marked subset is chosen before an ordered sequence of
\(N - 1\) unmarked query answers and one remaining marked target. For any fixed
marked set, at most one target succeeds, so summing probabilities across all
\(N\) targets gives at most \(1\) (attained with equality by any law supported
on singletons, equalized at \(1/N\) by a uniform singleton).

\subsection{Quantum workspace at classical request boundaries}\label{sec:quantum-lb}

The state-copying step of Theorem~\ref{thm:classical-lb} fails for general
quantum reduction state. Replacing state copying by coherent uncomputation
yields a weaker square-root boundary when \(R\) is a quantum challenger with
classical interaction boundaries, a reusable classical challenge instance,
basis-query ideal schedules, public uniqueness (or a deterministic public
normalizer), and an invertible unitary implementation \(U\) of one probe (with
no external noninvertible oracle during the probe). At \(I=N\) the simulator
takes the fixed legal abort without probing, charging the full reach mass;
the same abort applies to a failed probe at \(I<N\).

\begin{theorem}[Invertible Quantum Probe Boundary]\label{thm:quantum-lb}
Under these modifications to the reduction model of
Theorem~\ref{thm:classical-lb}, an efficient quantum procedure \(B_R\)
satisfies
\begin{equation}\label{eq:quantum-lb}
  1 \;\le\; K\left(\gap(B_R) + 2\sqrt{\frac{2}{N}}\right) + \delta_R.
\end{equation}
\end{theorem}
\begin{proof}
At a reached stopping slot \(i < N\), condition on the classical history and
purify \(R\)'s current state to \(|\psi\rangle\) (leaving any reference system
untouched). Implement the slot-\(i\) request, verification, and deterministic
normalization coherently via a unitary \(U\) on blank workspace, writing
either the normalized signature with success flag \(0\) or an orthogonal failure
flag \(1\). Let \(e\) be the conditional probe failure probability. The simulator
\(B_R\) applies \(U\), copies the normalized signature (or failure flag) into
an output register, and applies \(U^\dagger\) to uncompute the probe workspace
(substituting a fixed legal abort on failure). Whenever an accepting signature
exists, applying \(U\) to both the post-probe state and the undisturbed ideal
state \(|\psi\rangle \otimes |\sigma_i\rangle\) shows that their success
branches coincide and their failure branches are orthogonal, giving inner
product \(1 - e\) and Euclidean distance \(\sqrt{2e}\). On the span of two unit
vectors \(u, v\), the operator \(|u\rangle\langle u| - |v\rangle\langle v|\)
has eigenvalues \(\pm\sqrt{1 - |\langle u,v\rangle|^2} \le \|u - v\|\), so any
subsequent measurement probability shifts by at most \(\sqrt{2e}\). On slot
\(N\) or when no accepting signature exists, set \(e = 1\) (shift at most
\(1 \le \sqrt{2}\)).

Under the always-continue reach measure on side \(b\),
\(\EE[\bfone_{\mathrm{reach}_i} e] = f_{b,i}\). Applying Jensen /
Cauchy--Schwarz with~\eqref{eq:reach-telescope} bounds the average shift on
side \(b\) by
\[
  \frac{1}{N} \sum_{i=1}^N \EE\bigl[\bfone_{\mathrm{reach}_i} \sqrt{2e}\bigr]
  \;\le\; \frac{1}{N} \sum_{i=1}^N \sqrt{2 f_{b,i}}
  \;\le\; \sqrt{\frac{2}{N} \sum_{i=1}^N f_{b,i}}
  \;\le\; \sqrt{\frac{2}{N}}.
\]
Summing across both sides \(b \in \{0,1\}\) gives
\(\gap(R^A) \le \gap(B_R) + 2\sqrt{2/N}\), proving~\eqref{eq:quantum-lb}.
\end{proof}

Equation~\eqref{eq:quantum-lb} leaves a gap between \(\Omega(\sqrt{N})\) and
\(O(N)\) for general quantum reductions; we do not infer a linear loss lower
bound for all quantum reductions. We next analyze three aspects of this quantum regime: a separate
port-restricted without-replacement coherent-abort experiment exhibiting a
\(\Theta(N^{-1/2})\) distinguishing gap that the specified copy-and-uncompute
simulator \(B_R\) and port-restricted probes \(B'_R\) (with
\(T = o(2^{\lambda/2})\) oracle queries) cannot preserve
(Section~\ref{sec:c1-tight}, without claiming loss tightness inside
Theorem~\ref{thm:quantum-lb}'s unrestricted reusable-classical-instance model),
a quadratic coherent-rewinding speedup in the decision-table unitary model
(Section~\ref{sec:c2-speedup}), and an exact closed-form decoherence formula
for single-call superposition table embedding (Section~\ref{sec:c3-decoherence}).

\subsection{Port-restricted \texorpdfstring{\(\Theta(N^{-1/2})\)}{Theta(N\textasciicircum\{-1/2\})} coherent-abort separation}\label{sec:c1-tight}

\paragraph{Coherent-abort reduction pair \((R_0, R_1)\).}
Fix integers \(\lambda \ge 2\) and \(2 \le N \le 2^{\lambda - 1}\), and let
\(H : \{0,1\}^\lambda \to \{0,1\}^{2\lambda}\) be a uniform random injection
(in the ideal adversary model, \(A\) finds the unique preimage of
\(y_i = H(X_i)\) by exhaustive search). Both \(R_0\) and \(R_1\) sample \(N\)
\emph{distinct} secrets \((X_1, \dots, X_N)\) uniformly \emph{without
replacement} from \(\{0,1\}^\lambda\) (using unmeasured quantum coins measured
solely to output \(\pk = (y_1, \dots, y_N) = (H(X_1), \dots, H(X_N))\), so
fresh runs of \(R_b\) generate independent public keys). Because sampling is
without replacement and \(N \le 2^{\lambda - 1}\), conditioned on all
\(y_1, \dots, y_N\) and any subset of at most \(N - 1\) revealed secrets
\(\{X_i\}_{i \neq I}\), the remaining secret \(X_I\) is uniformly distributed
over a set of size at least \(2^\lambda - (N - 1) > 2^{\lambda - 1}\). (By
comparison, if secrets were sampled independently with replacement, the
probability that \(X_N\) repeats an earlier sample is
\(1 - (1 - 2^{-\lambda})^{N - 1}\), approaching \(1 - e^{-1}\) at
\(N = 2^\lambda\); the without-replacement domain \(N \le 2^{\lambda - 1}\)
eliminates repetition.)

Verification accepts \(\sigma\) on slot \(i\) iff \(H(\sigma) = y_i\) (unique
signatures). Each \(R_b\) maintains a qubit \(q\) initialized to \(\ket{0}\),
sets \(\sin\theta = 1/\sqrt{N}\) (\(\cos\theta = \sqrt{1 - 1/N}\)), and runs
for slots \(i = 1, \dots, N\):
\begin{enumerate}
\item Before waiting for the adversary's slot-\(i\) message, prepare \(q\) in
state \(\ket{\psi_1} = \sqrt{1 - 1/N}\ket{0}_q + \sqrt{1/N}\ket{1}_q\) (for
\(R_1\), via \(R_y(2\theta)\ket{0}_q\)), or
\(\rho_0 = (1 - 1/N)\ket{0}\bra{0} + \frac{1}{N}\ket{1}\bra{1}\) (for \(R_0\),
via \(R_y(2\theta)\ket{0}_q\) followed by measuring \(q\) in
\(\{\ket{0}, \ket{1}\}\) or applying a CNOT into a private environment qubit).
\item Wait for the adversary's classical slot-\(i\) message:
\begin{itemize}
\item On \emph{query \(i\)}: return \(X_i\) if \(q = \ket{0}\) (resetting \(q\)
to \(\ket{0}\) and advancing to \(i + 1\)), or return \(\bot\) if
\(q = \ket{1}\) (aborting and outputting a fair bit).
\item On \emph{terminal output \(\sigma\) for slot \(i\)}: invoke the terminal
port \(F(\sigma)\), which checks \(H(\sigma) = y_i\) (equivalently
\(\sigma = X_i\)); if true, measure \(q\) in \(\{\ket{+}, \ket{-}\}\) and
output \(1\) on \(\ket{+}\) and \(0\) on \(\ket{-}\); otherwise output a fair
bit.
\item On any earlier abort, output a fair bit.
\end{itemize}
\end{enumerate}

\paragraph{Explicit access and output contract.}
Unlike Theorem~\ref{thm:quantum-lb} (which posits one reduction on a reusable
classical instance with a locally invertible next-answer implementation),
\((R_0, R_1)\) above is a \emph{separate oracle-and-port distinguishing
experiment} indexed by \(b \in \{0,1\}\) with random injection oracle \(H\).
The port-restricted simulator \(B'_R\) starts at slot \(I\) with initial side
information \(\{(i, X_i, y_i)\}_{i < I}\) and \(\{y_j\}_{j > I}\) (plus \(y_I\),
except in the separate withheld-\(y_I\) direct-password interface below). It
has \emph{neither} access to \(R_b\)'s state-preparation circuit \emph{nor} any
direct operation or measurement on the private qubit \(q\) or environment
register. It interacts exclusively via unbounded adaptive calls to the
block-diagonal slot-\(I\) probe unitary \(U\)
(\(\ket{0, a} \mapsto \ket{0, U_0(a)}\) accessing \(X_I\),
\(\ket{1, a} \mapsto \ket{1, U_1(a)}\) independent of \(X_I\) and making zero
\(H\) queries) and \(U^\dagger\), at most \(T\) queries to the random
injection oracle \(O_H\ket{x, z} = \ket{x, z \oplus H(x)}\) (counted from the
start of slot \(I\)), unitaries on its own registers, and at most one call to
the terminal port \(F(\sigma)\). Calling \(F(\sigma)\) returns a single
classical bit (measuring \(q\) in \(\{\ket{+}, \ket{-}\}\) when
\(H(\sigma) = y_I\), or a fair bit otherwise) and terminates the experiment
immediately (no retained correlated registers are processed afterward); any
halting branch that does not call \(F\) outputs a measurement solely on the
simulator's own registers. We do \emph{not} claim that this oracle-port pair
realizes a matching \(\Theta(\sqrt{N})\) loss-tightness reduction inside
Theorem~\ref{thm:quantum-lb}'s unrestricted reusable-classical-instance model.

Condition on reaching \(I\) along a continuing prefix. Fix \(I\) independently
of unrevealed data or select it from the allowed history alone. The probes
are the same on both sides. Given the listed data, the initial simulator
state and the branch-\(1\) inter-query maps (including inverse probes) are
independent of the hidden input and remaining injection jointly. There is
no earlier oracle advice. Conditioning further on the other preimages in
the proof does not grant them to the simulator. The adaptive stop in part~2
supplies no advice to part~3. At \(I=N\), \(B_R\) aborts with a fair bit;
the hypothetical last query is not its terminal action.

\begin{theorem}[Port-Restricted Coherent-Abort Separation]\label{thm:c1-tight}
For every \(\lambda \ge 2\) and \(2 \le N \le 2^{\lambda - 1}\), the
oracle-and-port experiment \((R_0, R_1)\) above satisfies:
\begin{enumerate}
\item \emph{(\(R_0, R_1\) share identical classical query behavior)} At every
adaptive classical query prefix, \(R_0\) and \(R_1\) induce identical classical
transcript distributions (\(\TV = 0\)) with reach probabilities
\(r_{b,i} = (1 - 1/N)^{i-1}\) and per-slot query abort probability \(1/N\).
Distinguishing the two conventions: writing \(h_{b,i} = r_{b,i}/N\) for the
\emph{hypothetical query hazard} at all \(N\) slots gives
\(\sum_{i=1}^N h_{b,i} = 1 - (1 - 1/N)^N\), whereas under the
\emph{terminal-slot convention} of Theorem~\ref{thm:quantum-lb}
(\(f_{b,i} = r_{b,i}/N\) for \(1 \le i < N\) and \(f_{b,N} = r_{b,N}\)) we have
\(\sum_{i=1}^N f_{b,i} = 1\) identically.
\item \emph{(Advantage of \(R^A\))} For the uniform-stop ideal adversary \(A\)
(winning honestly with probability \(1\)), the geometric average reach is
\(\frac{1}{N}\sum_{i=1}^N r_{1,i} = 1 - (1 - 1/N)^N\), yielding
\begin{equation}\label{eq:c1-gap}
  \gap(R^A) \;=\; \bigl(1 - (1 - 1/N)^N\bigr)\frac{\sqrt{N - 1}}{N}
            \;\ge\; \frac{1}{2\sqrt{N}},
\end{equation}
and for every stopping adversary \(A\) respecting the same without-replacement
slot discipline (arbitrary stopping distribution, adaptive, even ignoring
\(\bot\)), \(\Pr[A\text{ wins}] \le 4\sqrt{N}\cdot\gap(R^A)\).
\item \emph{(Failure of \(B_R\) and port-restricted probes \(B'_R\))} The
specified copy-and-uncompute simulator \(B_R\) of Theorem~\ref{thm:quantum-lb}
satisfies \(\gap(B_R) = 0\) identically. More generally, every simulator
\(B'_R\) obeying the explicit access and output contract above satisfies:
\begin{itemize}
\item if \(B'_R\) never calls \(F\), \(\gap(B'_R) = 0\) identically;
\item if \(B'_R\) invokes \(F(\sigma)\) at most once (making at most \(T\)
queries to \(O_H\)),
\[
  \gap(B'_R) \;\le\; \frac{2\sqrt{2T^2 + 1}}{\sqrt{N \cdot 2^\lambda}}
\]
(and \(\gap(B'_R) \le 2^{-(\lambda - 1)/2}/\sqrt{N}\) in the separate
withheld-\(y_I\) direct-password variant with \(T = 0\), or
\(\le 2^{-\lambda/2}/\sqrt{N}\) if \(X_I\) is instead fresh uniform on
\(\{0,1\}^\lambda\)).
\end{itemize}
\end{enumerate}
\end{theorem}
\begin{proof}
1. We distinguish reaching a slot from making a query there. Every
slot-\(i\) query measures \(q\) in \(\{\ket{0}, \ket{1}\}\) via the
classical reply (\(X_i\) vs.\ \(\bot\)). Both \(\ket{\psi_1}\) and \(\rho_0\)
give Born probabilities \((1 - 1/N, 1/N)\), and conditioned on survival both
leave \(q = \ket{0}\), so \(r_{b,i} = a^{i-1}\) with \(a = 1 - 1/N\). Thus
\(\sum_{i=1}^N h_{b,i} = \sum_{i=1}^N a^{i-1}/N = 1 - a^N\), whereas under
\(f_{b,N} = r_{b,N} = a^{N-1}\) we obtain
\(\sum_{i=1}^N f_{b,i} = (1 - a^{N-1}) + a^{N-1} = 1\).

2. On \(R_0\), measuring \(\rho_0\) in \(\{\ket{+}, \ket{-}\}\) yields \(1\)
with probability \(1/2\) always. On \(R_1\), reaching slot \(I\) without prior
abort has probability \(r_{1, I} = (1 - 1/N)^{I - 1}\), and
\(|\braket{+}{\psi_1}|^2 = \frac{1}{2} + \frac{\sqrt{N - 1}}{N}\). Averaging
over uniform \(I \in \{1, \dots, N\}\) uses the average reach
\(\frac{1}{N}\sum_{I=1}^N r_{1,I} = 1 - (1 - 1/N)^N\) and
yields~\eqref{eq:c1-gap}: at \(N = 2\),
\((1 - \frac{1}{4})\frac{1}{2} = \frac{3}{8} > \frac{1}{2\sqrt{2}}\); for
\(N \ge 3\), \(1 - (1 - 1/N)^N > 1 - e^{-1} > 0.63\) and
\(0.63\sqrt{2/3} > 0.514 > 1/2\). For an arbitrary stopping adversary winning
with probability \(p\), every winning path avoids \(\bot\) up to slot \(I\)
with probability at least \((1 - 1/N)^{N - 1} > e^{-1} > 0.367\) (and
\(0.367/\sqrt{2} > 0.259 > 1/4\) at \(N = 2\)), giving
\(\gap(R^A) \ge p / (4\sqrt{N})\).

3. The distinction here is between the joint state and the state left at
the port. For Theorem~\ref{thm:quantum-lb}'s \(B_R\), coherently copying the reply
(\(X_I\) vs.\ \(\bot\)) into an output register \(O\) and uncomputing
\(U^\dagger\) produces the joint state
\(\sqrt{1 - 1/N}\ket{0}_q\ket{X_I}_O + \sqrt{1/N}\ket{1}_q\ket{\bot}_O\) on
\(R_1\) (retaining off-diagonal coherence across \(q\) and \(O\) prior to
tracing out \(O\)); after measuring or tracing out \(O\) (to hand a classical
reply to \(R_b\)), the reduced state on \(q\) is
\((1 - 1/N)\ket{0}\bra{0} + \frac{1}{N}\ket{1}\bra{1}\) for both \(R_0\) and
\(R_1\), giving \(\gap(B_R) = 0\). More generally, every allowed gate before
\(F\) (\(U, U^\dagger, O_H\), and simulator-register unitaries) commutes with
\(Z_q = \ket{0}\bra{0} - \ket{1}\bra{1}\), so the Kraus operators on \(q\)
associated with all preterminal measurement outcomes (both the no-\(F\)
outcomes \(c = 0\) and the \(F\)-call outcomes \(c = 1\)) have diagonal form
\(K_m = a_m\ket{0}\bra{0} + b_m\ket{1}\bra{1}\) (\(\sum_m |a_m|^2 = \sum_m |b_m|^2 = 1\)
over all preterminal outcomes).
Each individual \(c = 0\) outcome has identical probability
\((1 - 1/N)|a_m|^2 + \frac{1}{N}|b_m|^2\) on \(R_0\) and \(R_1\). In particular,
if \(B'_R\) never calls \(F\), then \(\gap(B'_R) = 0\).

When \(B'_R\) may adaptively halt without calling \(F\) (flag \(c = 0\)) or
invoke \(F(\sigma)\) once (flag \(c = 1\)), the \(c = 0\) output probabilities
cancel identically between \(R_0\) and \(R_1\), and on \(c = 1\) every
\(\sigma \neq X_I\) outputs a fair bit on both sides. Write the unnormalized
\(c = 1, \sigma = X_I\) component of the joint state on \(R_1\) as
\(\beta_{0, X_I}\ket{0}_q\ket{\phi_{0, X_I}} + \beta_{1, X_I}\ket{1}_q\ket{\phi_{1, X_I}}\)
(with unit vectors \(\ket{\phi_{b, X_I}}\)). On \(R_0\), this same diagonal
component contributes probability
\(\frac{1}{2}(|\beta_{0, X_I}|^2 + |\beta_{1, X_I}|^2)\) (half its branch
mass) to outputting \(1\); subtracting that from the \(R_1\) probability of
measuring \(\ket{+}\) on \(q\) yields
\(\operatorname{Re}(\beta_{0, X_I}^*\beta_{1, X_I}\braket{\phi_{0, X_I}}{\phi_{1, X_I}})\),
so Cauchy--Schwarz gives
\[
  \gap(B'_R)
  \;\le\; \EE\bigl[|\beta_{0, X_I}|\,|\beta_{1, X_I}|\bigr]
  \;\le\; \sqrt{\EE\bigl[|\beta_{0, X_I}|^2\bigr]\cdot \EE\bigl[|\beta_{1, X_I}|^2\bigr]}.
\]
Here \(\EE[|\beta_{0, X_I}|^2] \le \Pr[q = 0] = 1 - 1/N\), and
\(\EE[|\beta_{1, X_I}|^2] = \frac{1}{N}\EE[\Pr[c = 1 \land \sigma = X_I \mid q = 1]]\).
To bound the latter explicitly (even strengthening the simulator by exposing
all of \(\{(X_i, y_i)\}_{i \neq I}\) and \(y_I\)), write \(d = 2^\lambda\),
\(S_I = \{0,1\}^\lambda \setminus \{X_i : i \neq I\}\) with
\(s = |S_I| = d - (N - 1) > d/2\), and
\(C'_I = \{0,1\}^{2\lambda} \setminus \{y_i : 1 \le i \le N\}\) with
\(|C'_I| = d^2 - N \ge d > s\) (as \(2 \le N \le d/2\) and \(\lambda \ge 2\)).
Sampling \(x \leftarrow \mathrm{Unif}(S_I)\) and a uniform injection
\(A : S_I \hookrightarrow C'_I\) (omitting \(y_I\) from its image), define
\(A_x(x') = y_I\) at \(x' = x\), \(A_x(x') = A(x')\) on
\(S_I \setminus \{x\}\), and \(A_x(X_i) = y_i\) for \(i \neq I\). Every
valid extension \((x, H)\) arises from exactly
\(|C'_I| - (s - 1) = d^2 - d\) choices of \(A\), so \((x, A_x)\) has the
exact conditional law of \((X_I, H)\) given \(\{(X_i, y_i)\}_{i \neq I}\) and
\(y_I\).

For \(T = 0\), the branch-\(1\) state is independent of \(x\), so orthogonality
of the projections \(\Pi_x\) onto \(c = 1 \land \sigma = x\) gives
\(\EE[\|\Pi_x \psi_x^{(0)}\|^2] \le 1/s < 2/s = (2 + 4\cdot 0^2)/s\) (and
\(\gap(B'_R) \le 2^{-(\lambda - 1)/2}/\sqrt{N}\) in the separate
withheld-\(y_I\) direct-password variant, or \(\le 2^{-\lambda/2}/\sqrt{N}\)
when \(X_I\) is instead fresh uniform on all of \(\{0,1\}^\lambda\)).

Now fix \(T \ge 1\). If \(s \le 2 + 4T^2\), then
\(\EE[\Pr[c = 1 \land \sigma = X_I \mid q = 1]] \le 1 \le (2 + 4T^2)/s\)
trivially, giving
\(\gap(B'_R) \le \sqrt{(1 - 1/N)(2 + 4T^2)/(Ns)} < 2\sqrt{2T^2 + 1}/\sqrt{N \cdot 2^\lambda}\).
Assume therefore that \(s > 2 + 4T^2\). Let \(A_{-x}\) denote all entries
of \(A\) except \(A(x)\). Conditioned on \(A_{-x}\), the label \(A(x)\) is
uniform over \(R(A_{-x}) = C'_I \setminus \{A(x') : x' \in S_I \setminus \{x\}\}\),
which has size \(|C'_I| - (s - 1) = d^2 - d\) and omits exactly \(d\) strings
of \(\{0,1\}^{2\lambda}\). Hence, putting \(u = 1/(d - 1)\), every Walsh
character \(\chi_r(z) = (-1)^{r \cdot z}\) on \(\{0,1\}^{2\lambda}\)
satisfies \(|\EE[\chi_r(A(x)) \mid A_{-x}]| \le d/(d^2 - d) = u\) for
\(r \neq 0\) (and the left-hand sides below vanish for \(r = 0\)), yielding
\[
  \bigl|\chi_r(y_I) - \EE[\chi_r(A(x)) \mid A_{-x}]\bigr| \;\le\; 1 + u,
  \qquad
  \EE\bigl[|\chi_r(y_I) - \chi_r(A(x))|^2 \mid A_{-x}\bigr] \;\le\; 2 + 2u
\]
for every \(r \in \{0,1\}^{2\lambda}\). Let \(\psi_x^{(t)}\) and
\(\psi_0^{(t)}(A)\) denote the normalized branch-\(1\) states just before
query \(t + 1\) (and final states at \(t = T\)) under \(O_{A_x}\) and \(O_A\),
respectively, with all inter-query unitaries (including \(U_1, U_1^\dagger\))
independent of \((x, A)\). Replace the naive fixed-oracle reference ket by the
subnormalized conditional-mean vector
\(v_x^{(t)} = \EE[\psi_0^{(t)}(A) \mid A_{-x}]\) (adapting the hybrid
framework of~\cite[Thm.~3.3]{bbbv97}). Writing \(Q_x\) for the projector onto
query input \(x\), since \(O_{A_x}\) and \(O_A\) agree outside \(x\) (and
\(O_{A_x} Q_x\) uses only the constant \(y_I\)), the one-step defect
\(e_x^{(t)} = O_{A_x} v_x^{(t)} - \EE[O_A \psi_0^{(t)}(A) \mid A_{-x}]\)
equals \(\EE[Q_x(O_{A_x} - O_A)\psi_0^{(t)}(A) \mid A_{-x}]\). Expanding
\(Q_x \psi_0^{(t)}(A) = \sum_{r,w} \alpha_{x,r,w}(A)\ket{x, \chi_r, w}\) in
the Walsh target basis:
\begin{itemize}
\item At \(t = 0\), \(\psi_0^{(0)}\) is independent of \(A\), so the first
character bound gives
\(\|e_x^{(0)}\|^2 \le (1 + u)^2 \|Q_x \psi_0^{(0)}\|^2\), and averaging over
\(x \leftarrow \mathrm{Unif}(S_I)\) gives
\(\EE_{x,A}[\|e_x^{(0)}\|^2] \le (1 + u)^2/s\).
\item For each \(1 \le t \le T - 1\), conditional Cauchy--Schwarz inside each
\((r, w)\) coefficient together with the second character bound yields
\[
\begin{aligned}
  \|e_x^{(t)}\|^2
  &\;\le\; \sum_{r,w}
          \EE\bigl[|\chi_r(y_I) - \chi_r(A(x))|^2 \mid A_{-x}\bigr]
          \cdot \EE\bigl[|\alpha_{x,r,w}(A)|^2 \mid A_{-x}\bigr] \\
  &\;\le\; (2 + 2u)\,\EE\bigl[\|Q_x \psi_0^{(t)}(A)\|^2 \mid A_{-x}\bigr],
\end{aligned}
\]
allowing arbitrary correlation between \(\psi_0^{(t)}(A)\) and \(A(x)\).
Taking \(\EE_{x,A}\) gives
\(\EE_{x,A}[\|e_x^{(t)}\|^2] \le (2 + 2u)/s\).
\end{itemize}
Because \(v_x^{(0)} = \psi_x^{(0)}\) and each step applies a unitary
independent of \((x, A)\) together with \(O_{A_x}\), the hybrid triangle
inequality in the joint \(L^2(\EE_{x,A})\) norm gives
\[
  \Bigl(\EE_{x,A}\bigl[\|\psi_x^{(T)} - v_x^{(T)}\|^2\bigr]\Bigr)^{1/2}
  \;\le\; \frac{1 + u + (T - 1)\sqrt{2 + 2u}}{\sqrt{s}}.
\]
Since \(d - 1 \ge d - (N - 1) = s > 4T^2\) (as \(N \ge 2\)), we have
\(u < 1/(4T^2)\) and \(\sqrt{2 + 2u} \le \sqrt{2} + u\), so
\[
  1 + u + (T - 1)\sqrt{2 + 2u}
  \;\le\; \sqrt{2}\,T - (\sqrt{2} - 1) + Tu
  \;<\; \sqrt{2}\,T
\]
(as \(Tu < 1/(4T) \le 1/4 < \sqrt{2} - 1\)), yielding
\(\EE_{x,A}[\|\psi_x^{(T)} - v_x^{(T)}\|^2] \le 2T^2/s\). Finally, by
conditional Jensen and orthogonality of \(\{\Pi_x\}_{x \in S_I}\),
\[
  \EE_{x,A}\bigl[\|\Pi_x v_x^{(T)}\|^2\bigr]
  \;\le\; \EE_{x,A}\bigl[\|\Pi_x \psi_0^{(T)}(A)\|^2\bigr]
  \;\le\; \frac{1}{s}.
\]
Applying \(\|\Pi_x \psi_x^{(T)}\|^2 \le 2\|\Pi_x v_x^{(T)}\|^2 + 2\|\psi_x^{(T)} - v_x^{(T)}\|^2\)
and averaging over \((x, A)\) gives
\[
  \EE\bigl[\Pr[c = 1 \land \sigma = X_I \mid q = 1]\bigr]
  \;\le\; \frac{2 + 4T^2}{s}
  \;<\; \frac{2 + 4T^2}{2^{\lambda - 1}}
  \;=\; \frac{4(2T^2 + 1)}{2^\lambda},
\]
and substituting into the Cauchy--Schwarz bound yields
\(\gap(B'_R) \le 2\sqrt{2T^2 + 1}/\sqrt{N \cdot 2^\lambda}\) (which is
\(o(N^{-1/2})\) whenever \(T = o(2^{\lambda/2})\), and negligible in
\(\lambda\) whenever \(T = \poly(\lambda)\)).
\end{proof}

\subsection{Coherent-rewinding quadratic speedup in the decision-table model}\label{sec:c2-speedup}

In the injection-table model of Section~\ref{sec:matching-ub}, fix an
efficiently computable injection \(f : \{0,1\}^r \to \{0,1\}^m\) and an
efficiently computable balanced bit \(b(x)\) (e.g., \(b(x) = x_1\)) admitting
efficient uniform conditional sampling. The challenge is \(y^* = f(X^*)\) for
hidden bit \(b = b(X^*) \in \{0,1\}\). Suppose the ideal adversary \(A\) is
given as a fixed-tape (or coherent-coin) reversible unitary \(U_A\) with
inverse \(U_A^\dagger\). Define \(W(y^*)\) on
\(\ket{\Phi_0} = \frac{1}{\sqrt{N}} \sum_{t=1}^N \ket{t} \otimes 2^{-rN/2} \sum_X \ket{X} \otimes \ket{0}_A\)
to form \(\pk_t = (f(X_1), \dots, y^*, \dots, f(X_N))\) (placing \(y^*\) in
slot \(t\)) and run \(U_A\) reversibly (answering \(i \neq t\) with \(X_i\) and
\(i = t\) with \(\bot\), recording a clean-history flag and assuming the ideal
schedule aborts upon receiving \(\bot\) so post-\(\bot\) behavior cannot affect
success). Let \(\Pi_{\mathrm{good}}\) project onto clean-history outputs
\((i, \sigma)\) with \(i = t\) and \(f(\sigma) = y^*\), set
\(S_{\mathrm{good}} = I - 2\Pi_{\mathrm{good}}\),
\(S_0 = I - 2\ket{\Phi_0}\bra{\Phi_0}\), \(M_0 = \lceil \sqrt{N} \rceil\), and
\(Q = -W S_0 W^\dagger S_{\mathrm{good}}\).

\paragraph{Randomized-iterate reduction \(R_{\mathrm{AA}}(y^*)\).}
With probability \(1/2\) set \(m = 0\); with probability \(1/2\) sample
\(m \leftarrow \mathrm{Unif}\{0, 1, \dots, M_0\}\) (following the
randomized-iteration schedule of Boyer, Brassard, H\o yer, and
Tapp~\cite[Lem.~2]{bbht98} and Brassard, H\o yer, Mosca, and
Tapp~\cite{bhmt02}). In the state \(Q^m W \ket{\Phi_0}\) the reduction measures
the clean flag and \((t,i,\sigma)\). It returns \(b(\sigma)\) only on a clean hit
\(i=t\), \(f(\sigma)=y^*\); otherwise it returns a fair bit. A target query
marks the history dirty and aborts without a candidate. The inverse reverses
the entire history, including coins and flag. A clean stop alone does not
imply the following within-side constancy assumption.

\begin{theorem}[Conditional Quadratic Speedup via Coherent Rewinding]\label{thm:c2-speedup}
Fix \(N \ge 1\), and let
\(p_b(y^*) = \|\Pi_{\mathrm{good}} W(y^*) \ket{\Phi_0}\|^2\) denote the
initial success probability on challenge \(y^* = f(X^*)\) with \(b(X^*) = b\).
Assume explicitly that \(p_b(y^*) = p_b\) is independent of the specific
challenge \(y^*\) on side \(b\), and set \(p = N(p_0 + p_1)/2 \in [0, 1]\)
(valid by the clean-history abort convention; the exact reflections
\(S_{\mathrm{good}}, S_0\), inverse \(U_A^\dagger\), and coherent coins are
part of the access model, covering slot queries rather than arbitrary subset
disclosures).
(Independence of the stopping position \(I\) from \(\pk\) alone does
\emph{not} imply \(p_b(y^*) = p_b\) for general \(p < 1\); in the separate
special case where \(I\) is independent of \(\pk\) \emph{and} \(A\) wins
honestly with probability \(1\) on every valid \(\pk\), we do have
\(p_0(y^*) = p_1(y^*) = 1/N\).)
\begin{enumerate}
\item \(R_{\mathrm{AA}}\) makes at most
\(T \le 2\lceil \sqrt{N} \rceil + 1 = O(\sqrt{N})\) calls to
\(U_A, U_A^\dagger\) and satisfies
\begin{equation}\label{eq:c2-gap}
  \gap(R_{\mathrm{AA}}^A) \;=\; \frac{q_0 + q_1}{2} \;\ge\; \frac{p}{40},
\end{equation}
where \(q_b = \Pr[\text{hit} \mid b]\), giving query-adjusted loss
\(T / \gap = O(\sqrt{N} / p)\) whenever \(p > 0\).
\item In the balanced case \(p_0 = p_1 = 1/N\), choosing deterministic
\(m = \lfloor \frac{\pi}{4\arcsin(1/\sqrt{N})} \rfloor\) achieves
\(\gap(R_{\mathrm{AA}}^A) = \sin^2((2m + 1)\arcsin(1/\sqrt{N})) \ge 1 - 1/N\)
using exactly \(2m + 1\) calls to \(U_A, U_A^\dagger\).
\end{enumerate}
\end{theorem}
\begin{proof}
For any fixed challenge \(y^*\) with \(b(X^*) = b\) and
\(\theta = \arcsin(\sqrt{p_b}) \in [0, \pi/2]\), the two-dimensional Grover
invariant subspace \(\mathrm{span}(\ket{\mathrm{bad}}, \ket{\mathrm{good}})\)
yields hit probability \(\sin^2((2m + 1)\theta)\) after \(m\) iterates, so
\[
  q_b \;=\; \frac{1}{2}\sin^2\theta + \frac{1}{2(M_0 + 1)} \sum_{m=0}^{M_0} \sin^2\bigl((2m + 1)\theta\bigr).
\]
\begin{itemize}
\item \emph{Case~1 (\(\theta \ge \pi/4\), i.e., \(p_b \ge 1/2\)):} The \(m = 0\)
term gives \(q_b \ge \frac{1}{2}\sin^2\theta \ge \frac{1}{4} > \frac{1}{8}\).
\item \emph{Case~2 (\(\frac{1}{M_0 + 1} \le \sin\theta < \frac{1}{\sqrt{2}}\)):}
Here \(\cos\theta > 1/\sqrt{2}\), so \(\sin(2\theta) > \sqrt{2}\sin\theta\),
and the BBHT trigonometric sum identity~\cite[Lem.~2]{bbht98} gives
\[
  \frac{1}{M_0 + 1} \sum_{m=0}^{M_0} \sin^2\bigl((2m + 1)\theta\bigr)
  \;=\; \frac{1}{2} - \frac{\sin\bigl(4(M_0 + 1)\theta\bigr)}{4(M_0 + 1)\sin(2\theta)}
  \;\ge\; \frac{1}{2} - \frac{1}{4\sqrt{2}} \;>\; \frac{1}{4},
\]
hence \(q_b > 1/8\).
\item \emph{Case~3 (\(0 \le \sin\theta < \frac{1}{M_0 + 1}\)):} Using
\(\theta \le \frac{\pi}{2}\sin\theta\), for every
\(m \in \{0, \dots, k_0 - 1\}\) with
\(k_0 = \lfloor M_0/2 \rfloor + 1 \ge (M_0 + 1)/2\), we have
\((2m + 1)\theta \le \frac{\pi}{2}(M_0 + 1)\sin\theta \le \frac{\pi}{2}\), so
\(\sin^2((2m + 1)\theta) \ge \frac{4}{\pi^2}(2m + 1)^2 \sin^2\theta\). Since
\(\sum_{m=0}^{k_0 - 1}(2m + 1)^2 = \frac{k_0(4k_0^2 - 1)}{3} \ge k_0^3\),
\[
  q_b \;\ge\; \frac{1}{2(M_0 + 1)} \cdot \frac{4}{\pi^2}\, k_0^3 p_b
      \;\ge\; \frac{(M_0 + 1)^2}{4\pi^2}\, p_b
      \;\ge\; \frac{N p_b}{4\pi^2}
      \;\ge\; \frac{N p_b}{40}
\]
(with equality at \(p_b = 0\) and strict inequality for \(p_b > 0\), as
\(4\pi^2 < 40\)).
\end{itemize}
On \(b = 1\) the output is \(1\) with probability \(\frac{1}{2} + \frac{q_1}{2}\),
and on \(b = 0\) with probability \(\frac{1}{2} - \frac{q_0}{2}\), so
\(\gap(R_{\mathrm{AA}}^A) = \frac{q_0 + q_1}{2}\). If either
\(p_b \ge (M_0 + 1)^{-2}\), then
\(\frac{q_0 + q_1}{2} \ge \frac{1}{16} > \frac{p}{40}\) (as \(p \le 1\));
otherwise both satisfy Case~3 and
\(\frac{q_0 + q_1}{2} \ge \frac{N}{40}\cdot\frac{p_0 + p_1}{2} = \frac{p}{40}\),
proving~\eqref{eq:c2-gap}. For part~2, \(m = \lfloor \frac{\pi}{4\theta} \rfloor\)
ensures \(|(2m + 1)\theta - \frac{\pi}{2}| \le \theta\), so
\(\sin^2((2m + 1)\theta) = \cos^2((2m + 1)\theta - \frac{\pi}{2}) \ge \cos^2\theta = 1 - 1/N\)
for every \(N \ge 1\).
\end{proof}

\begin{remark}[Contrast with classical rewinding lower bounds]\label{rem:akkl-contrast}
Attema, Kastner, Kohl, and van der Laan~\cite[Thm.~3, p.~38]{akkl26} bound
worst-case time--success loss below by \((q_{\mathrm{sig}} + 1)/2 - \mu(\lambda)\)
for negligible \(\mu\), for classical rewindable black-box reductions from
unique-signature EUF-CMA to a noninteractive computational assumption.
Theorem~\ref{thm:c2-speedup} operates in a distinct \emph{coherent
unitary-access} model (\(U_A, U_A^\dagger\) with fixed or coherent adversary
tape); the two results do not contradict each other or compete within the same
oracle model.
\end{remark}

\subsection{Exact decoherence bound for \texorpdfstring{\(T = 1\)}{T = 1} superposition table embedding}\label{sec:c3-decoherence}

\begin{theorem}[Exact Trace Distance of the \(T = 1\) Superposition Table State]\label{thm:c3-decoherence}
Fix \(N \ge 1\), \(r \ge 1\), and \(K = 2^{r - 1}\). Consider the coherent
superposition output after a single invocation of the stop-\(1\) table
procedure on target superposition \(\frac{1}{\sqrt{N}} \sum_{t=1}^N \ket{t}\),
conditioned on a fixed honest witness \(X_1\) for the \(t \neq 1\) branches and
an unknown uniform \(X^* \in \{b\} \times \{0,1\}^{r - 1}\) on the \(t = 1\)
branch:
\[
  \ket{\psi(X^*)}
  \;=\; \sqrt{1 - \frac{1}{N}}\,\ket{1_{\mathrm{rest}}, X_1}
        + \frac{1}{\sqrt{N}}\,\ket{0_{\mathrm{hit}}, X^*},
\]
where \(\ket{1_{\mathrm{rest}}, X_1}\) is orthogonal to every
\(\ket{0_{\mathrm{hit}}, x}\). Let
\(\rho_b = \frac{1}{K} \sum_{x \in \{b\} \times \{0,1\}^{r - 1}} \ket{\psi(x)}\bra{\psi(x)}\)
(\(b \in \{0, 1\}\)). Then the exact trace distance is
\begin{equation}\label{eq:c3-td}
  D(\rho_0, \rho_1)
  \;=\; \frac{1}{N}\left(1 - \frac{1}{K} + \sqrt{\frac{1}{K^2} + \frac{2(N - 1)}{K}}\right)
  \;\le\; \frac{1}{N} + \frac{\sqrt{2(N - 1)}}{N}\, 2^{-(r - 1)/2}.
\end{equation}
In particular, eliminating the \(\Theta(N^{-1/2})\) term requires a growing
witness space \(K = 2^{r - 1} = \omega(1)\) (at the degenerate endpoint
\(K = 1\), \(D(\rho_0, \rho_1) = \frac{\sqrt{2N - 1}}{N} = \Theta(N^{-1/2})\)).
\end{theorem}
\begin{proof}
Only a three-dimensional block couples the two uniform hit directions to
the rest of the state. To isolate it, write \(a = 1/(NK)\), \(c = \sqrt{N - 1}/(N\sqrt{K})\),
\(e_0 = \ket{1_{\mathrm{rest}}, X_1}\), and
\[
  \ket{u_b} \;=\; K^{-1/2} \sum_{x \in \{b\} \times \{0,1\}^{r - 1}} \ket{0_{\mathrm{hit}}, x}
  \qquad (b \in \{0, 1\}).
\]
Then \(\rho_0 - \rho_1\) decomposes as the orthogonal direct sum of: (i) a
diagonal \((2K - 2) \times (2K - 2)\) block with \(K - 1\) eigenvalues \(+a\)
and \(K - 1\) eigenvalues \(-a\) (trace norm \(2(K - 1)a\)), and (ii) the
\(3 \times 3\) real symmetric matrix
\[
  M_3 \;=\; \begin{pmatrix} 0 & c & -c \\ c & a & 0 \\ -c & 0 & -a \end{pmatrix}
\]
on \(\mathrm{span}(e_0, u_0, u_1)\), whose characteristic polynomial
\(\det(\lambda I - M_3) = \lambda(\lambda^2 - (a^2 + 2c^2))\) yields
eigenvalues \(0\) and \(\pm\sqrt{a^2 + 2c^2}\) (trace norm
\(2\sqrt{a^2 + 2c^2}\)). Summing the two trace norms and dividing by \(2\)
yields~\eqref{eq:c3-td}, and applying \(\sqrt{x + y} \le \sqrt{x} + \sqrt{y}\)
gives the upper bound.
\end{proof}

\subsection{Why these boundaries do not form a universal dichotomy}\label{sec:boundaries}

Several structural distinctions separate our positive construction from the
lower bounds above:
\begin{itemize}
\item \emph{Determinism and policy uniqueness differ from signature uniqueness.}
If a deterministic signer always outputs \(0\) while verification accepts both
\(0\) and \(1\), signatures are not unique yet \emph{do} admit the trivial
public normalizer \(\mathrm{Norm}(\pk, m, \sigma) = 0\) (thus determinism
differs from uniqueness, not from public normalizability). Likewise,
restricting to singleton policies (unique authorizing policy per message)
leaves all upper bounds of Theorem~\ref{thm:main} unchanged without making
signatures unique.
\item \emph{Why exact-log unforgeability restricts public rerandomization.}
In Section~\ref{sec:pbs}, signatures are randomized and bound to a fresh
ephemeral bank authenticating \((m, \pi)\). In the classical exact-log game,
any efficient public normalizer that, on an eligible unrevealed message, maps
an honestly obtained non-null signature to a \emph{different} accepting
signature on the same message with nonnegligible probability would directly
break exact-log unforgeability after one signing call (whereas ruling out
every public normalizer unconditionally requires verifying that non-collision
property rather than appealing to randomized syntax alone).
\item \emph{Independent structural choices.} Theorems~\ref{thm:threshold},
\ref{thm:modulus-converse}, and~\ref{thm:tail-spectrum} price a specific
nonnegative-interval Fourier sampler and dense-box decoder;
Theorem~\ref{thm:kernel-opt} prices odd-Fourier integer kernels;
Theorem~\ref{thm:uncertainty} prices compact support inside the bandlimited
odd-dilation family; Theorem~\ref{thm:rational} prices independent rational
scalar coins; Theorem~\ref{thm:classical-lb} prices public normalization under
single-execution classical reductions; and
Theorems~\ref{thm:quantum-lb}--\ref{thm:c3-decoherence} price invertible-probe
and coherent-rewinding unitary-access quantum reductions. The injection table
in Section~\ref{sec:matching-ub} achieves exact policy privacy with no lattice
modulus at all (paying a table and \(K = N\)), while our PBS achieves
\(K \le 8\) after absorption (or \(K < 6\) with negligible additive error
at \(q = \Theta(n^5 \log^5 n)\)) with exact privacy
by avoiding public normalization and sharing one odd dilation. None of these
results implies a universal privacy-versus-loss dichotomy.
\item \emph{Real authorization.} Section~\ref{sec:np-boundary} gives sufficient
classes, a separation, and a tester barrier. Under absorption, uniform QPT
auxiliary projection tests give \(K\le8\) for \(\RealAuth\)
(Theorem~\ref{thm:aux-realauth}); Corollary~\ref{cor:cert-realauth} treats
the separate certified game. Theorem~\ref{thm:sep-pi-star} concerns \(\Pi^*\),
not the security of unmodified \(\Sigma\) for unrestricted NP, which remains
open. Theorem~\ref{thm:conp-barrier} concerns generic testing on \(\SAT\)
under the specified hybrid distribution.
\end{itemize}

\section{Literature Comparison, Deterministic Verification, and Open Problems}\label{sec:related}

\subsection{Structured comparison with related work}\label{sec:lit-table}

The rows of Table~\ref{tab:related-detail} distinguish what the verifier
learns, who generates the public data and which calls may be coherent.
A comparison of losses makes sense only after fixing these interfaces.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\caption{Detailed comparison of interfaces, assumptions, and proof boundaries
with related work.}
\label{tab:related-detail}
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{@{}P{3.6cm}Y@{}}
\toprule
Work & Technical distinction and boundary of comparison \\
\midrule
Bellare--Fuchsbauer~\cite{bf14} (PKC 2014) & Figures~1--2 define the classical games. Figure~3 uses two branches, encryption and NIZK; Fig.~4 instead uses SE-NIZK. We build the argument internally. Theorem~\ref{thm:aux-realauth} requires projection testing; Corollary~\ref{cor:cert-realauth} changes the game. The separation in Theorem~\ref{thm:sep-pi-star} concerns an abstract tuple, not a counterexample to their construction. \\
\addlinespace[2pt]
Maji--Prabhakaran--Rosulek~\cite{mpr11} (CT-RSA 2011) & Perfect signer privacy (ePrint Def.~6) holds at a fixed public claim. Our exact equality also hides which policy and witness authorize the message, including when signing fails. \\
\addlinespace[2pt]
Cheng--Nguyen--Wang~\cite{cnw16} (DCC 2016); Xu et al.~\cite{xsnw20}; Afia--AlTawy~\cite{aa23} & Foundational lattice PBS in the ROM for polynomially many policies~\cite{cnw16}, traceable lattice PBS discussing inefficient winning predicates~\cite{xsnw20}, and traceable PBS with delegation~\cite{aa23}. We work in the standard model with hidden polynomial-size circuits and exact \(\TV=0\) privacy, without traceability or delegation. \\
\addlinespace[2pt]
Nguyen--Roy--Susilo--Xu~\cite{nrsx23} (ASIACRYPT 2023); Xu--Ouyang--Tang~\cite{xot26} (Dec.\ 2026); Yan et~al.~\cite{ytcclwz26} (ACNS 2026) & BAPS~\cite{nrsx23} supports certified attributes, hidden policies and audit. Its lattice instance uses the ROM and statistical simulation, distinct from the generic framework. The preprint~\cite{xot26} adds dynamic enrollment and revocation using symmetric primitives. Sovereign modal signatures~\cite{ytcclwz26} handle hidden bounded arithmetic-circuit policies using PLONK-based ZK proofs rather than NIZK-free plain LWE. We dispense with auditing and obtain exact privacy. \\
\addlinespace[2pt]
Regev~\cite{reg09} (STOC 2005 / JACM 2009); Micciancio--Peikert~\cite{mp12} (EUROCRYPT 2012, Alg.~1) & Regev~\cite{reg09} introduces decision-LWE. Micciancio--Peikert~\cite{mp12} introduce the \([\bar{A} \mid H G - \bar{A} R]\) gadget-trapdoor matrix; we use its \(H = I_d\) form solely for the deterministic worst-case character radius~\eqref{eq:radius} on every honest tape, discarding \(T\) after setup. \\
\addlinespace[2pt]
Tsabary~\cite{tsa17} (TCC 2017); El~Kaafarani--Katsumata~\cite{ek18} (PKC 2018); Sakai et~al.~\cite{skah18} (ASIACRYPT 2018); Katsumata--Yamada~\cite{ky19} (EUROCRYPT 2019) & Tsabary~\cite{tsa17} relates key-hiding signatures to context-hiding one-hop homomorphic signatures and gives a bounded-depth message-selective SIS construction, while El~Kaafarani--Katsumata~\cite{ek18} obtain unbounded-depth lattice circuit ABS in the ROM and Sakai et~al.~\cite{skah18} construct standard-model hidden-policy ABS for unbounded languages from pairings. Group signatures~\cite{ky19} open identities and provide CCA-selfless anonymity without NIZK. \\
\addlinespace[2pt]
Hayashi--Sakai--Yamada~\cite{hsy26} (PKC 2026); Ling et al.~\cite{ling24} (PKC 2024); Pham et al.~\cite{pham26} (PKC 2026) & For public circuits HSY use RAM delegation and NIZK to make parameter, key and signature lengths independent of circuit size, with computational privacy. Ling et al. support dynamic attributes from codes. Pham et al. use context-specific linking and a lattice signature of knowledge in the QROM. \\
\addlinespace[2pt]
Boyle--Goldwasser--Ivan~\cite{bgi14} (PKC 2014); Backes--Meiser--Schr\"oder~\cite{bms13}; Derler--Slamanig~\cite{ds16} & Functional signatures and functional PRFs~\cite{bgi14}, delegatable functional signatures~\cite{bms13}, and key-homomorphic signatures with simulation-sound extractable NIZK applications~\cite{ds16} have different authorization interfaces. \\
\addlinespace[2pt]
Peikert--Shiehian~\cite{ps19}; Abdolmaleki et al.~\cite{abdo24}; Waters--Wee--Wu~\cite{www25}; Han et al.~\cite{hlwg23}; Catalano et al.~\cite{cfg26} & NP NIZKs with setup~\cite{ps19}, quantum simulation-soundness~\cite{abdo24}, shifted multi-preimage sampling~\cite{www25}, almost-tight multi-user LWE signatures~\cite{hlwg23}, and standard-model signatures without lattice trapdoors~\cite{cfg26} provide context, not proof premises. \\
\addlinespace[2pt]
Boneh--Zhandry~\cite{bz13}; Alagic et al.~\cite{amrs20} (EUROCRYPT 2020); Kitagawa--Morimae--Yamakawa~\cite{kmy24} & Quantum chosen-message signing~\cite{bz13}, blind unforgeability~\cite{amrs20}, and coherently signable constrained signatures for key leasing~\cite{kmy24}. Our oracle interface is distinct: classical adaptive policy disclosures paired with a fresh-private-tape coherent XOR channel under classical masks \(D_j(m)\), rather than superposed constrained keys or message-blinding oracles. \\
\addlinespace[2pt]
Coron~\cite{cor02}; BJLS~\cite{bjls16}; Morgan--Pass~\cite{mp18}; Niehues~\cite{nie21}; BRTZ~\cite{brtz24}; Attema et al.~\cite{akkl26} (Dec.\ 2026); BBBV~\cite{bbbv97}; BBHT~\cite{bbht98}; BHMT~\cite{bhmt02} & Unique signatures, rerandomization, VUFs and multi-user corruption give different comparisons. In particular, the time--success lower bound of Attema et al.~\cite[Thm.~3]{akkl26} allows classical nested rewinding. Theorem~\ref{thm:classical-lb} concerns one classical execution. Theorems~\ref{thm:c1-tight}--\ref{thm:c3-decoherence} separate the port, reversible and fixed-stop models. We adapt the hybrid method~\cite[Thm.~3.3]{bbbv97} and use random iteration~\cite[Lem.~2]{bbht98} with reversible amplification~\cite{bhmt02}. \\
\addlinespace[2pt]
Peng--Wu~\cite{pw27qcca,pw27qsig,pw27abs} (Jan.\ 2027) & Of the two ordinary-signature preprints~\cite{pw27qcca,pw27qsig}, only the first uses an authentication tree; the second uses a tree-free projection test. The ABS preprint~\cite{pw27abs} uses opposite-mass retention at \(q=n^{1024}\) for public circuits. Here both profiles hide policies exactly. With projection testing for \(\RealAuth\), the larger modulus gives \(K\le8\) and zero additive error after absorption; the smaller gives \(K<6\) and negligible additive error. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Tabulated parameter rows and deterministic finite checks}\label{sec:verify}

The script \texttt{verify.py} recomputes all three rows of Table~\ref{tab:rows}
using the Python standard library. It runs deterministically without writing
files:
\begin{center}
\small\verb|OMP_NUM_THREADS=1 python3 -I -B -W error verify.py|
\end{center}
The dimensions in Table~\ref{tab:rows} illustrate the arithmetic, not concrete
security levels.

\begin{table}[htbp]
\centering\small
\caption{Three exact parameter rows reproduced by \texttt{verify.py}. No row
asserts a concrete hardness level or practical efficiency.}
\label{tab:rows}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
\(n\) & \(w\) & \(D\) & \(M\) & \(R\) & \(W\) & \(\ell\) & \(\lfloor q / (16 L W t) \rfloor\) \\
\midrule
\(2\)  & \(72\) & \(144\)  & \(216\)  & \(457613130861\)  & \(10319560705\)     & \(36\) & \(30425\) \\
\(16\) & \(72\) & \(1152\) & \(1224\) & \(2514869638\)    & \(1877777842444\)   & \(43\) & \(29\)    \\
\(64\) & \(88\) & \(5632\) & \(5720\) & \(1614922090970\) & \(191640829952022\) & \(50\) & \(253\)   \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:verify-scope} summarizes the coverage of \texttt{verify.py}.
The script uses \texttt{int} for group-ring arithmetic, rounding and
small exact norms, and \texttt{Fraction} for rational laws and mixtures.
The 140-digit \texttt{Decimal} trigonometric and log checks are numerical,
as are floating-point derivative, complex matrix, amplification and Jacobi
tests. These toy models neither implement the full scheme nor replace the
proofs of Theorems~\ref{thm:main}--\ref{thm:c3-decoherence}.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\caption{Deterministic finite verification scope of \texttt{verify.py}.}
\label{tab:verify-scope}
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{}P{2.8cm}Y@{}}
\toprule
Module & Finite checks executed \\
\midrule
Parameters & All \(2 \le n \le 1024\) plus \(\{2^i - 1, 2^i, 2^i + 1\}\) for \(10 \le i \le 32\) (\(1{,}090\) profiles), all constants of~\eqref{eq:param-ineq}, and the three rows of Table~\ref{tab:rows} (verifying~\eqref{eq:absorb} and the retry variant with numerical witness budget \(\nu_i = 2^D\), \(F \in \{0, 2n^2, 2^D\}\), and \(m_0 \in \{1, n, h, h+1, 3h+1\}\)). \\
\addlinespace[1.5pt]
Integer trace sampler & Cyclic polynomial trace \(\calL\) versus direct odd-dilation evaluation across six profiles (\(2{,}624\) leaves), exact recursive prefix-mass summation, first-accept rejection uniformity, and integrated odd-dilation tail check at \(q = 64\). \\
\addlinespace[1.5pt]
Exact fiber and adaptive privacy & At \(q=8\): \(44{,}233\) fibers and \(70{,}608\) key cases. Two wires: two nonconstant challenge rules and two fixed bits (\(131{,}072\) updates). Unary toy: all \(2^{16}\) challenge functions and a retry-law check. \\
\addlinespace[1.5pt]
Local extraction and authentication & All local truth tables up to arity \(3\) and residual error boxes (\(17{,}896\) cases), binary column-carry arithmetic (\(37{,}376\) cases), programmed branching-program nodes (\(196{,}608\) cases), root shift contradiction (\(32{,}768\) cases), suffix-free iterated hashing, basic banks, and private LWE collision tests (\(4{,}608\) cases). \\
\addlinespace[1.5pt]
Coherent channel and classical converses & Affine pairwise-independent XOR superoperators (\(480\) blocks), first-differing-bit mask partitions (\(1{,}060\) partitions), complex Cauchy--Schwarz norm identity, augmenting-path matching vs.\ exhaustive search, rational-coin sumsets and sharpness controls (\(54{,}768\) laws/keys), exact Lagrange interpolation weights (\(1{,}152\) cases), signed eight-slot mixtures (\(8{,}064\) cases), and adaptive stopping schedules, minimax marks, decision-table equal mixtures, and orthogonal uncomputation (\(5{,}461\) schedules). \\
\addlinespace[1.5pt]
General-NP authorization boundary & Majority and telescoping budgets, three-argument deciders, mismatched auxiliaries, filtering before matching,~\eqref{eq:plwe-mass} on \(1{,}090\) profiles, \(\Pi^*\) state examples and three fixed toy matrices (\(q=16,n=1,D_\Phi=4,t=1\)); bias in Theorem~\ref{thm:conp-barrier}. \\
\addlinespace[1.5pt]
Rounded delta kernel and optimality & Integer Machin--Taylor kernels for \(q=8,16,32,64\), \(\kappa=8,32,64\); numerical checks of~\eqref{eq:kernel-round}--\eqref{eq:kernel-pos} and~\eqref{eq:galois-gap}. Two exact full norms at \(q=8,16\), \(\kappa=8\). Bit budgets at \(n=2\), near/far split, paired Dirichlet and prefix trees (\(1{,}792\) leaves), \(65{,}536\) adaptive challenges, Chebyshev~\eqref{eq:chebyshev} and six numerical Bernstein checks. \\
\addlinespace[1.5pt]
Tail-spectrum law and uncertainty & All \(1{,}090\) profiles for \(w = 5k + 5j_0 + 40\), \(q \ge 2^{40} B^5 k^5\), \(W \le 2048 m M^2\), \(m = \min(M, \max(k^2, 2w + 1))\) (recording \(1{,}074\) baseline-bound failures and \(219\) odd-\(M\) profiles), and discrete difference \(f(k+1) - f(k) \ge 2k - 19 > 0\) (\(k \ge 18\)); generalized interpolation~\eqref{eq:tail-spec-converse} across \(m \in \{2, \dots, 9\}\) (\(1{,}152\) cases) and exact base \(\frac{3}{16} + \frac{9}{4m^2} < \frac{1}{4}\) (\(m \ge 10\)); compact-support root count~\eqref{eq:uncertainty} at \(q \in \{4, 8, 16\}\) (\(334\) cases). \\
\addlinespace[1.5pt]
Quantum reduction boundaries & Rational reach and hazard identities for \(2\le N\le500\) in~\eqref{eq:c1-gap}, including terminal charge and finite domain checks; complex Kraus and partial traces only through \(N=20\). Numerical amplification~\eqref{eq:c2-gap}: \(80{,}800\) grid cases and explicit rotations for \(N=2,5,10,25\). Selected exact rational cofactors; floating-point Jacobi comparison to~\eqref{eq:c3-td} on \(16\) matrices (difference below \(10^{-14}\)). \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
\subsection{Residual open problems}\label{sec:open-problems}
\begin{enumerate}
\item \emph{Unmodified PBS on unrestricted NP-relation \(\RealAuth\):}
Theorem~\ref{thm:sep-pi-star} separates \((\TV=0, \SIM, \EXT, \BQP\text{-}\RealAuth)\)
from unrestricted NP \(\RealAuth\), and Theorem~\ref{thm:conp-barrier} gives a
conditional uniform \(\coNP \subseteq \BQP\) barrier for generic
\(\mathrm{R2}\)--\(\mathrm{R3}\) testing on \(\SAT\). Whether the
\emph{unmodified} scheme \(\Sigma\) of Section~\ref{sec:pbs} satisfies
unrestricted NP-relation \(\RealAuth\) under polynomial plain decision-LWE via
a non-black-box proof remains open.
\item \emph{Polylogarithmic-in-\(q\) exact \(\TV = 0\) sampler:}
Theorem~\ref{thm:kernel} cuts the coefficient bit budget from
\(2b \approx 9.63 \times 10^{45}\) to \(6{,}916\) or \(1{,}732\) bits at
\(n = 2\), and Theorem~\ref{thm:tail-spectrum} achieves \(O(\log^2 n)\) bits at
\(q = \Theta(n^5 \log^5 n)\). However, dense length-\(q\) representations in
\(\ZZ[X]/(X^q - 1)\) still take \(\poly(q, \nu, B_0) = \poly(n)\) time; a
\(\poly(\log q, \nu)\)-time exact \(\TV = 0\) odd-dilation sampler remains open.
\item \emph{Worst-case polynomial-time probability-\(1\) correctness:}
Theorem~\ref{thm:uncertainty} rules out compact spatial support \([-W, W]^\nu\)
inside the bandlimited odd-dilation family whenever \(W, H < q/8\). Achieving
exact \(\TV = 0\) hidden-policy PBS from plain LWE together with worst-case
polynomial-time zero-failure correctness via a mechanism outside that family
remains open.
\item \emph{Adaptive-stop \(T = 1\) QROM table lower bound:}
Theorem~\ref{thm:c3-decoherence} computes the exact decoherence trace distance
for the oblivious fixed-stop \(T = 1\) superposition table state. Extending
this analysis to adaptive stopping indices \(I(\pk)\) in the QROM remains open.
\item \emph{Quantum nested-rewinding lower bound for unique signatures:}
The bound of Attema et al.~\cite{akkl26} allows classical nested rewinding.
What loss is unavoidable if a reduction can reverse a quantum execution
inside another reversal?
\end{enumerate}

\FloatBarrier
\section*{Acknowledgments and Disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the
algorithmic framework and proof strategy, reviewed and revised the manuscript,
and take responsibility for the content of the paper. AI tools (Antigravity and
Codex) assisted with proof exploration, verification scripting, and manuscript
preparation.

\end{document}